\documentclass[11pt,a4paper]{article}
\usepackage[top=26mm,bottom=26mm,left=26mm,right=26mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,fancyhdr}

\newcommand{\proofname}{Proof}
\newenvironment{proof}[1][\proofname]{\par\smallskip\noindent{\bfseries #1.}\enspace}{\unskip\nobreak\hfill$\square$\par\medskip}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{12}{10.95}{8}{8}
\DeclareMathSizes{14.4}{10.95}{8}{8}
\DeclareMathSizes{17.28}{10.95}{8}{8}
\definecolor{teal}{HTML}{075956}
\definecolor{navy}{HTML}{17334B}
\definecolor{slate}{HTML}{4A6071}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\newcommand{\ttl}{Transversals of square-zero cubics in the set algebra}
\hypersetup{pdfauthor={Enzhe Cai},pdftitle={Transversals of square-zero cubics in the set algebra}}
\allowdisplaybreaks
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\kk}{K}

\newcommand{\Q}{\mathrm{Q}}

\newcommand{\st}[1]{\par\smallskip\noindent\textbf{\color{teal}#1}\enspace}
\makeatletter
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep{\bfseries\color{teal}#1 #2.}]\normalfont}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep{\bfseries\color{teal}#1 #2 (#3).}]\normalfont}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{teal}ALGEBRAIC COMBINATORICS\quad / \quad PREPRINT V2}\\[13pt]
{\LARGE\bfseries\color{navy}\ttl\par}
\vspace{11pt}
{\large Enzhe Cai}\\[3pt]
{\small Independent Researcher\quad $\cdot$\quad
\href{mailto:caixianzhou@gmail.com}{\textrm{caixianzhou@gmail.com}}}\\[4pt]
{\small 5 January 2027}
\end{center}
\begin{abstract}
How many vertices are needed to meet all nonzero terms of a square-zero cubic in the commutative set algebra? We give a cyclic construction of transversal number seven over any characteristic-zero field containing a primitive cube root of unity. We prove an upper bound of nine over every characteristic-zero field. The proof has been formalized in Lean 4. A vertex-minimal obstruction would have twelve, thirteen or fourteen vertices. The three exclusions use complementary cubics, projective configurations of pair links and binary projections, respectively. We also show that disjoint substitution multiplies transversal numbers exactly. The extremal value within the interval is left open.
\end{abstract}
\noindent{\small\textbf{MSC 2020}\quad 05C65, 05C69, 13F55.\quad
}
\section{The diagonal problem}
Let $V$ be a set and $\kk$ a field of characteristic zero. Write $A_d(V)$ for the functions $\binom Vd\to\kk$. The product of $F\in A_p(V)$ and $G\in A_q(V)$ is defined by
\[
 (FG)_W=\sum_{I\in\binom Wp} F_I G_{W\setminus I},
       \qquad |W|=p+q .
\]
For finite $V$ this is the graded algebra $\kk[x_i:i\in V]/(x_i^2:i\in V)$ with commuting variables. A term is a set of nonzero weight. A transversal meets every term. Its minimum cardinality is denoted by $\tr(F)$, and the minimum for the union of two supports by $t(F,G)$. A vertex in a term is active.

Pouzet established a uniform bound for $t(F,G)$ when both forms are nonzero and $FG=0$, and raised the possibility of a quadratic dependence on $p+q$ \cite{P}. His lower bound $(p+1)(q+1)-2$ already gives $\tau(3,3)\ge14$ for two arbitrary cubics. Here we require the two factors to coincide. For the diagonal problem put
\[
 \sigma_{\kk}(d)=\sup\{\tr(F):0\ne F\in A_d(V),\ F^2=0,\ |V|<\infty\}.
\]
For a single quadratic $Q$, the bound $\tr(Q)\le4r$ when $Q^{r+1}=0$ comes from \cite[Theorem~1.2]{C}. At $r=1$ it is sharp over fields containing a primitive cube root of unity. The comparison with hypergraph matching in \cite{ES} explains why weights matter. For unit weights the coefficient at a six-set counts ordered disjoint pairs of triples. With arbitrary weights the same sum can vanish by cancellation.

\begin{theorem}[Diagonal cubic bound]\label{th:main}
Over a field $\kk$ of characteristic zero every $H\in A_3(V)$ with $H^2=0$ satisfies $\tr(H)\le9$. If $\kk$ also contains a primitive cube root of unity, then
\[
                    7\le \sigma_{\kk}(3)\le9 .
\]
\end{theorem}
\clearpage
\begin{theorem}[Finite test]\label{th:test}
Fix $\kk$. The assertion $\tr(H)\le9$ for all square-zero cubics over $\kk$, on arbitrary sets, is equivalent to the nonexistence of a solution over $\kk$ in each of the three rows of Table~\ref{tab:test}. The equations in every row are
\begin{equation}\label{eq:six}
 \sum_{\substack{I\subset S,\ |I|=3\\ \min S\in I}}
 h_I h_{S\setminus I}=0
 \qquad\left(S\in\binom{[n]}6\right).
\end{equation}
A row requires every $r$-set to contain a term.
\end{theorem}
\begin{table}[ht]\centering
\caption{Systems testing the upper bound of nine.}\label{tab:test}
\begin{tabular}{rrrrl}
\toprule
$n$ & $r$ & Coefficients & Equations & Support condition\\\midrule
12&3&220&924&Every triple is present\\
13&4&286&1716&Every four-set contains a term\\
14&5&364&3003&Every five-set contains a term\\
\bottomrule
\end{tabular}
\end{table}
Sections~\ref{sec:pre}--\ref{sec:small} prove the reduction. Section~\ref{sec:status} assembles the three exclusions. An example of cost nine would violate none of these tests.

\section{An explicit cubic and exact amplification}
\begin{prop}\label{pr:seven}
If $\omega^2+\omega+1=0$ in $\kk$, then a square-zero cubic on twelve vertices has transversal number seven.
\end{prop}
\begin{proof}
Use three disjoint blocks $A,B,C$ of four points each. On a block $X$ labelled $1,2,3,4$ define
\[
\begin{aligned}
 L_X&=x_1+x_2+x_3+x_4,\\
 Q_X&=x_1x_2+x_3x_4+\omega(x_1x_3+x_2x_4)
            +\omega^2(x_1x_4+x_2x_3),\\
 H&=Q_A L_B+Q_B L_C+Q_C L_A .
\end{aligned}
\]
Each triangle sees the three weights $1,\omega,\omega^2$ once, so $Q_XL_X=0$. The top coefficient of $Q_X^2$ is $2(1+\omega^2+\omega^4)=0$. In $H^2$ every diagonal term contains a square $Q_X^2$, and every mixed term contains $Q_XL_X$ for some $X$. The three block degrees separate the summands, so there are $3\cdot6\cdot4=72$ terms.

An independent set containing two points of $A$ avoids $B$ and contains at most one point of $C$. The same holds cyclically. An independent set taking at most one point per block has size at most three. The maximum size is therefore five, attained by $A$ together with one point of $C$. Taking complements gives $12-5=7$.
\end{proof}

\begin{theorem}[Substitution]\label{th:subst}
Let $0\ne B$ be square-zero of degree $d>0$ on a finite block and let $\tr(B)=s$. Replacing each variable by a copy of $B$ on a fresh disjoint block defines an algebra homomorphism $\Phi_B$. For a nonzero homogeneous form $F$ of positive degree on a finite set,
\[
 \Phi_B(F)\ne0,\qquad \deg\Phi_B(F)=d\deg F,\qquad
 \tr(\Phi_B(F))=s\,\tr(F).
\]
\end{theorem}
\begin{proof}
The images commute and square to zero. Every nonzero image monomial identifies the old index set $I$ by its nonempty sections. Each section $D_i$ has size $d$ and the coefficient is $F_I\prod_{i\in I} B_{D_i}$. This proves nonvanishing and the degree formula. For a cover of the image mark exactly the blocks in which the chosen points cover $B$. If some old term avoids all marked indices, choose in each of its blocks a term of $B$ disjoint from the selected points. Their union contradicts the cover. Each marked block costs at least $s$. Conversely, place an optimal block cover in every block indexed by an optimal cover of $F$.
\end{proof}

\begin{cor}\label{cor:diag}
For a fixed field, a bound $\sigma_{\kk}(d)=O(d^2)$ for all positive degrees is equivalent to $\sigma_{\kk}(d)\le d^2$ for every $d$. Over $\Q(\omega)$ one has $\sigma_{\kk}(3^j)\ge7^j$ for $j\ge1$.
\end{cor}
\begin{proof}
Iterate Theorem~\ref{th:subst} with $F=B$. The degrees are $d^j$ and the transversal numbers are $s^j$. If $s>d^2$, then $(s/d^2)^j$ is unbounded. The reverse implication is immediate. Apply Proposition~\ref{pr:seven} for the lower bound.
\end{proof}

\section{Links and finite witnesses}\label{sec:pre}
Write $Z-X$ for the restriction setting the variables of $X$ to zero. It preserves products. For a vertex $i$ write $H=x_iF_i+R_i$, where both coefficients omit $i$. Then
\begin{equation}\label{eq:link}
 H^2=0\quad\Longrightarrow\quad R_i^2=0,\quad F_i R_i=0 .
\end{equation}
Hadfield treated two quadratics in \cite[Theorem~1]{H1} and extended the analysis to a quadratic and a form of degree $q$ in \cite{H2}. Any common transversal of $F_i,R_i$ covers $H$. An active $i$ gives $F_i\ne0$. If $R_i=0$, the point $i$ suffices. Otherwise Hadfield's $\tau(2,3)=11$ \cite[Theorem 1]{H2} applies, giving $\tr(H)\le11$ for every square-zero cubic. Corollary~\ref{cor:16} gives an independent preliminary bound used in the formal proof.

\begin{lemma}\label{lem:finite}
If $\tr(H)\ge10$, some restriction $H'$ to $n$ vertices satisfies
\[
 12\le n\le88572,\qquad \tr(H')=10,\qquad
 \tr(H'-\{i\})=9\quad (i\in V(H')).
\]
All quadratic links of $H$, and those of $H'$, have zero fourth power when $H^2=0$.
\end{lemma}
\begin{proof}
A family of triples needing at least $r$ points has a finite subfamily still needing $r$, on at most $b_r$ vertices, where $b_0=0$ and $b_{r+1}=3+3b_r$. For the induction choose one triple. For each of its three points the triples avoiding that point need at least $r$ points, since otherwise adding the point would give a cover of size at most $r$. Unite the three witnesses and the chosen triple. Any cover meets the chosen triple and still needs $r$ further points. For $r=10$ this gives $b_{10}=88572$. Restrict to the union, then minimize the vertex set keeping the lower bound. Deleting one vertex reduces a cover number by at most one, since the vertex can be put back. This proves both equalities. Any two vertices form an independent set, giving $n\ge12$.

For the last assertion use coefficient extraction as in \cite[Chap.~4, Lemma 2.1]{Khr} and \cite[Lemma 2.1]{C}, following the attribution in \cite[p.~6]{H2}. If $P^a Z=0$ with $a\ge1$, write $P=P_0+xL$ and $Z=Z_0+xZ_1$. Then
\[
 P_0^a Z_0=0,\quad P_0^a Z_1=-aP_0^{a-1}LZ_0,\quad
 P_0^{a+1} Z_1=0 .
\]
Iterating over a term $T$ of $R_i$ in \eqref{eq:link} gives $(F_i-T)^4=0$. A term of $F_i^4$ would consist of eight vertices meeting every such $T$. With $i$ this would cover $H$ by nine points. Apply the same argument to $H'$.
\end{proof}

\begin{lemma}\label{lem:linear}
On a finite set, let $L$ be a nonzero linear form of support size $s$. Multiplication by $L^a$ is injective in degree $e$ if $a\ge1$ and $s\ge2e+a$. If $LZ=0$, every term of $Z$ uses at least $\lceil s/2\rceil$ points of this support. In particular, a quadratic or cubic killed by $L$ has a transversal of size at most three or four, respectively.
\end{lemma}
\begin{proof}
The injectivity assertion is the full column rank property of inclusion matrices \cite{G}. We include the argument. Fix the monomial outside the support, reducing $e$ if needed, and rescale to unit coefficients. Restrict to any $2e+a$ support points. The coefficient at the complement of any $e$-set $B$, divided by $a!$, is the sum of the input coefficients on $e$-sets disjoint from $B$. If all these sums vanish, sum over $B$ containing a fixed $C$ of size at most $e$. Each $e$-set disjoint from $C$ occurs $\binom{e+a-|C|}{e-|C|}$ times, a nonzero scalar. Thus the sum disjoint from $C$ vanishes too. Alternating over $C\subseteq T$ for a fixed $e$-set $T$ recovers just the coefficient at $T$. Every $T$ occurs in a restriction of this size.

Apply the injection with $a=1$ to each outside monomial. A surviving internal degree satisfies $2e\ge s$. For nonzero $Z$ this forces $s\le2\deg Z$. Choosing any $\lfloor s/2\rfloor+1$ support points meets all terms.
\end{proof}

\begin{cor}\label{cor:16}
A square-zero cubic has $\tr(H)\le13$ without invoking the joint bound of eleven. On a finite ground set, if $\tr(H)\ge10$ then every active link has nonzero cube.
\end{cor}
\begin{proof}
We give the argument implemented in the formalization. Call a finite set $Z$ a protecting cover for a quadratic $P$ if it covers $P$ and contains both endpoints and all neighbours of some edge. Such a set covers every $G$ with $PG=0$. Indeed, adjoining the two endpoints to a term missed by $Z$ leaves just one possible edge in the product coefficient. We use the row-witness method of \cite[\S\S4--5]{H2}.

Suppose $P\ne0$, $G$ is cubic and $PG=0$ on a finite set. Let $P^r=W\ne0$ and $P^{r+1}=0$. Put $m=2r$. For each vertex $x$, let $L_x$ be its row in $P$. Comparing the coefficient at $x$ gives $L_x(W-\{x\})=0$. Take a term $Y$ of $W$. If $Y$ covers $P$, complete it to a joint cover using at most four further points. Indeed if every edge lies inside $Y$, it is protecting. Otherwise a nonzero row from $Y$ to its complement kills $G-Y$ by coefficient comparison, and Lemma~\ref{lem:linear} applies.

Otherwise fix an edge $xy$ missed by $Y$, and put $N=\supp L_x$. Choose a term $A$ of $W$ avoiding $x$ for which $s=|A\cap N|$ is least. We have $|N|\le2s$ by Lemma~\ref{lem:linear}, and $s<|N|$ by the choice of $Y$. Choose $z\in N\setminus A$. Put $B=\{x\}\cup N\cup A$. Extend $\{z\}$ to a maximal independent set $T$ of the graph induced by $\{z\}\cup(V\setminus B)$, and write $C=V\setminus(B\cup T)$. Then $B\cup C$ protects $xz$ since the vertices left out are in $T\setminus\{z\}$ and outside $N$.

To bound $C$, set $\{x\}\cup T$ to zero in $W$ and take the coefficient using exactly $A\cap N$ among the $N$ variables. The resulting form $W'$ of degree $m-s$ retains the term $A\setminus N$. For each $b\in T$ restrict the row equation at $b$ and compare the same coefficient. A row entry from $N$ would require a term of smaller $N$-degree in $W$ avoiding $x$, so the row from $b$ off $N\cup T\cup\{x\}$ kills $W'$. These rows cover $C$ by maximality of $T$. A generic linear combination $L$ is therefore nonzero at every point of $C$. If $C$ is nonempty, Lemma~\ref{lem:linear} applied to $A\setminus N$ gives
\[
 |C|\le |\supp L\setminus(A\setminus N)|\le|\supp L\cap(A\setminus N)|\le m-s.
\]
The bound also holds for empty $C$. Thus $|B\cup C|\le1+|N|+m-s+m-s\le 2m+1$.

In both cases a joint cover of size at most $\max(2r+4,4r+1)$ exists. For a finite cubic of cost at least ten take $P=F_i$ and $G=R_i$ at an active vertex. Lemma~\ref{lem:finite} gives $r\le3$. A joint cover covers $H$, so $r\le2$ is impossible and the bound for $r=3$ is thirteen. A counterexample on an infinite ground set would retain a finite witness for cost at least fourteen.
\end{proof}

\begin{lemma}\label{lem:pair}
If $H^2=0$ and $\tr(H)\ge9$, every pair of active vertices occurs in a term.
\end{lemma}
\begin{proof}
It suffices to work on a finite set by retaining a witness for nine and a term for each of the two points. If they never occur together, write $H=D+xP+yQ$ with nonzero quadratics $P,Q$ and all three coefficients free of $x,y$. Then $PQ=PD=0$. Put $R=D+yQ\ne0$. In Hadfield's notation the cost of $P$ is at most two, witnessed by the degree-two annihilator $Q$ with no extra power. Proposition 21 of \cite{H2} gives row witness degree $m\le4$. Equation (7) there, applied to $PR=0$ with $\deg R=3$, gives $t(P,R)\le\max(2m,m+4)\le8$. This covers $H$, a contradiction.
\end{proof}

\section{Bounding the independence number}\label{sec:small}
We now work on a finite active set. A full linear form has no zero coefficient on the specified set. A generic combination below only needs to avoid finitely many proper linear subspaces, which is possible over an infinite field. We use the following classification from \cite[Lemma 4]{H2}. A nonzero square-zero quadratic is a star (all edges meet one vertex), has at most four active vertices, or is supported on the complete graph on five vertices. The five-point block has no nonzero linear annihilator. A coefficient on a label outside the block would survive multiplication by each edge. For an internal row of support $s$, some edge meets its support in precisely $\max(0,s-3)<s/2$ points for $1\le s\le5$. This contradicts Lemma~\ref{lem:linear}.

\begin{lemma}\label{lem:four}
Let $F$ be an independent four-set in a square-zero cubic, with complement $J$. Put $R_i$ equal to the link of $i\in J$ restricted to $F$, and $I=\{i:R_i\ne0\}$. Suppose that $I$ is nonempty and that a common full linear form $L$ on $F$ kills all $R_i$. If their union graph is complete or $|I|\ge5$, then $\tr(H)\le8$. If $|I|\ge7$, then $F$ covers $H$.
\end{lemma}
\begin{proof}
Normalize $L$ to the all-ones form. The four triangle equations for $K_L=\ker(L:A_2(F)\to A_3(F))$ make opposite edges equal, with the three weights $a,b,c$ summing to zero. Indeed subtracting the equations for two triangles from the other two gives twice an opposite-edge difference. The product pairing on this plane is $2(aa'+bb'+cc')$ with determinant $12$ in the basis $(1,0,-1),(0,1,-1)$. Moreover $K_L\cap LA_1(F)=0$ by the injection for $L^2$. If a nonzero member squares to zero, none of $a,b,c$ vanishes, since otherwise the two remaining weights are negatives and their squares would have sum zero, forcing both weights to vanish in characteristic zero.

For any member with $abc\ne0$ the linear annihilators form precisely $\kk L$. Indexing triples by their missing point, the multiplication matrix has zero diagonal and entries given by the opposite edges. The all-ones vector and the three sign vectors constant on the two pairs of each matching with opposite signs on the pairs give an eigenbasis with eigenvalues $0,2a,2b,2c$.

Decompose by degree on $F$ as
\[
 H=A+C+D,\quad A=\sum_{i\in J}x_iR_i,\quad
 C=\sum_{\{i,j\}\subset J}x_ix_jC_{ij},\quad D\in A_3(J),
 \qquad C_{ij}\in A_1(F).
\]
Comparison gives $R_iR_j=0$ for $i\ne j$, $AC=0$ and $2AD+C^2=0$. If $|I|\ge5$, all nonzero $R_i$ lie on one isotropic line. Indeed a nonisotropic member would put all the others on a nondegenerate orthogonal line, contradicting orthogonality of two of them. An isotropic line is its own orthogonal complement. Write $A=RM$ with $M$ supported on $I$ and $R^2=0$. In $MRC=0$ cancel $M$ on degree two in $J$ by Lemma~\ref{lem:linear}. Hence $C=LC_0$ for $C_0\in A_2(J)$. Since $R,L^2$ are independent, $2RMD+L^2 C_0^2=0$ implies $MD=0$. Thus $D$ needs at most four points, and vanishes if $|I|\ge7$. Add $F$ to cover all terms.

If $1\le |I|\le4$, use completeness. Set the variables of $I$ to zero to obtain $C_*,D_*$. In $AC=0$ the part using just $i\in I$ gives $R_i C_*=0$. A generic combination of the $R_i$ has full support, so $C_*=LC_0$. Write $C_i$ for the coefficient using just $i$ from $I$ in $C$. Now $R_iD_*=-C_iLC_0$ by the same comparison in $2AD+C^2=0$. Each coefficient in the outside variables belongs to $K_L\cap LA_1(F)$ and is zero. As $R_i\ne0$ and the variables are disjoint, $D_*=0$. The set $F\cup I$ suffices.
\end{proof}

\begin{theorem}\label{th:small}
A square-zero cubic of transversal number $t\ge9$ has at most $t+4$ active points.
\end{theorem}
\begin{proof}
First take a finite active set. Let $U$ be a largest independent set of size $k$, with complement $T$ of size $t$. Write
\[
 H=\sum_{s\in T}x_s B_s+\sum_{\{s,t'\}\subset T}x_s x_{t'} C_{st'}+D,
\qquad B_s\in A_2(U),\quad C_{st'}\in A_1(U),\quad D\in A_3(T).
\]
Every $B_s$ is nonzero by maximality of $U$. Their union graph is complete by Lemma~\ref{lem:pair}. Comparing coefficients gives, for distinct indices,
\begin{equation}\label{eq:column}
\begin{aligned}
 B_iB_j&=0,\\
 B_i C_{jl}+B_j C_{il}+B_l C_{ij}&=0,\\
 B_i D_{jlu}+B_j D_{ilu}+B_l D_{iju}+B_u D_{ijl}
 +C_{ij}C_{lu}+C_{il}C_{ju}+C_{iu}C_{jl}&=0 .
\end{aligned}
\end{equation}

\st{$k\ge6$.}
A column omitting $z$ is killed by the $z$-row of a generic combination of the other columns, full on $k-1\ge5$ points. This violates Lemma~\ref{lem:linear}. A star $x_zL$ would make $L$ kill a generic combination of the others restricted off $z$, a complete graph needing $k-2\ge4$ points. Thus no column is a star. Delete vertices of $U$ one at a time down to six. At each step the columns remain nonzero since none is a star. Completeness and pairwise zero products persist, so the argument repeats. This deletion argument uses only nonvanishing, completeness of the union and zero products of distinct columns. It does not require that the restricted cubic retain cost $t$. On six points the classification excludes square-zero columns. Multiplying a linear relation by each column shows independence.

Fix a column $P$. Its multiplication $A_2\to A_4$ has rank at most $15-(t-1)\le7$. Normalize an edge and write $P=xy+xA+yB+C$ over the other four variables. Projection of the image onto the part containing $xy$ has rank six, by multiplying by arbitrary outer quadratics. Its kernel within the image has dimension at most one. For every outer linear $M$, $P(xM-BM)$ is in that kernel. The parts using only $x$ or only $y$ among the two have coefficients $(C-AB)M$ and $-B^2 M$. Exchanging $x,y$ also gives $-A^2 M$. On four points any nonzero quadratic times linears has rank at least two, by multiplying a nonzero edge by each of its two outside vertices and projecting to terms containing that edge. Thus $C=AB$ and $A^2=B^2=0$. Each of $A,B$ uses at most one point. This contradicts activity on all six.

\st{$k=5$.}
If no column squares to zero, multiplication of any dependence by each column in turn proves independence. For a fixed column the other $t-1$ lie in its multiplication kernel. This gives multiplication rank at most $10-(t-1)\le2$, whereas an edge and the three pairs outside it give rank at least three. The span $\mathcal S$ of the square-zero columns is therefore nonzero. Its elements annihilate one another and every column.

If $\mathcal S$ contains a nonzero star $x_vL$, the restrictions of all columns to $F=U\setminus\{v\}$ are killed by $L$. Their union is complete. A generic full quadratic on this union is killed by $L$ and the half-support conclusion of Lemma~\ref{lem:linear} forces $L$ to be full. Indeed support size at most two leaves an edge disjoint from it, and size three forbids any edge to the fourth vertex. The additional link from $v$ to $F$ is zero. Lemma~\ref{lem:four} gives a contradiction.

If some nonzero $R\in\mathcal S$ omits $v$, write $B_i=R_i+x_vM_i$ on the same $F$. Then $RR_i=RM_i=0$. A generic combination $L$ of the $M_i$ is full by completeness. Thus $R\in K_L$ is nonzero and isotropic, so $M_i=b_i L$ by the four-point computation. We have $L(b_iR_j+b_jR_i)=0$. If at least three $b_i$ are nonzero, the values $LR_i/b_i$ on those indices sum to zero in pairs, hence vanish. The remaining $LR_j$ also vanish by pairing with a nonzero $b_i$. Apply Lemma~\ref{lem:four}. Otherwise delete the at most two indices with $b_i\ne0$. At least one such index existed. Each remaining $R_j=B_j$ is nonzero and killed by $L$. At least seven remain, so Lemma~\ref{lem:four} covers the restriction by $F$ without a completeness assumption. Restoring the deleted indices costs at most two.

In the remaining case every nonzero member of $\mathcal S$ is a full five-point block. Any edge functional has zero kernel on $\mathcal S$, so $\mathcal S=\kk P$. Multiplication by $P$ from degree two to four has rank five, being dual under complementary monomials to the injective map from degree one to three. Its kernel contains $P$ and all columns of nonzero square, independently, as one sees by multiplication by each such column. Thus at most four columns have nonzero square. Rescale the other variables so that $B_s=P$ for $s\in S$, $|S|\ge5$. Put $M=\sum_{s\in S}x_s$.

For three indices of $S$, the middle equation in \eqref{eq:column} allows cancellation of $P$. The resulting triangle sums vanish. Injectivity of $M$ in degree two gives $C_{st'}=0$ within $S$. For $j\notin S$ the same equation gives $C_{sj}+C_{t'j}=0$, so these coefficients vanish too. If $S=T$, the last equation gives $PMD=0$ and $D=0$ by disjoint variables and $t\ge9$. Four vertices then cover $H$. Otherwise, for $s,t',u\in S$ distinct and $j\notin S$,
\[
 B_jD_{st'u}+P(D_{st'j}+D_{suj}+D_{t'uj})=0.
\]
Independence gives $D_{st'u}=0$, and injectivity of $M$ gives $D_{st'j}=0$ for each $j$. No term contains two indices of $S$, violating Lemma~\ref{lem:pair}. Thus $k\le4$. For infinite ground sets $t$ is finite by Corollary~\ref{cor:16}. Take the finite witness for $t$ and adjoin terms witnessing any specified $t+5$ active vertices. The restriction has transversal number exactly $t$, contradicting the finite result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:test}]
A minimal restriction from Lemma~\ref{lem:finite} has no inactive point. By Theorem~\ref{th:small} it has $12\le n\le14$. A cover of size at most nine exists exactly when there is an independent set of size $n-9$, by taking complements. Equation \eqref{eq:six} is the coefficient of the square divided by two. This gives the required row for every counterexample, and conversely any solution violates the upper bound.
\end{proof}

\section{Proof of the diagonal cubic bound}\label{sec:status}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Assume that a square-zero cubic has no nine-point transversal. Lemma~\ref{lem:finite} gives a vertex-minimal restriction of cost ten. Theorem~\ref{th:small} confines its order to the three rows of Table~\ref{tab:test}. Use the common identities in Appendix~\ref{app:common}.

\st{Twelve vertices.} All triples occur. Appendix~\ref{app:s5} gives a three-dimensional space of complementary cubics at each triple of anchors. Every second coordinate derivative has image dimension at most two, and each nonzero value has support at least five. Appendix~\ref{app:geo} selects a rank-three anchor and excludes coincident columns. It excludes lines of weights four through six, the case of no four collinear columns by a conic test, and finally lines of weights seven and eight. Weight nine contradicts the rank.

\st{Thirteen vertices.} A maximum independent triple has ten nonzero exterior columns. Appendices~\ref{app:rank} and~\ref{app:distinct} force rank three, a repeated direction, multiplicity at most four and line weight at most eight. Appendix~\ref{app:four} eliminates multiplicity four. Appendix~\ref{app:rep} applies the repeated-pair constraint and exhausts the incidences left by the long-line tests. Appendix~\ref{app:final} treats the surviving types, retaining the weights.

\st{Fourteen vertices.} A maximum independent four-set gives ten mutually orthogonal edge columns for the complementary-pair product. Appendix~\ref{app:fourteen} proves the four restricted link cubes nonzero and bounds the number of columns of nonzero square by two. The binary projection argument and the separate one- and two-column cases exclude all three possibilities.

Thus no minimal restriction survives. The lower bound is Proposition~\ref{pr:seven}. The supremum for finite sets is attained because it is a bounded nonempty set of integers. The finite witness argument shows that allowing arbitrary ground sets does not increase it.
\end{proof}

\st{Scope.} The theorem concerns a single cubic. The joint problem for distinct cubics and Pouzet's question in general degree remain separate. The written proof uses results of Hadfield \cite{H2} where cited. The accompanying Lean proof develops its own estimates and does not use a catalogue of incidences to decide the weighted equations.

The accompanying scripts check all 924 coefficients of the example over $\mathrm Z[\omega]$ and count $1,12,66,148,51,12$ independent sets of sizes zero to five and none larger. They check the reconstruction formula, selected matrix ranks, 684 incidence types under the specified thirteen-point filters and four specializations for the fourteen-point projection. A separate symbolic calculation verifies the projection matrices over $\mathrm Q(\omega)(t)$. Appendix~\ref{app:fourteen} gives a direct proof from their leading coefficients.

\st{Formal verification.} The Lean 4.35.0 development proves Theorems~\ref{th:main}, \ref{th:test}, \ref{th:subst} and~\ref{th:small}, Proposition~\ref{pr:seven} and Corollaries~\ref{cor:diag} and~\ref{cor:16}. In \mbox{Cubic/Main.lean}, \textrm{nine\_bound} takes a field of characteristic zero and a function on finite subsets of an arbitrary vertex type. Its two hypotheses are homogeneity in degree three and vanishing of the convolution square. The conclusion supplies a transversal of size at most nine. The interval statement uses a root $\omega^3=1$, $\omega\ne1$ only for the construction.

The proof order matters. First, \textrm{cutoff\_fourteen} applies directly at critical cost ten. The three exclusions are \textrm{no\_twelve}, \textrm{no\_thirteen} and \textrm{no\_fourteen}. After proving the main bound, \textrm{active\_bound} handles Theorem~\ref{th:small} by treating cost nine separately. The formal proof establishes the pair lemma for arbitrary vertex types. It uses no external low-degree estimate as an axiom. The two-triple argument in Appendix~\ref{app:final} gives the uniform proof used in Lean. Supplementary computations and alternative proofs in the text are outside the formal claim.

The \href{https://github.com/caixianzhou/square-zero-cubics/tree/v2}{versioned archive} contains the Lean \cite{Lean} sources, the pinned mathlib \cite{ML} manifest, a replay script and the declaration reports. The checked dependencies use only the standard Lean principles \textrm{propext}, \mbox{Classical.choice} and \textrm{Quot.sound}.

\st{AI disclosure.} The author selected the question and directed the investigation. OpenAI ChatGPT and Codex generated most of the proofs, formal verification code, exposition and translation. The set-algebra library builds on the author's earlier work \cite{C}. AI agents separately reviewed the three exclusions and developed the Lean proofs. No part has been reported as independently checked and understood by a human. The author takes responsibility for the manuscript.

\clearpage
\section*{Guide to the appendices}
\st{Reading the verification log.} In the namespace \textrm{Pouzet.Cubic}, start with \textrm{nine\_expanded} for a statement in elementary notation. It follows from \textrm{nine\_bound}. The definitions of \textrm{Pure}, \textrm{ZeroProd} and \textrm{Covers} are printed at the end of the log. Both occurrences of the input to \textrm{Covers} are the same cubic. The finite test \textrm{finite\_test\_iff} includes relabelling. The identity \textrm{cubic\_coefficient} explains the factor of two in \eqref{eq:six}. In \textrm{cubic\_interval}, maximality is expressed by a finite realization of the maximum and a bound for every other realization over the same field.

\st{Where the terminal arguments occur.} For twelve points, \textrm{Twelve.System.impossible} combines the conic test with the reverse exchange in Section~\ref{p:long12}. For thirteen, \textrm{no\_thirteen} first embeds the coefficients in an algebraic closure, preserving the support. Section~\ref{p:uniform-switch} gives the common mixed difference argument for both possible intersection patterns, including coincident singleton labels. For fourteen, \textrm{no\_fourteen} in \textrm{Window.lean} reduces the number of columns with nonzero square to two before excluding that case.

\noindent Each technical subsection restates its local notation. A column is counted with multiplicity unless explicitly called a direction. The first appendix gives an alternative parametrization, independent of the exclusions.
\par\smallskip
\st{Supplementary checks.} The three final thirteen-point configurations were checked in rational coordinates. In each, the projection of the eight-dimensional common kernel has rank eight. The checks include 16,872 products per configuration after imposing the linear restrictions proved in Appendix~\ref{app:final}. The ten-label binary test was also checked on 18,900 pairs of disjoint pairs across the allowed multiplicity partitions. Neither computation establishes the hypotheses of its respective test.
\par\medskip
\noindent\begin{tabular}{@{}llr@{}}
\toprule Appendix & Argument & Page\\\midrule
A & Reconstruction from 88 candidate parameters & \pageref{app:reconstruct}\\
B & Identities, complementation and linear substitution & \pageref{app:common}\\
C & Nine-point graph test and five-anchor matrix & \pageref{app:s5}\\
D & Rank-three anchors, conics and long lines & \pageref{app:geo}\\
E & Ten-label binary test and projection multiplicities & \pageref{app:rank}\\
F & Distinct columns and two-line configurations & \pageref{app:distinct}\\
G & Local annihilators and the fourfold class & \pageref{app:four}\\
H & Repeated pairs and the incidence classification & \pageref{app:rep}\\
I & Weighted equations for the three final types & \pageref{app:final}\\
J & Four independent vertices and binary projections & \pageref{app:fourteen}\\
\bottomrule\end{tabular}

\clearpage
\phantomsection
\pdfbookmark[1]{References}{referencepage}
\medskip
\noindent\textbf{How to cite this version}\par
\noindent Enzhe Cai. \textrm{Transversals of square-zero cubics in the set algebra}. \href{https://hexagonmath.org/2701.03626v2}{Hexagon:2701.03626v2} (2027).\par
\medskip
\noindent\textbf{Lean proofs and reproducibility files}\par
\noindent\urlstyle{rm}\url{https://github.com/caixianzhou/square-zero-cubics/tree/v2}\par

\clearpage
\appendix
\section{Reconstructing the twelve-point system}\label{app:reconstruct}
The first row of Table~\ref{tab:test} has a useful exact parametrization of its candidates. Distinguish $x,y$ and write $H=D+xP+yQ+xyL$ on the other ten points $T$, numbered $0,\ldots,9$. Put $l_i=[i]L$. All the original coefficients are nonzero. Write $c=P_{01}/(l_0 l_1)$ and $d=Q_{01}/(l_0 l_1)$. Scale the form by $s=c^2/d$, the variable $x$ by $a=d/c$, leave $y$ fixed and scale $x_i$ by $(sal_i)^{-1}$. Now $L$ has all coefficients one, and $P_{01}=Q_{01}=1$ since $sa=c$ and $sa^2=d$. This uses no extraction of roots and preserves both support and the square-zero property.

The remaining two arrays have $44+44=88$ entries. For four-sets $S$ and triples $A$ of $T$ let $b_S=-[S](PQ)$ and $J_{S,A}=1$ if $A\subset S$, zero otherwise. The $xy$-part of the square requires $JD=b$. Gottlieb's rank theorem \cite{G} gives uniqueness if a solution exists. For an explicit inverse on the image, choose a seven-set $Y$ containing $A$ separately for each $A$. Then
\[
 D_A=\frac{1}{12}\sum_{S\in\binom Y4}\gamma_{|S\cap A|}b_S,\qquad
 (\gamma_0,\gamma_1,\gamma_2,\gamma_3)=(-3,1,-1,3).
\]
Substitute $b=JD$. An input triple $E$ outside $Y$ contributes zero. For $E\subset Y$ and $j=|E\cap A|$, its numerator coefficient is $(3-j)\gamma_{j+1}+(1+j)\gamma_j$, omitting the first term when $j=3$. These four values are $0,0,0,12$. Thus $J$ has a left inverse and rank $120$. It has $210$ rows, so the formula alone does not ensure consistency. Check all entries of $P,Q,D$ for nonvanishing and impose
\[
 LD+PQ=0,\qquad DP=0,\qquad DQ=0,\qquad D^2=0 .
\]
These are the $210+252+252+210=924$ coefficients of the square up to nonzero factors. Thus 88 counts candidate parameters before imposing constraints. The dimension of the solution set is not inferred.

\newsavebox{\mathbox}
\newcommand{\eqn}[1]{\par\nobreak\vspace{2pt}\noindent\begingroup
\sbox{\mathbox}{$\displaystyle #1$}%
\makebox[\linewidth][c]{\ifdim\wd\mathbox>\linewidth\typeout{WIDEEQ \the\inputlineno\space\the\wd\mathbox}\small$\displaystyle #1$\else\usebox{\mathbox}\fi}%
\endgroup\par\vspace{2pt}}
\setlength{\emergencystretch}{4em}
\setlength{\parindent}{1em}
\setlength{\parskip}{3pt plus 1pt}

\clearpage
\section{Preliminaries for the three exclusions}\label{app:common}

\subsection{Common conventions and preliminary identities}\label{p:foundation}

Use a minimal restriction of cost ten. We may extend scalars to an algebraic closure throughout, since no nonzero coefficient is lost. Arguments using complex inner products apply over any characteristic-zero field by embedding the field generated by the finitely many data in $\mathrm C$ (choose a transcendence basis and then extend algebraically). We write $t$ for transversal number in the appendices. Restriction sets omitted variables to zero. Link at a set means extracting its coefficient before restricting. For a form $Z$ on a finite set $T$, its complement $*Z$ is the ordinary multiaffine polynomial with coefficient $Z_{T\setminus I}$ at $I$. Thus $*(LZ)=\partial_L(*Z)$ for a linear form $L$, with $\partial_L$ the directional derivative. Changes of coordinates on ordinary polynomials are allowed. In the set algebra only permutations and nonzero individual scalings of variables will be used. Recombining rows by an invertible matrix and the paired forms by its inverse transpose preserves a scalar product. Other product equations are used in the original basis unless explicitly transformed.

Deletion of a set $Z$ lowers the transversal number by at most $|Z|$, since we can restore $Z$ to any cover of the restriction. Thus a one-point deletion has cost nine and a two-point deletion has cost at least eight. A vertex $i$ cannot lose activity upon deleting another vertex $j$. Otherwise its link would equal $x_j L$ with $L\ne0$. Comparing the coefficient at $j$ in $F_iR_i=0$ would show that $L$ kills the cubic off the pair. Lemma~\ref{lem:linear} would then give a cover of that cubic of size at most four. Apply Lemma~\ref{lem:pair} after any one deletion. Every pair therefore has at least two distinct extensions to terms.

Each link in a one-point deletion has nonzero cube. Write the deletion as $x_iG+C$ with $G$ a nonzero quadratic and $C$ a cubic independent of $i$. We have $GC=0$ and $t(C)\ge8$. Every joint cover of $G,C$ covers the deletion, so $t(G,C)\ge9$. If $G^3=0$, its last nonzero exponent is one or two. With partner degree three, \cite[Corollary 14]{H2} bounds the joint cost by five in the first case and by eight even in the exceptional second case. Both are impossible.

For three anchors $J$, denote the exterior cubic by $D$, the quadratic links on the exterior by $P_i$, the pair row opposite $i$ by $L_i$ and the coefficient on $J$ by $h$. Comparing the square by anchor sets and multiplying the last relation by $P_i$ gives, for distinct $i,j,k$,

\eqn{D^2=DP_i=0,\quad P_iP_j=-DL_k,\quad \sum_i L_iP_i=-hD,\quad L_iP_i^2=2DL_jL_k.}

Every mixed cubic product vanishes. Each $P_i^3$ is killed by every row. For the opposite row use the last identity, and for incident rows take singleton coefficients of the full link's fourth power, zero by Lemma~\ref{lem:finite}. When $h=0$ the three links are paired with the three rows by a zero scalar product. A two-dimensional pencil of recombinations cannot have cube identically zero if the three individual cubes are nonzero. Indeed the coefficient pairs have rank two, and among at most three nonzero pairs some projective class is a singleton. The cubes of up to four projectively distinct binary linear forms are independent by the Vandermonde determinant, so the original cube at this singleton would be zero. The same argument applies to four links with nonzero individual cubes and vanishing mixed cubic products if the pencil has rank two and a nonzero coefficient pair has a singleton projective class.

\subsubsection{Two linear algebra conventions}

Let $1\le q\le n$, where $n$ is the number of labels. Substitution of $r$ linear forms of the set algebra into ordinary homogeneous polynomials of degree $q$ is injective if the remaining columns span the $r$-space after deletion of any $q-1$ labels. Each distinct-label evaluation of the symmetric polarization is a coefficient divided by $q!$. For a vanishing substitution, fix $q-1$ distinct labels and use the spanning condition to free the last slot. With fewer labels fixed, the available set still contains a spanning subset obtained by deleting $q-1$ labels. Induction frees all slots.

We use \cite[Lemma 30]{H2} in middle degree. Suppose $0\ne Z$ is homogeneous of degree $m$ on $2m$ points and is killed by a space of rows containing a full row. Normalize that row to the sum. The classes of equal columns have even size, each class sum kills $Z$, and each term has half the points in each class. To see the resulting disjointness from the row ideal, make the squarefree monomials orthonormal. For the class sum operator $U$ and its adjoint deletion operator $V$, $VU-UV$ is multiplication by the class size minus twice the internal degree, by cancellation of exchanges. Hence $VZ=0$ as well. The normalized rows are linear combinations of class sums, so $Z$ is orthogonal to their ideal. Thus the simultaneous kernel in middle degree intersects the row ideal only in zero. No restriction on the class sizes is asserted for the zero element.

\subsection{Cubic partners of two disjoint blocks}\label{p:blocks}

Let $A,B$ be square-zero quadratics with complete support on disjoint five-sets $X,Y$. If a cubic $C$ on their union satisfies $(A+B)C=C^2=0$, then $t(C)\le5$. If one additional label is allowed outside the two blocks, then $t(C)\le6$ by deleting that label and restoring it to a cover.

For the ten-label assertion, write $C_{ij}$ for the component of bidegree $(i,j)$ in $X,Y$. Multiplication by each block on its internal linear forms is injective by the five-point support argument in Section~\ref{sec:small}. The equation $AC_{12}=-BC_{30}$, projected modulo $\langle B\rangle$ in the second quadratic slot, therefore gives $C_{12}=-L_XB$ for an internal linear form $L_X$ on $X$. Substitution gives $C_{30}=AL_X$. Likewise $BC_{21}=-AC_{03}$ gives $C_{21}=AL_Y$ and $C_{03}=-BL_Y$. Thus
\eqn{C=(A-B)(L_X+L_Y),\qquad C^2=-2AB(L_X+L_Y)^2.}
Its $(3,3)$ component is $-4(AL_X)(BL_Y)=0$. A product of two forms on disjoint sets corresponds to their tensor product, so one factor vanishes. By injectivity one of $L_X,L_Y$ vanishes. The other is supported on at most five labels and its support meets every term of $C$. This also covers $C=0$.

\section{Twelve points. Independence and support}\label{app:s5}

\subsection{Independence of the three cubes}\label{p:independence}

In the twelve-point case every triple occurs. Fix any three anchors. Each $P_i$ is complete on nine points, so its cube is nonzero by \cite[Theorem 9]{H2}. Equality at cost eight for a cube-zero graph would require two disjoint five-point blocks. Multiplying a relation among the $P_i$ by each square proves their independence.

\subsubsection{A nine-point test}

Let $B\ne0$ be a quadratic on nine points with $B^3=BD=0$, where $D$ is a full-support cubic. We claim that $B$ has an isolate or its missing edges contain a $K_{4,4}$. Suppose there is no isolate. A leaf forces the graph after deleting its neighbor to have square zero, by the coefficient involving both in the cube. If the remainder is zero, the leaf's neighbor is a star center and a full row kills the full cubic on eight points, impossible. Otherwise \cite[Corollary 14]{H2} for last exponent one covers the remaining graph and cubic by at most five points, whereas the cubic alone requires six. If disconnected, the last nonzero exponents of the active components add by multidegree and characteristic zero. Hence there are two square-zero components. Neither is a star, so the classification in \cite[Lemma 4]{H2} gives orders four and five. This yields the missing edges claimed.

For a connected graph, a cover of size at most three would leave a maximum independent set $F$ of size at least six. Each crossing row into $F$ is nonzero by maximality and kills $D|_F$ by the single exterior coefficient. If its support has size $s$, then $\max(0,3+s-|F|)\ge s/2$, so $|F|=s=6$. All rows are proportional since a nonzero combination canceling one entry is impossible. Their product is nonzero, contradicting the part of $B^3$ on three vertices of each side. Thus $t(B)\ge4$. No cover of size six can cover all annihilators, since $D$ requires seven. Now \cite[Lemma 29]{H2} applies to this connected cube-zero graph on nine active vertices. The two five-point blocks sharing a vertex leave the required missing $K_{4,4}$.

\subsubsection{Counting missing edges}

If two cubes are dependent, there are three distinct nonzero parameters $u$ with $(P_i+uP_j)^3=0$. Their missing-edge sets are disjoint because the summands are complete. Two isolate cases share a missing edge. Two missing $K_{4,4}$ graphs also share an edge. On at least seven common vertices the second bipartite graph remains connected, so if no edge were shared they would all belong to one part of the first. This is impossible.

More generally, in a nontrivial relation choose one nonzero coefficient. Take cube roots of all coefficients and vary only the chosen root among its three distinct values. Each combination of the $P_i$ is nonzero by independence, and its cube vanishes because the mixed cubic products vanish. Each pair of combinations has disjoint missing-edge sets, since their difference is a nonzero multiple of a complete quadratic. Among the three graphs two have isolates or two have a missing $K_{4,4}$. Either conclusion contradicts the preceding intersection argument. Thus the space $\mathcal U=\langle *(P_i^3):i\in J\rangle$ of ordinary complementary cubics has dimension three.

\subsection{The five-anchor matrix}\label{p:five}

For a five-set $A$ with complement $T$, define

\eqn{B_A=(h_{pqt})_{\{p,q\}\subset A,\ t\in T},\qquad b_i^A(t)=[T\setminus\{t\}](H_i)^3\quad(i\in A).}

Here $H_i$ is the full link. Then $B_A b_i^A=0$. For a given row take three anchors in $A$ containing $p,q,i$ and compare the coefficient on $T$ of the corresponding row times the restricted cube. Consequently $\partial_u\partial_v U$ belongs to $\ker B_{J\cup\{u,v\}}$ for $U\in\mathcal U$. In particular each such vector is orthogonal to the neighbor row at $u$ of every $P_i$.

\subsubsection{Minimum support at least four}

Suppose $b\in\ker B_A$ has nonempty support $S$ of size at most three. On its complement $Y$ write $G_i=H_i|_Y$, $D=H|_Y$, $Q=\sum_{i\in S} b_iG_i$. The products $G_iD$ and all mixed cubic products vanish. Each cube is nonzero by restricting to nine points and using the complete graph test. Multiplying by $G_i^2$ shows $Q\ne0$. The full-link bound gives $Q^4=0$, and $A$ is independent for $Q$.

Extend $A$ to a maximal independent set $F$ of $Q$. All crossing rows are nonzero and kill $D_F=D|_F$. By the support test above $|F|\le6$. For six they are full and proportional. Rescale the exterior labels to make every row equal to $L$. For two exterior labels $x,y$ write $D=D_F+xP+yR+\cdots$ with the displayed links on $F$. The $xy$ coefficient of $QD$ gives

\eqn{L(P+R)+Q_{xy} D_F=0.}

The middle-degree observation gives $Q_{xy}=0$, and linear injectivity gives $P+R=0$. With at least three exterior labels this forces every such link to vanish.

For five, the rows lie in the kernel of the symmetric zero-diagonal matrix of $*D_F$. Its three-row principal minors are nonzero, so the kernel has dimension at most two. Every nonzero kernel vector uses at least four points by the half-support test. In dimension two this makes every two columns of a basis matrix independent. The substitution test gives injectivity in degree four. In dimension one the fourth power of the generator is nonzero. Thus any four crossing rows have nonzero product. At least four exterior labels are available and the corresponding coefficient of $Q^4$ on these labels is $24$ times that product, impossible. This proves the first support bound. We next exclude a vanishing four-term recombination using only this first bound.

\subsection{Excluding a four-term dependence of quadratic links on eight exterior points}\label{p:support-four}

Assume a full-support cubic $H$ on twelve points is square-zero in the commuting square-zero algebra in characteristic zero. We use the independence of the three nine-point cubes from Section~\ref{p:independence} and the five-anchor minimum-support lemma from Section~\ref{p:five}. We may extend to an algebraic closure without changing support or matrix ranks.

\subsubsection{Passing from seven points to eight}

Fix seven labels $Y$ and write $G_i=H_i$ restricted to $Y$, where $H_i$ is the quadratic link of one of the five exterior labels. If a nonzero dependence with support I holds on $Y$, it also holds for the links restricted to the complement of I. In fact, put $D=H$ restricted to $Y$. The relation multiplied by the link of a label $j$ outside $Y$ and I gives

\eqn{D\sum_{i\in I} c_i H_{ij}|_Y=0 .}

The full cubic $D$ on seven points has no linear annihilator. A putative support of size $s\ge 1$ would have some triple meeting it in only $max(0,s-4)$ points, strictly less than s/2, contradicting half-support. Thus the sum vanishes for each $j$. The extended combination can now use only edges internal to the set of added labels. Since it kills $H$ restricted to the complement of I by the single-link equations, the coefficient at each pair of added labels is multiplied by the same nonzero $D$, so each is zero. If $|I|\le 3$ one can therefore restrict to nine points and contradict independence of the three links, which follows also from their mixed cubic products vanishing and their individual cubes being nonzero.

Suppose $|I|=4$. Rescale the four variables by the nonzero coefficients $c_i$, and from now on use $Y$ for the eight-point complement and $D$ for $H$ on that complement. Write $G_i$ for the new four restricted links and $A_{ij}$ for $H_{ij}$ on $Y$. All $G_i$ and $A_{ij}$ are full. We have

\eqn{\sum_i G_i=0,\quad DG_i=0,\quad G_i G_j=-D A_{ij}\quad(i\ne j).}

Hence $G_i^{2}=D$ $M_i$ with $M_i$ the sum of $A_{ij}$ over $j\ne i$, and $G_i^{3}=0$.

\subsubsection{Symmetric five-forms}

For distinct $i,j,k$ the coefficient of the corresponding three exterior variables in $H^{2}/2$ is

\eqn{A_{ij}G_k+A_{ik}G_j+A_{jk}G_i=-H_{ijk}D.}

Multiplying by $G_i$ yields $D(M_i$ $A_{jk}-2A_{ij}A_{ik})=0$. The four-exterior coefficient, multiplied by $D$, gives

\eqn{D(A_{12}A_{34}+A_{13}A_{24}+A_{14}A_{23})=0}

after numbering I by 1,2,3,4. These identities imply

\eqn{R_{ij}=G_i^2 A_{ij}=D M_i A_{ij}=D M_j A_{ij}=R_{ji}. \qquad\text{(1)}}

Indeed take the ordinary quartic polynomial with values in five-forms

\eqn{D\left(\sum_{i<j} A_{ij}(t_i-t_j)^2\right)^2.}

The coefficients of every three- or four-index monomial vanish by the two preceding identities. For example the coefficient on $t_i^{2}t_jt_k$ is $-4D(M_i$ $A_{jk}-2A_{ij}A_{ik})$. The polynomial is invariant under common translation, so the sum of its four derivatives is zero. Comparing $t_i^{2}t_j$ and $t_i$ $t_j^{2}$ shows the two coefficients on $t_i^{3}t_j$ and $t_i$ $t_j^{3}$ are equal, as each multiplied by three is minus twice the $t_i^{2}t_j^{2}$ coefficient. They are $-4D$ $M_i$ $A_{ij}$ and $-4D$ $M_j$ $A_{ij}$, proving (1).

Fix $j$. On adjoining $j$ to $Y$ the three remaining links are $G_i+x_j$ $A_{ij}$, with cubes $3x_j$ $R_{ij}$. The three $R_{ij}$ are independent by Section~\ref{p:independence}. In particular the three incident $A_{ij}$ for fixed $j$ are independent by (1), since they are multiplied by the same $G_j^{2}$. Write $S_j$ for the span of the three $R_{ij}$.

\subsubsection{Constraints on the complementary cubics}

For a nine-point anchor, write $P_i$ for the three restricted links and $F$ for the nine-point cubic. Every $P_i^{3}$ is killed by the three pair rows of that anchor, by the Euler rows $E_p$ $P_k$ of each of its three links and by $E_p E_q$ $F$ for distinct $p,q$, where $E_p$ is the operator retaining terms containing $p$.

For completeness, the single- and two-anchor-variable terms of the square give $FP_i=0$ and $P_iP_j$ equal to minus $F$ times the corresponding pair row. Multiplying the three-variable equation by $P_i$ gives the opposite pair row times $P_i^{2}$ equal to twice $F$ times the two incident pair rows. Multiplying again by $P_i$ kills the result. The full link has fourth power zero by extracting any triple off it from the single-link zero product. Each eight-set misses such a triple. Its fourth-power equation at the two other anchor singleton coefficients gives the incident rows times $P_i^{3}$ zero, and $P_i^{4}=0$. The operator $E_p$ is a derivation in the square-zero algebra. Applying it to $FP_i=0$ and multiplying by $P_i$ gives $(E_p F)P_i^{2}=0$. Applying it to $P_iP_k$ and multiplying by $P_i^{2}$ gives $(E_pP_k)P_i^{3}=0$ for $k\ne i$, using the mixed cubic identities, while for $k=i$ use $P_i^{4}=0$. Applying $E_p E_q$ to $FP_i=0$ and multiplying by $P_i^{2}$ gives the asserted second-row equation since both first-row terms vanish.

Return to $Y$ of size eight. Complementation of a five-form $R$ gives an ordinary multiaffine cubic $U$ with coefficients $U_{abc}=R_{Y\setminus\{a,b,c\}}$. In the following, all differentiations of $U$ refer to the ordinary polynomial ring. For $R=R_{ij}$, both extensions by $i$ and by $j$ can be used. By the preceding constraints and (1), $U$ is killed by directional differentiation along every $A_{kl}$ except possibly $A_{ij}$, and

\eqn{\partial_p \partial_{(G_k)_p} U=0}

for all four $k$ and every $p$, where $(G_k)_p$ denotes the neighboring row at $p$. Indeed the two triples of anchor labels obtained by omitting $i$ and $j$ have union all four labels, and their two sets of pair rows cover the other five pair rows. The derivative statements follow directly from the complementary indexing.

For any $R$ in $S_j$ every nonzero derivative $\partial _p\partial _q$ $U$ has support at least four. Use the extension by $j$, in which $x_j$ $R$ is a combination of the three cubes. Its nine-point complement is the same cubic $U$, independent of the variable $x_j$. For a pair $p,q$ in $Y$ take the five anchored labels consisting of the other three exterior labels and $p,q$. The linear vector $\partial _p\partial _q$ $U$ on their seven remaining labels lies in the kernel of the five-anchor matrix. For a pair of the three exterior labels, this is the first directional equation above at the coefficient pq. For a pair with exactly one exterior label it is the corresponding Euler row evaluated at the other label. For $p,q$ themselves it is the second Euler equation. The five-anchor lemma applies. The entry at $j$ is zero automatically. No claim is needed here for a combination outside one $S_j$.

\subsubsection{Essential dimension at most four}

We record an elementary classification. A nonzero multiaffine cubic $U$ on at most eight variables with this minimum derivative support has essential dimension at least four. Here essential dimension is the number of variables of its minimal ordinary linear quotient, equivalently the codimension of the subspace of constant directions killing $U$. In essential dimension four, all eight variables are used in four pairs. After rescaling, $U$ is an ordinary cubic on the four pair sums, with all its four squarefree cubic coefficients nonzero.

To prove this, write $U$ as an ordinary form on its essential quotient. Pick a basis in that quotient from the images of the original coordinate vectors. In this basis the form is multiaffine, since every second derivative in such a vector is zero. Each remaining coordinate image $v$ must also satisfy the vanishing of its second directional derivative. Essential dimension below three gives the zero cubic. Dimension three gives $XYZ$, whose allowed coordinate images lie on the three axes or are zero. Differentiating in two occupied axes shows the remaining axis must have at least four labels, impossible for all three axes.

In dimension four, a multiaffine cubic with one or two terms uses at most three essential linears. With three terms it has the form $X$ times a nonsingular ternary quadratic $Q$ because the remaining three pair coefficients are all nonzero. Its allowed directions lie either on the X-axis or in the three-dimensional complementary hyperplane on the cone $Q=0$, by differentiating twice. Choosing two cone basis directions whose pairing is nonzero shows the axis carries at least four labels. Taking an axis and a cone basis direction then gives a nonzero derivative supported on at most three other labels, impossible. With all four coefficients nonzero, normalize to the sum of the four cubic monomials by diagonal scaling. A direction with exactly two or three nonzero entries has a nonzero second directional coefficient formed from one pair of those entries, taking the coefficient of a third active coordinate in the three-entry case and an inactive coordinate in the two-entry case. With all four entries nonzero, the equations say the sum of the reciprocals in every triple vanishes, impossible by subtraction and characteristic zero. Thus only the axes and zero are allowed. The derivative at any two distinct axes uses precisely the union of the remaining two axis classes. Every pair of classes must therefore have at least four labels together. Their total is at most eight, forcing four classes each of size two and no other labels.

Let $\Omega $ be the span of the six $A_{ij}$. For fixed $i,j$, if the five other rows have rank at least four, then the complement of $R_{ij}$ has essential dimension at most four. In the resulting four-pair case, scale the square-zero variables so that the complementary cubic uses pair sums. This is legitimate because diagonal scaling in the original algebra changes the complement by inverse scaling up to an overall scalar, and all row equations are preserved. For each vertex $p$, the derivative $\partial _p$ $U$ on the remaining three pair sums is a nonsingular ternary quadratic, again by the three nonzero pair coefficients. The mixed Euler row equation therefore forces the row of every $G_k$ at $p$ to have zero sum on every other pair. By symmetry a cross-pair block is a scalar multiple of $(x-y)(z-w)$, and the internal edges are multiples of xy on each pair $x,y$.

In any monomial product contributing to $G_i^{2}$ $A_{ij}$ with a prescribed whole pair and one vertex from each other pair, at least two of the three singleton pairs receive their single factor from $G_i^{2}$. In each of them that factor is a multiple of the difference. Summation over the choices of the singleton variables therefore gives zero. This contradicts the explicit complement, in which the eight choices for those singleton pairs have the same nonzero coefficient. Thus every five-row subset has rank at most three. As the six rows include independent incident triples, $\Omega $ has dimension exactly three and every five-row subset spans it.

\subsubsection{Completing the diagonal of each link matrix}

Each $U$ for $R$ in $S_j$ is now killed by $\Omega $. First remove all $b$ labels whose individual coordinate direction belongs to $\Omega $. All the $U$ then already omit those variables. Write $\Omega _0$ for the restricted rows on the $n=8-b$ remaining labels. This space has rank $r=3-b$, no individual coordinate direction by subtracting the removed coordinates, and no zero column since there is a full row. In particular $b\le 2$ and $n-r=5$. We will treat both $b=0$ and $b>0$.

For each remaining $p$ the derivative $\partial _p$ on the three-dimensional space of these $U$ is injective. Indeed $\Omega _0$ off $p$ still has rank $r$. If $\partial _p$ $U=0$ for any nonzero $U$, the quotient dimension is at most $n-1-r=4$ on at most seven variables. The preceding classification requires eight labels in essential dimension four, so this is impossible. It follows that the three projected quadratics $\partial _p$ $U$ are independent. Any nonzero one has rank at least three. A multiaffine quadratic of essential rank two is a product of two independent linears with disjoint supports, by choosing an essential basis from the labels. Its nonzero first derivatives must each have at least four entries, which would require eight variables rather than seven. Smaller rank cannot support a nonzero multiaffine quadratic. The quadratics are killed by $\Omega _0$ off $p$ and by the neighboring row of each $G_k$ at $p$ (by the two extensions for each $R_{ij})$. If such a row were outside the span of $\Omega _0$ off $p$, they would all live in dimension at most $n-1-(r+1)=3$. Dimension below three is already excluded by the rank bound. In dimension three choose a basis from the images of the coordinate vectors. All the symmetric bilinear forms in this family have zero diagonal, since the original quadratics were multiaffine. Their determinants are twice the products of the three off-diagonal entries. A nonzero combination of two independent forms can be chosen to cancel one such entry. The resulting singular form contradicts the rank bound. This proves that every neighboring row off its diagonal on the surviving labels is a restriction of $\Omega _0$.

Take an r-by-n basis matrix $H_0$ of $\Omega _0$. Write $G_k^0$ for the n-point restriction and complete each $G_k^0$ to a symmetric matrix by filling its diagonal with the values of those row extensions, giving $G_k^*=T$ $H_0$. The off-diagonal entries are symmetric, hence the completed matrix is symmetric. If $J$ is a right inverse of $H_0$, the matrix $J^{\top}$ $G_k^*$ $J$ is symmetric and

\eqn{H_0^{\mathrm T}(J^{\mathrm T} G_k^* J)H_0=G_k^*}

since $G_k^*$ $J$ $H_0=G_k^*$. Ignoring the diagonal expresses $G_k^0$ as a homogeneous quadratic in the $r$ generators of $\Omega _0$. In passing from a symmetric matrix to the quadratic one divides by two.

If $b=0$, each $R_{ij}=G_i^{2}$ $A_{ij}$ is thus a homogeneous degree-five substitution on $\Omega $, killed by $\Omega $. If $b>0$, choose any removed $p$. Since every $R_{ij}$ is killed by $x_p$ we have

\eqn{x_p G_i^2 A_{ij}=0}

for all $j\ne i$. Taking the coefficient at $p$ and restricting to the $n$ surviving labels shows $(G_i^0)^{2}$ is killed by $\Omega _0$, because the incident rows span $\Omega $. This is a homogeneous degree-four substitution on $\Omega _0$ and is nonzero since a complete graph on at least six points cannot have square zero by the square-zero classification of quadratics.

\subsubsection{No nonzero substitution of the stated degrees is killed by the row space}

Write $h_i$ for the nonzero columns of $H_0$. Let $m$ be the degree of the substitution $R$ just obtained. Thus $(r,n-m)$ is (3,3), (2,3) or (1,2). Polarization gives a symmetric m-linear form $F$ with $R_I=F(h_i:i\in I)$ for each m-set I, absorbing the factorial. For $R_I$ nonzero define a linear operator

\eqn{S_I(v)=\sum_{i\in I} h_i F(h_{I\setminus i},v).}

Its trace is $mR_I$. The coefficient on I together with a label $j$ outside I in the equations $\Omega _0$ $R=0$ gives

\eqn{S_I(h_j)=-R_I h_j.}

Let $J$ be the complementary labels. If their columns span the r-dimensional space, the trace is also $-rR_I$, impossible. When $r=1$ this is automatic. When $r=2$, the only remaining case has all complementary labels in a single direction, handled below. When $r=3$, suppose the three labels give distinct directions spanning a plane $V$. For every $j$ in $J$ the two remaining columns still span $V$. Replacing $j$ by $i$ outside $V$ in the complementary labels would produce an independent complementary triple and thus a zero coefficient. Consequently the restriction of $S_I$ to $V$ has only summands whose $h_i$ lie in $V$, giving trace equal to the number of such $i$ times $R_I$. It must also have trace $-2R_I$, impossible. If $J$ consists of a repeated direction a and an independent direction $b$, take $j$ of direction a. Only $h_i$ parallel to a or $b$ can contribute now, since all other replacements give one of the two excluded cases. Project the displayed equation to the a slot along $b$. Each $h_i$ parallel to a contributes $R_I$ $h_j$ and the result cannot be $-R_I$ $h_j$. Finally if all of $J$ is in one direction, only replacements with that same direction can contribute. A replacement by any other direction would give a spanning set for $r=2$ or the preceding repeated-direction case for $r=3$. The identical count excludes this case. This contradicts the nonzero substitution and finishes the proof.

\subsection{Minimum support five and a dimension bound}\label{p:fiveplus}

Return to the matrix $B_A$. Suppose a kernel vector has support $S$ of size four. Use $Y=A\sqcup Z$ with $|Z|=3$ and $Q=\sum_{i\in S}b_i G_i$ as before. The preceding argument on four links gives $Q\ne0$. Again extend $A$ to a maximal independent set. For six points there are two exterior vertices, and their links add to zero on those six by the middle-degree argument. This gives two dependent columns for the matrix of any five of those six points, already excluded. Thus the three rows $M_1,M_2,M_3$ into $A$ are nonzero and have nonzero product by the same five-point substitution test. Now

\eqn{Q^3=6x_Z M_1M_2M_3=\sum_{i\in S} b_i^3 G_i^3.}

Its complement on $Y$ is a nonzero ordinary quadratic on $A$, with symmetric zero-diagonal matrix $R$. Each row $R_a$, extended by zeros, belongs to $\ker B_{S\cup\{a\}}$ by the cube formula. Indeed, for $a\in A$ the extended row on $Y\setminus\{a\}$ is $\sum_{i\in S}b_i^3 b_i^{S\cup\{a\}}$. For a coordinate $t$ this follows by extracting $Y\setminus\{a,t\}$ in the preceding cube identity. In particular the coordinates in $Z$ vanish since every term of $Q^3$ uses all of $Z$. The support bound used here is only four. Every nonzero row must use all four other labels, hence all off-diagonal entries are nonzero. The six pair rows $L_{ij}|_A$ for $i,j\in S$ belong to $\ker R$.

We show $\operatorname{rank}R\ge4$. If the linear annihilator of $D_A$ has dimension one, its generator is full since the complementary product has full support. Up to diagonal congruence and a scalar $R$ has all off-diagonal entries one and rank five. In dimension two normalize a basis to $1,t$ with all $t_a$ distinct. Rescaling changes a complementary matrix by inverse diagonal congruence and a scalar. For $\{c,d,e\}=A\setminus\{a,b\}$ we have

\eqn{R_{ab}=f(t_c,t_d,t_e)=(z_a-z_b)/(t_a-t_b).}

Indeed the polarization $f$ is symmetric multiaffine and for the elementary symmetric polynomial $e_j$ take $z_a=-e_{j+1}(t|_{A\setminus\{a\}})$. Thus $TR-RT$ has rank at most two for $T=\operatorname{diag}(t)$.

Rank below three is excluded by principal minors. In rank three the symmetric factorization of $R$ gives five distinct null directions of a nonsingular ternary form. Parametrizing its conic $XZ-Y^2=0$ away from infinity gives $R_{ab}=w_aw_b(s_a-s_b)^2$ with distinct $s_a$ and nonzero $w_a$. Then $V=\operatorname{im}R=\langle w,ws,ws^2\rangle$. Choose $P$ invertible with $PV$ the first three coordinate directions. Then $R'=PRP^{\mathrm T}$ has invertible leading three-by-three block $R_0$ and zero elsewhere. Put $T'=PTP^{-1}$. The transformed commutator is $T'R'-R'(T')^{\mathrm T}$, whose lower-left block is $T'_{21}R_0$ of rank $k=\dim(V+TV)-3$. The lower-right block vanishes. Choosing an invertible $k$-minor of the lower-left block and the transposed positions in the upper-right block gives a nonsingular $2k$-minor. Hence $2k\le2$. Thus $\dim(V+TV)\le4$.

Two independent polynomial pairs $(a,b)$ of degrees at most two satisfy $a(s_i)+t_i b(s_i)=0$. Their cross determinant vanishes at five values, hence identically. Both pairs are polynomial multiples of one coprime pair of degree at most one, since the multipliers are independent. Degree zero would force a nonzero multiplier of degree at most two to vanish at four or more nodes. In degree one the multipliers span all affine polynomials. Thus $t_i$ is one fractional linear function of $s_i$, with no pole at a node. After diagonal congruence the commutator is proportional to $((s_a-s_b)^3)$, of rank four by the four-column Vandermonde matrix and the nonsingular anti-diagonal coefficient matrix. This contradiction proves the rank assertion.

The six pair rows must then be multiples $c_{ij}L$ of one full row. On $A$ we have

\eqn{L(c_{ij}G_k+c_{ik}G_j+c_{jk}G_i)=-h_{ijk}D_A.}

As multiplication by $L$ is injective, the four bracketed forms span one dimension. Their coefficient matrix indexed by omitted label is symmetric with zero diagonal and nonzero complementary edge entries, hence has rank at least three. Thus the four $G_i|_A$ span at most two dimensions, giving a dependence of at most three columns of $B_A$. This proves minimum support five, denoted by S5.

\subsubsection{Interchanging disjoint five-sets}

The vectors $b_i^A$ span at most two dimensions. To prove this, let $b$ in the kernel have support a five-set $S\subset T$ with omitted labels $x,y$. On $A\cup\{x,y\}$ put $G_i=H_i|_{A\cup\{x,y\}}$ for $i\in S$ and $G=\sum b_i G_i$. Every edge of $G$ meets $x$ or $y$. Since $b_i^2G_i^3=G^2G_i$, every term of $G_i^3$ uses both $x,y$. Thus $b_i^S$ is supported on $A$ and, if nonzero, uses all of $A$.

If the $b_i^A$ span at least three dimensions, the kernel has dimension exactly three by S5 (projection to any three entries is injective). Every five-set $S\subset T$ occurs as support by zeroing the other two coordinates. If some $b_i^S$ is nonzero, reverse the argument. Indeed a nonzero $b_i^S$ has support all of $A$ by S5. It therefore plays the role of $b$ for the ordered pair $(S,A)$, with the same two unused labels. This puts every $b_j^A$ on $S$. Any two independent vectors supported there admit a nonzero combination with one more zero, contradicting S5. So all these $b_i^S$ vanish. Take three anchors in $T$, leaving four points $Z$ there. No complementary cubic uses two points $u,v\in Z$ in a term. For $S=J\cup\{u,v\}\subset T$ those two derivatives give precisely the vectors $b_i^S$ for $i\in J$. A mixed second derivative at a point of $Z$ and one of $A$ therefore uses at most four points, and vanishes by S5. A pure cubic on $A$ is then impossible by S5 as well. This contradicts nonzero cubes. Taking $A=J\cup\{u,v\}$ proves $\dim\partial_u\partial_v\mathcal U\le2$.

\section{Twelve points. The geometry of the columns}\label{app:geo}

\subsection{Existence of a rank-three anchor}\label{p:anchor-rank}

First, the three rows $A_i$ opposite the anchors are pairwise nonproportional. With the quadratic links $G_i$, if $A_j=\lambda A_i$ then $A_i(G_i^2-2\lambda DA_k)=0$. Full linear injectivity on nine points in degree four gives $G_i^3=0$, impossible.

Fix a pair $i,j$ and rescale its row to the sum $L$ on the ten other points. Write $H=D+x_i P+x_j Q+x_ix_j L$. We have $PQ=-LD$, $PD=QD=0$, $P^2Q=PQ^2=0$, and $P^4=Q^4=LP^3=LQ^3=0$ by the fourth powers of full links. Every combination $Z$ satisfies $Z^4=LZ^3=0$. If no third anchor gives rank three, nonproportionality gives nonzero $a_k,b_k$ with

\eqn{Q_{kt}=a_k P_{kt}+b_k,\qquad (a_k-a_t)P_{kt}=b_t-b_k\quad(k\ne t).}

Equal $a$-values therefore coincide with equal $b$-values.

If three labels share a class, let $e$ be their sum, $y$ the sum of the remaining seven variables. Then $Z=(Q-aP)/b=L^2/2+V$ with $V$ supported on the seven. The $e^3,e^2$ coefficients in $8LZ^3=0$ give

\eqn{35y^4+60y^2 V+12V^2=0,\qquad21y^5+60y^3 V+36yV^2=0.}

Subtracting three times $y$ times the first gives $-12y^3(7y^2+10V)=0$. Injectivity gives $V=-7y^2/10$ and then $-28y^4/25=0$. A class of size two $u,v$ gives $P_{ut}=P_{vt}$ outside the class. Including $j$, the two corresponding rows for $i,u,v$ coincide, also impossible.

Thus all ten nodes $a_t$ are distinct. With $b(a_t)=b_t$, $g(x)=xb(x)$, use divided differences $f[S]=\sum_{i\in S} f(a_i)/\prod_{j\in S\setminus\{i\}}(a_i-a_j)$. Then $P_{kt}=-b[k,t]$ and $Q_{kt}=-g[k,t]+b_k+b_t$. For disjoint oriented pairs $u=(p,q),v=(r,s)$ set $\delta_u=a_p-a_q$ and $\Delta A=A_{pr}-A_{ps}-A_{qr}+A_{qs}$. The recurrence in each slot gives $\Delta P=-\delta_u\delta_v b[u\cup v]$ and analogously for $Q,g$.

Match any eight labels into pairs. Take the alternating difference over the sixteen choices of one endpoint per pair in $PQ=-LD$. The right side vanishes since $L$ is constant. Dividing by the four nonzero differences leaves the sum over the three unordered cuts into two unions of pairs of

\eqn{\beta(S,T)=b[S]g[T]+g[S]b[T].}

The $105$ by $35$ matching versus cut incidence matrix $M$ has $M^\top M=9I+A$. Different cuts share a matching just when representative sides intersect in two points, and then share exactly one. Hence $A$ has valency $18$. For intersection $r=1,2,3$ the common neighbors number $\frac12\sum_{j=0}^2\binom rj^2\binom{4-r}{2-j}^2=9$, by selecting $j$ vertices in each size-$r$ cell and $2-j$ in each other cell, modulo complements. Thus $A^2=9I+9J$ with $J$ all ones. A vector killed by $9I+A$ sums to zero, hence $81v=9v$. This proves $\beta(S,T)=0$ for every disjoint pair of four-sets.

Neither $b$ nor $g$ can have all third differences zero. Interpolation would make it quadratic and the corresponding graph additive, of the form $LN$. Then $L^4N^3=0$ forces $N^3=0$, contradicting completeness. Choose $S$ with $b[S]\ne0$, put $r=g[S]/b[S]$ and let $Y$ be the complementary six nodes. On $Y$ the data $(x+r)b$ agree with a quadratic $p$ by vanishing third differences.

If $p(-r)\ne0$, then $b$ on $Y$ is affine plus a nonzero multiple of $1/(x+r)$. Every four-set there has nonzero third difference, since that of the reciprocal is $-1/\prod_{t\in T}(a_t+r)$. Given three nodes of $S$ and one of $Y$, choose a four-set of $Y$ disjoint from these. Orthogonality gives zero third difference of $(x-r)b$ on the new four-set. This also holds on $S$, so $(x-r)b$ is quadratic on all nodes. If $r=0$, this contradicts the test for $g$. Otherwise subtraction on $Y$ makes $b$ quadratic there, impossible.

If $p=(x+r)\ell$ and $b$ differs from $\ell$ at the node $-r$ of $Y$, use four-sets of $Y$ containing this exception. All have nonzero third difference. The preceding interpolation works away from the exception. Since $(x-r)b$ agrees with $(x-r)\ell$ at five nodes, $b=\ell$ except possibly at $\pm r$. On eight labels $P$ is therefore a nonzero constant, contradicting $P^4=0$.

Finally if $b=\ell$ on $Y$, take any two deviations in $S$ and adjoin to each a different half of $Y$. The ratios of the third differences of $g,b$ on these two sets are the respective abscissae, by subtracting $x\ell,\ell$. Thus the two abscissae sum to zero. Three deviations are impossible, so again $P$ is constant on eight labels. This proves existence for every fixed pair.

\subsection{The repeated-column obstruction on nine labels}\label{p:repeated}

This is a linear statement in characteristic zero. Its application uses a minimum-support bound, denoted (S5), established in Section~\ref{p:fiveplus}.

Let $C$ be a rank-three matrix on nine columns with no zero column. Let $\mathcal U$ be a three-dimensional space of ordinary homogeneous multiaffine cubics killed by directional differentiation along every row of $C$. Assume

\par\noindent$\bullet$\enspace (S5) For every $U\in\mathcal U$ and all distinct labels $i,j$, the linear form $\partial_i\partial_j U$ is either zero or has at least five nonzero coefficients.

\par\noindent\textbf{Claim.}  No two columns of $C$ are projectively equal.

In the application, $\mathcal U$ is spanned by the three complements of the anchor link cubes. Their independence and the row annihilations are separate inputs. The minimum support of each pair derivative follows if the corresponding five-anchor matrix has no nonzero kernel vector of weight at most four.

\subsubsection{Preliminary facts}

For a label set $A$, let $D_A=\sum_{a\in A}\partial_a$, and let $S_A$ multiply by $\sum_{a\in A} x_a$ with square terms discarded. On the vector space of homogeneous multiaffine forms of degree $d$ on $n=|A|$ labels,

\eqn{D_AS_A-S_AD_A=(n-2d)I.}

Indeed the operations at distinct labels commute, and the commutator at one label multiplies a monomial by $+1$ if absent and $-1$ if present. Over the reals the two operators are adjoint for orthonormal monomials, so $D_A$ is injective for $2d>n$ and $\ker D_A=\ker S_A$ for $2d=n$. These statements concern matrices with rational entries, so hold in every characteristic-zero field by row reduction. Full-support directions can be normalized to $D_A$ by coordinate scaling. Decomposing according to monomials outside $A$, the same conclusions hold coefficientwise.

For middle degree $d=n/2$, a form $F$ killed by $D_A$ has $F_{T^c}=(-1)^d F_T$ for every $d$-subset $T$. In fact $F(x+\mathrm{1})=F(x)$, and evaluating at $x=-\mathrm{1}_T$ proves the identity. Thus for $n=4$ opposite edge coefficients agree and the three values sum to zero by the derivative at a vertex. Two edges sharing a vertex determine every coefficient. For $n=2$ the middle kernel is spanned by a difference of the variables.

A second middle-degree observation will be useful. Write $D_t=\sum t_i\partial_i$. If $F$ is killed by $D_A,D_t$ in middle degree, it is killed also by the individual deletion sums on every class of equal slopes $t_i$. Indeed $S_A F=0$, so $J=[D_t,S_A]$ kills $F$, and $J$ acts on the monomial indexed by $T$ by $\sum_i t_i-2\sum_{i\in T}t_i$. Hence $[J,D_v]=2D_{tv}$ for componentwise multiplication $tv$. Induction and polynomial interpolation give the individual deletion sums. In any nonzero class-multidegree, each class contributes at most half its size by injectivity, thus exactly half because the totals agree. Each class therefore has even size. The kernel dimension on such a multidegree is the product of the individual middle-kernel dimensions, by taking bases in each factor.

A linear space on $n$ coordinates whose nonzero vectors all have at least $d$ nonzero entries has dimension at most $n-d+1$ if $n\ge d$, and zero otherwise. Restricting to any $n-d+1$ coordinates is injective.

\subsubsection{Removing a repeated class}

Suppose $E$ is an entire projective class of size $m\ge2$. Set $Y=E^c$. Scaling variables and changing the row basis, the three directions can be written

\eqn{D_E+T_Y,\quad M_Y,\quad N_Y,}

where $M_Y,N_Y$ are independent and their two-row matrix on $Y$ has no zero columns. Indeed, quotient the column space by the direction of the repeated column, then normalize the remaining nonzero entries on $E$. The support condition is invariant under these changes. In particular $m\le7$. A full direction on $Y$ occurs in the span of $M_Y,N_Y$ because the field is infinite, so the $Y$-degree of every $U$ is at most $\lfloor |Y|/2\rfloor$.

\par\noindent$\bullet$\enspace $m=7$. The two directions on $Y$ force independence of both variables. Any nonzero pair derivative then uses all remaining five labels of $E$. From any nonzero coefficient one obtains nonzero coefficients on every triple by exchanging one label at a time. Thus evaluation at any fixed triple of $E$ is injective on $\mathcal U$, a contradiction.
\par\noindent$\bullet$\enspace $m=6$. The expression is $U=U_0(E)+\ell(Y)K(E)$ for a fixed nonzero linear form $\ell$, unique up to scale, killed by the two directions on $Y$. If $K=0$, every pair derivative is supported on at most four labels, so $U=0$. Choose $r$ with $\ell_r\ne0$. For each $e\in E$, the derivative $\partial_r\partial_e U=\ell_r\partial_e K$ is zero or full on the remaining five labels. Thus a nonzero $K$ has every edge nonzero, so its space has dimension at most one.
\par\noindent$\bullet$\enspace $m=5$. On the four labels of $Y$, the common kernel on multiaffine quadratics has dimension at most one. Indeed the quadratics descend to the two-dimensional quotient by the two directions. Two coordinate images forming a basis of the quotient impose the two independent diagonal vanishing conditions. The part of $Y$-degree two is therefore $R(Y)J(E)$ for a fixed quadratic $R$, or is identically zero. Taking a pair in $Y$ with nonzero coefficient in $R$ shows that any nonzero $J$ is full on $E$, giving image dimension at most one. If the degree-two part vanishes then mixed pair derivatives are supported on at most four labels, hence vanish. The pure $E$ part also vanishes by (S5), so the degree-two part determines $U$.
\par\noindent$\bullet$\enspace $m=4$. The $Y$-degree is at most two. Every $Y$-pair derivative uses only $E$, hence vanishes. Mixed derivatives then use at most three labels, hence vanish. A pure $E$ cubic is also excluded.
\par\noindent$\bullet$\enspace $m=3$ or $m=2$. Restriction to $Y$ is injective. For a form with zero restriction, each $Y$-pair derivative uses only $E$, hence vanishes. Mixed derivatives now use only $E$, hence vanish, and no nonzero pure $E$ cubic is allowed. When $m=3$, the restriction is in the six-point middle kernel of two independent directions. Normalize the two rows to $D_Y,D_t$. At least two classes occur. The middle-degree observation permits only sizes $4+2$ or $2+2+2$, giving dimension at most two. This contradicts injectivity.

\subsubsection{A class of size two}

For $m=2$, the restrictions $F=U|_Y$ constitute a three-dimensional space of multiaffine cubics on seven labels killed by two independent rows with no zero column. Since only two coordinates are lost,

\eqn{\qquad\text{(S3)} \partial_r\partial_sF=0 \quad\text{or}\quad |\operatorname{supp}(\partial_r\partial_sF)|\ge3.}

Let $X$ be a largest projective class of the two-row matrix on $Y$, $k=|X|$, and $Z=Y\setminus X$. Then $1\le k\le6$. The directions normalize to $D_Z,D_X+T_Z$, since a row vanishing at $X$ is full on $Z$, and a complementary row is full on $X$.

\par\noindent\textbf{$k=1$.}  In this case the two directions alone give dimension at most one. To see this, take two pivot labels, put the row matrix in the form $[I_2\mid A]$, and write the pivot variables as $u,v$ and the remaining variables as $y$. The rows $a,b$ of $A$ are full and their columns pairwise projectively distinct. Translation invariance gives

\eqn{F(u,v,y)=G(y-ua-vb),\qquad G(y)=F(0,0,y).}

The cubic $G$ on five variables is multiaffine and $D_a^2G=D_b^2G=0$. Its gradient and value vanish at both $a,b$, since for cubics $D_a^2G(y)=2\sum y_i\partial_iG(a)$, and Euler's identity applies. Thus its complementary quadratic $G^*(y)=(\prod y_i)G(1/y)$ has zero gradient at both coordinatewise reciprocal points by the chain rule. It is killed by differentiation in those two directions. Their columns remain pairwise distinct projectively. Repeat the pivot argument on $G^*$, now obtaining a multiaffine quadratic on three variables with zero values at the two new full rows. Complementing it gives a linear form vanishing at the two reciprocal rows, which are independent because the three column ratios are distinct. This space has dimension one. All maps were injective.

\par\noindent\textbf{$k=2$.}  Since $D_Z F=0$, the $Z$-degree is at most two. Every $Z$-pair derivative is supported on $X$, violating (S3) unless zero. For any remaining nonzero form let $r\le1$ be its highest $Z$-degree. The equation for $D_X+T_Z$ forces $D_X$ to kill this top component, of $X$-degree $3-r\ge2$, impossible.

\par\noindent\textbf{$k=3$.}  Again the $Z$-degree is at most two and the degree-two part determines $F$, by the same highest-degree argument since $2>3/2$. This part is $\sum_{i\in X} x_iK_i(Z)$, with each $K_i$ in the four-point middle kernel. A fixed pair in $Z$ yields a vector on $X$ whose nonzero instances are full by (S3), so its image dimension is at most one. Two pairs meeting at a vertex determine every $K_i$, bounding the dimension by two.

\par\noindent\textbf{$k=4$.}  Here the $Z$-degree is at most one, so

\eqn{F=G(X)+\sum_{i\in Z}x_i K_i(X),\qquad D_X K_i=0,\quad D_XG=-\sum_{i\in Z}t_iK_i.}

Hence $D_X^2G=0$. On four labels $D_X^2$ on cubics is injective. Indeed, indexing triples by the omitted vertex, its matrix is twice the all-ones matrix minus twice the identity. Thus $G=0$. Evaluating at a pair of $X$ now produces a vector on $Z$ with image dimension at most one by (S3). Two such pairs meeting at a vertex determine every $K_i$, again a contradiction.

\par\noindent\textbf{$k=5$.}  Write $Z=\{s,t\}$, using the same letters for the variables. Subtracting a multiple of $D_Z$, the other direction is $D_X+\delta\partial_s$. Thus

\eqn{F=G(X)+(s-t)K(X),\quad D_XK=0,\quad D_XG=-\delta K .}

The map $D_X$ from cubics to quadratics on five labels is bijective by injectivity and equal dimensions. The commutator formula gives $D_XS_XK=K$, so $G=-\delta S_XK$. If $\delta=0$, a nonzero edge of $K$ gives a derivative of $F$ supported on two labels, impossible. Assume $\delta\ne0$. The space $\mathcal K$ of the quadratics $K$ has dimension three.

For $i\in X$, row $i$ of $K$ is $\partial_i\partial_s F$, on the four labels $X-i$. Its image has dimension at most two by (S3). Thus some nonzero $V_i\in\mathcal K$ has zero row $i$. Every edge of $V_i$ off $i$ is nonzero, since every nonzero row must contain all other three available labels. The kernel of row $i$ is consequently a line. Any three $V_i,V_j,V_l$ are independent because $V_i,V_j$ have different supports, and evaluation at the edge $ij$ kills both but not $V_l$. Fix a volume form on $\mathcal K$. For $i\ne j$ there exist nonzero constants $w_{ij}=-w_{ji}$ with

\eqn{K_{ij}=w_{ij}\det(V_i,V_j,K),}

because the left functional has precisely the two-dimensional kernel spanned by $V_i,V_j$.

On that kernel,

\eqn{\partial_i\partial_j F =-\delta\sum_{l\in X\setminus\{i,j\}}(K_{il}+K_{jl})x_l .}

This linear map has image dimension at most one by (S3), and neither $V_i$ nor $V_j$ maps to zero. Comparing their images, the ratios $w_{jl}/w_{il}$ are constant for all $l$ outside $i,j$, because $\det(V_j,V_l,V_i)=-\det(V_i,V_l,V_j)$ is nonzero. Take four distinct $a,b,c,d$ and put $A=w_{ab}w_{cd}, B=w_{ac}w_{bd}, C=w_{ad}w_{bc}$. Proportionality for rows $a,b$ gives $B=C$, for $a,c$ gives $A=-C$, and for $a,d$ gives $A=B$. All three products are nonzero in characteristic zero, a contradiction.

\par\noindent\textbf{$k=6$.}  The variable on $Z$ does not occur. Every $F$ is in the six-point middle kernel of $D_X$. For any $i,j\in X$, $i\ne j$, the map $F\mapsto\partial_i\partial_j F$ uses the remaining four labels and has dimension at most two by (S3). Choose nonzero $F$ in its kernel. By complementary antisymmetry, no triple omitting both $i,j$ occurs either. Hence $F=x_iK+x_jL$ on those four remaining labels. The constant-in-$i,j$ part of $D_X F=0$ gives $L=-K$. A nonzero edge of $K$ yields a pair derivative supported just on $i,j$, a contradiction.

This exhausts the possible repeated classes and proves the claim under (S5).

\subsection{Lines of intermediate size}\label{p:medium}

Take any rank-three anchor matrix $C$. Its nine columns are distinct projectively by the preceding argument. Suppose a line contains exactly $e=4,5,6$ columns indexed by $E$, with complement $F$. There is a row combination supported precisely on $F$. By half-support applied before complementation, each $U\in\mathcal U$ has degree at most $\lfloor |F|/2\rfloor$ in $F$.

For $e=4$ the layer of degree two in $F$ vanishes because two derivatives there leave only $E$, contradicting S5 for any nonzero value. For $e=5$, normalize the row on $F$ to the sum. Each $E$-coefficient of the degree-two layer has zero row sums on four points. Two adjacent edge entries determine it (opposite entries agree and the three incident entries sum to zero). Each of these two edge functionals with values in linear forms on $E$ has image dimension at most one by S5, since a nonzero value must have all five coordinates nonzero. Thus some nonzero $U$ has no such layer. In both cases a mixed second derivative now uses at most $e-1\le4$ points and vanishes. The pure $E$ cubic also vanishes by S5.

For $e=6$, write $U=U_0(E)+\sum_{f\in F}x_f K_f(E)$. Each nonzero $K_f$ is complete, since every nonzero row must use all five remaining points. Thus each $K_f$ ranges in at most one dimension. The full relation on the three $K_f$ shows that together they have image dimension at most two. A nonzero $U$ killing all three would be pure on $E$, impossible by S5.

If no four columns are collinear, the next two arguments exclude the configuration. Indeed if every seven lie on a conic then all nine do, as otherwise six independent evaluation rows on quadratics could be extended to seven. A reducible conic covers at most six of these points. Apply the conic argument to any one restricted link, using its neighbor-row equations and nonzero cube.

\subsection{Seven-point tests for distinct three-row columns}\label{p:seven}

Let $C$ be a rank-three matrix with nine nonzero, projectively distinct columns $c_i\in K^3$. Let $\mathcal U$ be a three-dimensional space of ordinary homogeneous multiaffine cubics on the nine labels. We use three properties established for our anchors.
\begin{enumerate}
\item Every row of $C$ kills each $U\in\mathcal U$ by directional differentiation.
\item The map $U\mapsto\partial_r\partial_s U$ on $\mathcal U$ has rank at most two for each pair of distinct labels $r,s$.
\item Every nonzero $\partial_i\partial_j U$ has at least five nonzero coefficients, by S5.
\end{enumerate}
We prove that any seven columns containing no four collinear points lie on a conic. More precisely, each six of those seven give linearly dependent evaluations on homogeneous quadratics.

\subsubsection{Restriction to seven labels}

Fix such a seven-set $B$ with omitted labels $r,s$. By the dimension assumption and property 2, choose $0\ne U\in\mathcal U$ with $\partial_r\partial_s U=0$. Its symmetric coefficient array $U_{ijk}$ is zero on repeated indices. Every five-set contains a nonzero triple of $U$. In fact, starting with a nonzero triple, we can replace any chosen label by one in the five-set, keeping the coefficient nonzero. The other two labels have at least five possible completions by S5, while only four labels are outside the set. Repeating this for the labels still outside gives the assertion. In particular the restriction of $U$ to $B$ is nonzero and contains a nonzero triple avoiding any prescribed label of $B$.

Write $C_B$ for the submatrix on $B$ and $R$ for its row space, viewed as a subspace of $K^B$. Any four columns on $B$ span $K^3$, so $\dim R=3$. Let $\mathcal E$ consist of the symmetric matrices $Q$ on $B$ satisfying $C_B Q=0$, and let $\mathcal W$ be its subspace of matrices with zero diagonal. The matrices in $\mathcal E$ are precisely the symmetric bilinear forms on $K^B/R$, pulled back to $K^B$. Thus $\dim\mathcal E=10$ and $\dim\mathcal W\ge3$.

Choose $(u_i)_{i\in B},(v_i)_{i\in B}$ such that $\sum_i u_i c_i=c_r$ and $\sum_i v_i c_i=c_s$. In the rest of this calculation all free indices and sums range over $B$ unless indicated otherwise. Define
\eqn{Q_i(j,k)=u_i U_{rjk}+v_i U_{sjk}.}
Both matrices $(U_{rjk})_{j,k}$ and $(U_{sjk})_{j,k}$ lie in $\mathcal W$. For instance $\sum_j c_j U_{rjk}=0$ because the relation on all nine labels has omitted terms $U_{rrk}=U_{rsk}=0$. The same holds with $s$ in place of $r$. Hence $Q_i\in\mathcal W$. The contraction of $U$ on the nine labels gives
\eqn{\sum_j c_j\bigl(U_{ijk}+Q_j(i,k)\bigr)=0.}
It follows that the symmetric matrices
\eqn{N_i^0(j,k)=U_{ijk}-2Q_i(j,k)+Q_j(i,k)+Q_k(i,j)}
belong to $\mathcal E$. Indeed the terms containing $Q_i,Q_k$ are killed separately by summation against $c_j$.

For any array $N=(N_i)_{i\in B}$ of members of $\mathcal E$ put
\eqn{\begin{aligned}
S(N)_{ijk}&=N_i(j,k)+N_j(i,k)+N_k(i,j),\\
D(N)_{ij}&=S(N)_{ijj}=N_i(j,j)+2N_j(i,j).
\end{aligned}}
The correction terms cancel in $S(N^0)$, giving $S(N^0)=3U|_B$ in coefficient notation and $D(N^0)=0$. For $w\in R$, contraction in the first slot yields
\eqn{\sum_i w_i S(N)_{ijk}=\sum_i w_i N_i(j,k)}
since the other terms have $w$ in a matrix slot. Choose a nonzero linear functional on $K^3$ vanishing at $c_r,c_s$ and put $w_i$ equal to its value at $c_i$. Then $0\ne w\in R$, and the nine-label equation for $U$ gives $\sum_i w_i N_i^0=0$.

\subsubsection{The repeated-index map is not onto}

Suppose $D$ maps onto all seven-by-seven matrices. The rank of $S$ is at most $50$. Indeed the three contractions with a basis of $R$ take values in $\mathcal E$ and require at most $30$ parameters. A symmetric tensor with all three contractions zero descends to a symmetric trilinear form on $K^B/R$, a space of forms of dimension $\binom{6}{3}=20$. Since $D$ is obtained from $S$ by taking repeated entries, the rank of $S$ is the rank of $D$ plus $\dim S(\ker D)$. The latter dimension is positive by $N^0$, so the rank bound gives
\eqn{S(\ker D)=\langle S(N^0)\rangle.}

For each $i$ consider the map from $\mathcal E$ recording the six diagonal entries outside $i$ and the $i$-th column of $Q$, the latter viewed in the four-dimensional space $\ker C_B$. This map is injective. Indeed if both data vanish, the array with $Q$ in slot $i$ and zero elsewhere belongs to $\ker D$. Its image under $S$ can have nonzero entries only on triples containing $i$. But $S(N^0)$ has a nonzero triple avoiding $i$, so this image is zero. Reading the entries $i,j,k$ with $j,k\ne i$ now gives $Q(j,k)=0$ and the column at $i$ was already zero. By dimension the recording map is onto. In particular, for every $i$ one can prescribe all diagonal entries away from $i$ while requiring the $i$-th column to be zero. Denote this property by $(*)_i$.

The map $N\mapsto\sum_i w_iN_i$ vanishes on $\ker D$ by the contraction identity, the description of $S(\ker D)$ and $\sum_i w_iN_i^0=0$. Thus there is a linear map $f$ from all seven-by-seven matrices to $\mathcal E$ satisfying
\eqn{f(D(N))=\sum_i w_iN_i.}
For the matrix unit $E_{ij}$ put $M_{ij}=f(E_{ij})$. The diagonal of $M_{ij}$ equals $w_i$ times the $j$-th coordinate vector, since the $k$-th diagonal entry of $f(D(N))$ is $\sum_a w_a D(N)_{ak}$. For $i\ne j$ take a matrix with column $i$ zero and diagonal equal to the $j$-th coordinate vector by $(*)_i$. Placing it in slot $i$ of the array, the other slots zero, gives $D(N)=E_{ij}$. Hence $M_{ij}(i,j)=0$.

Choose $j$ with $w_j\ne0$ and put $Z=M_{jj}/w_j$, $Y_i=M_{ij}-w_i Z$. All $Y_i$ lie in $\mathcal W$ by the diagonal formula. For $Q\in\mathcal W$, placing $Q$ in slot $j$ alone gives
\eqn{w_j Q=2\sum_i Q(i,j)M_{ij}=2\sum_i Q(i,j)Y_i,}
since $\sum_i w_i Q(i,j)=0$. Both ends define endomorphisms of $\mathcal W$. The trace of $Q\mapsto Q(i,j)Y_i$ is $Y_i(i,j)$, so
\eqn{w_j\dim\mathcal W=2\sum_i Y_i(i,j)=2\sum_i M_{ij}(i,j)=2w_j.}
Here $\sum_i w_i Z(i,j)=0$, the terms $M_{ij}(i,j)$ vanish for $i\ne j$, and $M_{jj}(j,j)=w_j$. This contradicts $\dim\mathcal W\ge3$ in characteristic zero. Thus $D$ is not onto.

\subsubsection{At least two diagonal restrictions fail}

Suppose that $(*)_i$ holds for all $i\ne e$, allowing one possible exception $e$. Choose a nonzero linear functional $\sum_{i,j}m_{ij}X_{ij}$ vanishing on the image of $D$. The array producing $E_{ij}$ above gives $m_{ij}=0$ whenever $i\ne e$ and $j\ne i$. For $j\ne e$, putting an arbitrary $Q\in\mathcal E$ in slot $j$ alone now gives
\eqn{3m_{jj}Q(j,j)+2m_{ej}Q(e,j)=0.}
Projection of $\ker C_B$ onto the coordinates $e,j$ is surjective. Indeed the other five columns span $K^3$, so one can solve for their coordinates after prescribing those at $e,j$. Choose $x,y\in\ker C_B$ with respective pairs $(1,0),(0,1)$. First use $Q=xy^{\mathrm T}+yx^{\mathrm T}$ and then $Q=yy^{\mathrm T}$ to deduce $m_{ej}=m_{jj}=0$. Only $m_{ee}$ remains. Using $Q=xx^{\mathrm T}$ in slot $e$ gives $3m_{ee}=0$ as well. This contradiction proves failure of $(*)_i$ for at least two distinct labels.

\subsubsection{Quadratic dependencies}

Fix a label $e$ for which $(*)_e$ fails, put $I=B\setminus\{e\}$ and let $K_I=\ker C_I$. There exists a nonzero vector $(d_i)_{i\in I}$ such that $\sum_{i\in I}d_i Q(i,i)=0$ for every $Q\in\mathcal E$ with column $e$ zero. Extend $x,y\in K_I$ by zero at $e$. The matrix $xy^{\mathrm T}+yx^{\mathrm T}$ is such a $Q$, whence
\eqn{\sum_{i\in I}d_i x_i y_i=0\qquad(x,y\in K_I).}

Every $d_i$ is nonzero. Otherwise take $d_a=0$ and $d_b\ne0$. Among the four remaining labels forbid a pair if its two columns are collinear with $c_a$ projectively. The forbidden pairs are disjoint since no four points are collinear. At most two pairs are forbidden, and each belongs to exactly one of the three partitions into two pairs. Choose a partition with neither pair forbidden. Each pair together with $c_a$ forms a basis. Expressing $c_b$ in these two bases gives two relations $x,y\in K_I$ with $x_b=y_b=1$ and common support contained in $\{a,b\}$. The preceding identity then gives $d_b=0$, a contradiction.

Let $\Delta=\operatorname{diag}(d_i)_{i\in I}$. The identity says $\Delta K_I\subseteq K_I^\perp$ for the ordinary coordinate pairing. Both spaces have dimension three, so $\Delta K_I=K_I^\perp=\operatorname{im} C_I^{\mathrm T}$. Consequently
\eqn{0=C_I\Delta^{-1} C_I^{\mathrm T}=\sum_{i\in I}d_i^{-1} c_i c_i^{\mathrm T}.}
This is a nontrivial dependence of the quadratic evaluations with support exactly $B\setminus\{e\}$. The two different exceptional labels give independent dependencies since their supports differ. A nonzero linear combination can therefore be chosen with zero entry at any prescribed label. This proves the asserted dependence on each six-subset of $B$. As the space of ternary quadratics has dimension six, the evaluations on $B$ have rank at most five. Thus a nonzero conic equation holds on $B$.

If no four of the original nine columns are collinear, every six-subset extends to such a seven-set. The same rank argument gives a conic through all nine. This conic is nonsingular. Over an algebraic closure a singular ternary quadratic factors into two linear forms, possibly proportional, by placing a singular point on a coordinate axis and factoring the remaining binary quadratic. Two lines can cover at most six of our columns, since every four-column submatrix on the nine labels has rank three even after extension of scalars.

\subsection{Excluding a nonsingular conic by the mixed rows}\label{p:conic}

Let $C$ and $\mathcal U$ be as in Section~\ref{p:seven}. Suppose the nine distinct projective columns of $C$ lie on a nonsingular conic. Write $U_{ijk}$ for the coefficient of $x_i x_j x_k$ in $U\in\mathcal U$ when the indices are distinct and put $U_{ijk}=0$ when any two coincide. For a quadratic $P$ in the set algebra on these labels write $P_{ij}=P_{ji}$ for its edge coefficients and set $P_{ii}=0$. Assume
\eqn{\sum_k P_{ik} U_{ijk}=0 \quad (i\ne j,\ U\in\mathcal U),\qquad LP^3=0 \quad(L\text{ a row of } C).}
We shall prove $P^3=0$. For each restricted link the two assumptions hold by Sections~\ref{p:five} and~\ref{p:foundation}, whereas its cube is nonzero by Section~\ref{p:independence}.

Any line meets the conic in at most two points, since restricting its equation to a line gives a nonzero binary quadratic. Choose three marked points as coordinate axes $x,y,z$. The equation has the form $u x y+v x z+w y z=0$, with $uvw\ne0$ since otherwise it factors. The independent forms
\eqn{L=v x+w y,\qquad M=v x,\qquad N=v x+(vw/u)z}
satisfy $LN=M^2$ on the conic. Replacing them by $L+2rM+r^2N,M+rN,N$ preserves the equation and makes the first form nonzero at every marked point. Indeed one need only avoid $r=-M/N$ at the points with $N\ne0$, and the field is infinite. At the other points $M=0$ and $L\ne0$. Hence, in a basis of its row space, $C$ has columns $w_i(1,t_i,t_i^2)^{\mathrm T}$ with $w_i\ne0$ and the $t_i$ distinct.

\subsubsection{Interpolation on seven or nine labels}

We give the calculation for $m=2,3$ and $n=2m+3$. It will also apply to seven collinear labels in Section~\ref{p:long12}. Suppose the row space on the $n$ labels is spanned by $(w_i t_i^d)_i$ for $0\le d<m$, with $w_i\ne0$ and distinct nodes $t_i$. For any homogeneous multiaffine cubic $U$ annihilated by directional differentiation along these rows, set
\eqn{T_{ijk}=w_iw_jw_k U_{ijk},\qquad
\lambda_i=\left(\prod_{j\ne i}(t_i-t_j)\right)^{-1}.}
The coefficient of $x_i x_j$ in each directional derivative gives
\eqn{\sum_k t_k^d T_{ijk}=0\quad (0\le d<m).}
For $i=j$ this follows from the zero convention. The weights $\lambda_i$ annihilate degrees $0,\ldots,n-2$ by comparing leading coefficients in Lagrange interpolation. We shall use the fact that a vector annihilating degrees $0,\ldots,q-1$ and supported on at most $q$ nodes is zero by the Vandermonde determinant.

Define
\eqn{B_{ik}=\sum_{j\ne i}\frac{T_{ijk}}{t_i-t_j},\qquad
F_i=\sum_{k\ne i}\frac{B_{ik}}{t_i-t_k}.}
For $0\le b\le m$ one has
\eqn{\sum_{j\ne i}\frac{t_j^b T_{ijk}}{t_i-t_j}=t_i^b B_{ik}.}
Indeed $(t_j^b-t_i^b)/(t_i-t_j)$ is a polynomial in $t_j$ of degree at most $m-1$, and the omitted term of its sum contributes zero. Each row $(B_{ik})_k$ also annihilates degrees below $m$ by summing first over $k$, and $B_{ii}=0$. The same replacement of $t_k^b$ by $t_i^b$ therefore holds in the sum defining $F_i$.

For $0\le a,b\le m$ we obtain
\eqn{\sum_i t_i^{a+b}B_{ik}=\sum_{i\ne j}\frac{t_i^a t_j^b T_{ijk}}{t_i-t_j}=0.}
In fact interchanging $i,j$ gives the negative of the same expression with $a,b$ exchanged, and the left side is unchanged. For $0\le a,b,c\le m$, two applications of the replacement give
\eqn{\sum_i t_i^{a+b+c}F_i=
\sum_{i,j,k\ \mathrm{distinct}}\frac{t_i^a t_j^b t_k^c T_{ijk}}{(t_i-t_j)(t_i-t_k)}=0.}
To see the last equality, add the three expressions obtained by simultaneously cycling the indices and their exponents. They share the same left side. The right sides add to zero since
\eqn{\frac1{(x-y)(x-z)}+\frac1{(y-z)(y-x)}+\frac1{(z-x)(z-y)}=0.}
The sums of two and three exponents cover all degrees through $2m$ and $3m$, respectively. Since $3m\ge n-1$, the second identity gives $F_i=0$ for every $i$. For fixed $k$ the first gives
\eqn{B_{ik}=c_k(t_i-t_k)\lambda_i.}
Indeed the right side annihilates degrees through $2m$ and vanishes at $k$. Match one further entry by choosing $c_k$. The difference is supported on at most $n-2=2m+1$ nodes, hence vanishes. Consequently $0=F_i=\lambda_i\sum_{k\ne i}c_k$. All $c_i$ equal their sum and therefore vanish in characteristic zero. This proves $B_{ik}=0$.

Fix $i\ne j$. On the other $2m+1$ labels put
\eqn{f_k=\frac{T_{ijk}}{(t_k-t_i)(t_k-t_j)},\qquad g_k=(t_k-t_i)(t_k-t_j)\lambda_k.}
The vector $f$ annihilates degrees $0,\ldots,m+1$. Indeed divide the test polynomial by $(X-t_i)(X-t_j)$. The quotient has degree below $m$, and the two simple fractions from the remainder sum to zero against $T_{ijk}$ by $B_{ij}=B_{ji}=0$. The vector $g$ has no zero entries and annihilates degrees $0,\ldots,2m-1$ by the weight identity. Hence $f_k=g_k p(t_k)$ for a polynomial $p$ of degree at most $m-2$. Choose $p$ to match $m-1$ entries. Both sides annihilate degrees through $m+1$, and at most $m+2$ entries remain. In particular the symmetric array on distinct triples
\eqn{R_{ijk}=\frac{T_{ijk}}
{\lambda_i\lambda_j\lambda_k(t_i-t_j)^2(t_i-t_k)^2(t_j-t_k)^2}}
is a polynomial of degree at most $m-2$ in any one node with the other two held fixed. The polynomial may depend on the fixed pair.

\subsubsection{The mixed equations and completion of the rows}

For $m=3$ take $P$ as at the start of this section. For $m=2$ we require only the mixed equations for a single cubic $U$ with all distinct-triple coefficients nonzero. In either setting put
\eqn{Z_{ik}=\frac{\lambda_i\lambda_k}{w_iw_k}P_{ik},\qquad
z_k=(t_k-t_i)^2 Z_{ik}\quad\text{for fixed }i.}
The equation $\sum_k P_{ik}U_{ijk}=0$ becomes
\eqn{\sum_{k\ne i,j}(t_k-t_j)^2 z_k R_{ijk}=0\qquad(j\ne i)}
after substitution and removal of the nonzero factor $(\lambda_j/w_j)(t_i-t_j)^2$. Define polynomials of degree at most two by
\eqn{D(X)=\sum_k(t_k-X)^2z_k,\qquad E(X)=\sum_k(t_k-X)^2 t_k z_k.}
At $X=t_j$ the terms $k=i,j$ contribute zero. For $m=2$, if one such cubic has all its distinct-triple coefficients nonzero, $R_{ijk}$ is a nonzero constant in $k$ for each fixed pair. Thus $D(t_j)=0$ for all $j\ne i$. This gives $D=0$ and therefore $\sum_k t_k^d z_k=0$ for $0\le d\le2$.

For $m=3$ use the entire three-dimensional space $\mathcal U$. Write $D_j=D(t_j)$ and $E_j=E(t_j)$. Suppose $j\ne i$ and $(D_j,E_j)\ne(0,0)$. Choose $r\ne i,j$ with $E_j\ne t_rD_j$, which excludes at most one of the seven available nodes. Fix any three distinct labels $a,b,c$ outside $i$. Two homogeneous linear conditions on $\mathcal U$ leave a nonzero cubic with $U_{ijr}=U_{abc}=0$. For this cubic write $R_{ijk}=p+qt_k$ on the remaining labels. Then $p+qt_r=0$ and $pD_j+qE_j=0$, so $p=q=0$.

Call a pair missing if every triple containing that pair has coefficient zero. Two missing pairs through one label force all pairs through it to be missing. Indeed for each other pair through that label the affine polynomial has two distinct roots. Thus for this cubic no pair $i,\ell$ with $\ell\ne i,j$ can be missing. Otherwise all pairs through $i$ would be missing. The pair $a,b$ would then have roots $i,c$, hence would be missing. Since $a,i$ is missing too, all pairs through $a$ would be missing. Every pair outside $i,a$ would now have two roots $i,a$, forcing the whole cubic to vanish.

For each $\ell\ne i,j$ it follows that $R_{i\ell k}$ is a nonzero multiple of $t_k-t_j$. Its mixed equation gives $E_\ell=t_jD_\ell$. If two distinct labels $j$ have $(D_j,E_j)\ne(0,0)$, the resulting two identities force both values to vanish at every other label outside $i$. If at most one label is exceptional, at least seven of the eight are already common roots. Thus at least six of the eight labels outside $i$ are common roots of $D,E$, and $D=E=0$. Expanding both polynomials gives $\sum_k t_k^d z_k=0$ for $0\le d\le3$.

We have proved in either setting that $((t_k-t_i)^2Z_{ik})_k$ annihilates degrees $0,\ldots,m$ for every $i$. Complete the off-diagonal matrix $A_{ik}=(t_k-t_i)Z_{ik}$ by choosing each diagonal entry to give zero row sum. Then
\eqn{\sum_k t_k^d A_{ik}=0\qquad (0\le d\le m+1).}
Indeed subtract $t_i$ times the moment of degree $d-1$ from the moment of degree $d$ for $1\le d\le m+1$. The difference is zero by the equations just proved. Since $Z$ is symmetric, $A+A^{\mathrm T}$ is diagonal. Testing this sum on the vectors $(t_i^a)_i,(t_i^b)_i$ for $0\le a,b\le m+1$ yields $2\sum_i t_i^{a+b}A_{ii}=0$. The exponents cover degrees through $2m+2=n-1$, so all the diagonal entries of $A$ vanish.

Complete $Z$ itself to zero row sums. The same moment subtraction using $A$ shows that every completed row annihilates degrees $0,\ldots,m+2$. It must be of the form $(\lambda_k p_i(t_k))_k$ with $\deg p_i\le m-1$. Indeed such vectors satisfy the equations since $(m+2)+(m-1)=n-2$. Matching $m$ entries leaves only $m+3$ entries, all determined by those equations. Undoing the factors of $Z$ gives the row conclusion
\eqn{P_{ik}=w_k q_i(t_k)\quad(k\ne i),\qquad q_i=(w_i/\lambda_i)p_i,\qquad \deg q_i\le m-1.}

\subsubsection{A trace argument in degree six}

Return to $m=3$. For every label set $S$, the values $P_{S\cup\{j\}}$ at $j\notin S$ extend to a row in the span of $C$. For $|S|=1$ this was just proved, and otherwise the values are all zero. The extension property passes from forms $F,G$ to $FG$ by the identity
\eqn{(FG)_{S\cup\{j\}}=\sum_{A\subseteq S}
\bigl(F_{A\cup\{j\}}G_{S\setminus A}+G_{A\cup\{j\}}F_{S\setminus A}\bigr)\qquad(j\notin S).}
Each disjoint product contributing to the left has $j$ in exactly one factor, and the multipliers on the right are independent of $j$. Thus $W=P^3$ has the extension property.

Write $c_j$ for the columns of $C$. Fix a six-set $S$. For each $i\in S$ choose a linear functional $\ell_i$ on the column space with $\ell_i(c_j)=W_{(S\setminus\{i\})\cup\{j\}}$ for $j\notin S\setminus\{i\}$. In particular $\ell_i(c_i)=W_S$. Reading $LW=0$ for the three rows at $S\cup\{j\}$ gives
\eqn{\sum_{i\in S}c_i\,\ell_i(c_j)=-W_S c_j\qquad (j\notin S).}
The three outside columns form a basis by the Vandermonde determinant. The endomorphism $z\mapsto\sum_{i\in S}c_i\ell_i(z)$ therefore has trace $-3W_S$. The sum of the individual traces gives $6W_S$. Hence $W_S=0$ for every $S$, proving $P^3=0$.

\subsection{Long lines and the end of the twelve-point case}\label{p:long12}

Fix the three anchors $J$ given by Section~\ref{p:anchor-rank}, and let $C$ be their three pair rows on the nine remaining labels. Its columns are projectively distinct by Section~\ref{p:repeated}. Sections~\ref{p:medium}--\ref{p:conic} leave only a line with seven or eight columns, since nine would contradict rank three. Choose seven labels $Y$ on this line and write $r,s$ for the other two labels outside $J$. A linear equation of the line gives a nonzero row combination $v$ supported in $\{r,s\}$. Arrange $v_s\ne0$. We allow $v_r=0$, which includes the case of eight collinear labels.

\subsubsection{A five-set with a nonzero complementary slice}

Put $A=J\cup\{r,s\}$. We first find a five-set $S\subseteq Y$ and an $i\in S$ with $b_i^S\ne0$, in the notation of Section~\ref{p:five}. Choose any three anchors in $Y$ and fix one of them, $i$. Its restricted link has nonzero cube by Section~\ref{p:independence}. A nonzero term of this cube leaves three labels outside the anchors and the term. Adding two of them to the anchors gives a five-set $S$ containing $i$ with a nonzero entry of $b_i^S$ at the third label.

Now let $S$ range over all five-sets containing $i$ with $b_i^S\ne0$, without fixing the other two anchors. Choose one minimizing $|S\cap A|$. If $y\in S\cap A$, at most four points of $A$ remain outside $S$. By S5 the vector $b_i^S$ has a nonzero entry at some $t\notin A\cup S$. Replace $y$ by $t$ in $S$ to obtain $S'$. We retain $i$ since $i\notin A$. The equality $b_i^{S'}(y)=b_i^S(t)$ follows because both entries extract the same six-set from the full link cube. This contradicts minimality, proving $S\subseteq Y$.

Write $Y\setminus S=\{a,b\}$. For $u=a,b$ put $A_u=J\cup\{r,u\}$. At least one of the two kernels $\ker B_{A_u}$ has no nonzero vector supported in $S$. Indeed, such a vector would have support exactly $S$ by S5. The interchange of disjoint five-sets in Section~\ref{p:fiveplus}, applied to $A_u,S$, then puts the support of $b_i^S$ inside $A_u$. If both kernels had such vectors, the nonzero $b_i^S\in\ker B_S$ would be supported in $A_a\cap A_b=J\cup\{r\}$, contradicting S5. Relabel so that $\ker B_{A_b}$ has no such vector.

\subsubsection{Confining a complementary cubic to the line}

Return to the fixed anchors $J$. Since $\dim\mathcal U=3$ and $\dim\partial_r\partial_a\mathcal U\le2$, there is a nonzero $U\in\mathcal U$ with $\partial_r\partial_a U=0$. The equation $v_r\partial_rU+v_s\partial_sU=0$, differentiated at $r$, gives $\partial_r\partial_sU=0$ by multiaffinity and $v_s\ne0$. Now $\partial_r\partial_bU$ lies in $\ker B_{A_b}$ by Section~\ref{p:five}. Its coefficients at $a,s$ vanish, so its support is contained in $S$. The choice of $b$ forces this derivative to vanish.

For any $k\in S$, the vector $\partial_r\partial_kU$ has no entries at $r,k,a,b,s$. At most four entries remain, and S5 forces it to vanish. We have exhausted all possible partners of $r$, so $\partial_rU=0$. The equation for $v$ now gives $\partial_sU=0$, even when $v_r=0$. Thus $U$ uses only $Y$.

All triples of $Y$ occur in $U$. Indeed from any nonzero coefficient $U_{ijk}$ of $U$, the pair $i,j$ extends to all five other labels of $Y$ by S5. The same applies to each new pair obtained in this way. Any triple can be reached by replacing one label at a time, at each step introducing a label of the target triple and removing one outside it.

\subsubsection{Adding two anchors on the line}

The restriction of the row space to $Y$ has dimension two by collinearity and projective distinctness. Choose a full row $w$ there, for instance the restriction of any original pair row, and write a second basis row as $(w_i t_i)_{i\in Y}$. The $t_i$ are distinct because the columns on $Y$ are projectively distinct. Both directions kill $U$ since $U$ is supported on $Y$. For each $x\in J$, the quadratic $P=H_x|_Y$ satisfies $\sum_{k\in Y}P_{ik}U_{ijk}=0$ for $i,j\in Y$ distinct, by the row indexed by $\{x,i\}$ in $B_{J\cup\{i,j\}}$. The seven-label case of Section~\ref{p:conic} therefore gives, for each fixed $i\in Y$,
\eqn{h_{xik}=w_k(\alpha_{xi}+\beta_{xi} t_k)\qquad (k\in Y\setminus\{i\}).}

Choose distinct $d,e\in Y$. Restrict the matrix $B_{J\cup\{d,e\}}$ to the five columns indexed by $Y\setminus\{d,e\}$. Its three rows indexed by pairs in $J$ belong to the span of $w,wt$ on those columns. The six rows indexed by one point of $J$ and one of $d,e$ belong to that span by the displayed formula. Only the row indexed by $\{d,e\}$ remains, so the rank is at most three. A dependence among any four of the five columns gives, after extension by zeros, a nonzero kernel vector with at most four entries. This contradicts S5 and finishes the twelve-point case.

\clearpage

\section{Thirteen points. Rank and multiplicity}\label{app:rank}

\subsection{From a missing triple to three independent rows}\label{p:setup13}

In the thirteen-point minimal case there is an independent triple, since the transversal number is exactly ten. Every four-set contains a term. Use that triple as anchors. The ten columns of its three opposite pair rows are nonzero, and no row is zero by pair occurrence. We first show rank three and exclude general position (every three columns independent).

\subsection{The ten-label binary test and general position}\label{p:general-position}

\subsubsection{Reduction to a six-form killed by three linears}

Write the three variables as $x,y,z$ and the remaining ten as variables indexed by $T$. Expand

\eqn{H=D+xP_1+yP_2+zP_3+yzL_1+zxL_2+xyL_3.}

The $P$ are quadratics on $T$ and the $L$ are linear. Comparing coefficients in the square gives

\eqn{D^2=DP_i=0,\quad P_iP_j=-DL_k\quad(\{i,j,k\}=\{1,2,3\}),\qquad \sum L_i P_i=0.}

The vanishing of all mixed cubic products and the annihilation of each $P_i^3$ by all three rows follow from Section~\ref{p:foundation} with $h=0$.

A cover of $D$ extends by the three anchors, so $t(D)\ge7$. Every $L_k$ is nonzero by pair occurrence and the missing anchor triple. If $P_i=0$, then $DL_k=0$ for $k\ne i$, contradicting Lemma~\ref{lem:linear}.

In fact $P_i^3\ne0$. Adding the other two anchors to a joint cover gives $t(P_i,D)\ge8$. If $P_i^3=0$, \cite[Corollary 14]{H2} gives at most five when the last exponent is one, and at most seven when it is two except for a union of two disjoint five-point blocks. In this exception Section~\ref{p:blocks} applied to $P_iD=D^2=0$ gives $t(D)\le5$, also impossible.

Fix one $P_i$ and set $W=P_i^3$. Its complement $U$ is the ordinary quartic whose squarefree coefficients are $W$ on the complementary sets. Since $L_j$ $W=0$, $U$ is annihilated by differentiation in the three row directions of $L$. Also for each vertex $t$ of $T$, the row $R_t$ of $P_i$ satisfies

\eqn{x_t R_t W=0, \qquad \partial_t\partial_{R_t} U=0.}

This follows by keeping the terms containing $t$ in $P_i^4$.

\subsubsection{Additional restriction for low rank of the link matrix}

Assume all thirteen vertices active. We first exclude rank one and the rank-two case where all parallel classes among the ten columns have size at most five. We use the complete two-shadow property of the active vertices from the finite reduction, so each row $L_i$ is nonzero. Each column is nonzero by maximal independence of the distinguished triple. The argument above that every $P_i$ cube is nonzero uses only these conditions together with the transversal assumption.

In rank one, each $L_i$ is proportional to the same full-support linear form $L$, so the equation $\sum L_iP_i=0$ gives a dependence amongst the $P_i$ by injectivity of $L$ in degree two. But multiplying any relation by each $P_i$ squared forces its coefficients to vanish.

In rank two write $L_i=a_i L+b_i M$, choosing generic $L$ of full support and normalizing its entries to one. Let $t_j$ be the entries of $M$. Put $A=\sum a_i P_i$, $B=\sum b_i P_i$. We have $LA+MB=0$. Assume each value of $t$ occurs at most five times.

\par\noindent\textbf{Linear syzygy.}  Then $B=LN$, $A=-MN$ for a linear $N$. For an ordered pair $e$ of distinct indices write $\delta_e=t_{e_1}-t_{e_2}$ and for disjoint ordered pairs $e,f$ write

\eqn{d(e,f)=B_{e_1f_1}-B_{e_1f_2}-B_{e_2f_1}+B_{e_2f_2}.}

Taking a difference in each of three slots of the coefficient of $LA+MB=0$ gives

\eqn{\delta_e d(f,g)+\delta_f d(e,g)+\delta_g d(e,f)=0}

on disjoint pairs. Call a pair good if its difference is nonzero.

If $e,f$ are good and can be completed to a perfect matching of five good pairs, divide by the three differences in each equation. On this matching the values $d(e,f)/(\delta_e\delta_f)$ sum to zero on every triangle, hence vanish by the injectivity of the full linear form on quadratics on five points. Two good pairs admit such a completion unless some class has at least four of the remaining six points. Indeed a multiset of 2m points can be matched across classes whenever every multiplicity is at most $m$, by ordering by class and pairing across the midpoint. If a class has four or five remaining points, split a pair missing that class through a fresh member of the class. The difference $d$ is additive under such splitting. For each resulting pair of good pairs, one more member of that class has been used. The new complement cannot have a different class of size four, because one replacement adds just one to other counts, previously at most two. Repeat once if needed. A second replacement can only arise from an initial split of five and one among the six remaining labels, so even after two replacements every other class has at most three. A pair missing the class exists whenever the count of its remaining members exceeds three.

If $e,f$ both have zero difference, choose a good pair among the six other indices to conclude $d(e,f)=0$. If only $e$ has zero difference, choose two additional disjoint good pairs $g,h$ off $e,f$. This is possible if the largest class on those six has size at most four. The three equations involving $e$ and any two of $f,g,h$ show the three quantities $d(e,w)/\delta_w$ sum pairwise to zero. Thus they vanish. If a class has five of the six, split $f$ through a fresh member of the class as before.

Consequently all mixed differences vanish. In particular $B_{ij}-B_{ik}$ is independent of $i$ outside $j,k$. These constants telescope, giving $B_{ij}=c_i+c_j$ after distributing a common additive constant. This gives $B=LN$, and injectivity of $L$ on quadratics gives $A=-MN$.

Now for any $u,v$ put $K=v L-uM$, $R=uA+vB=KN$. Since mixed cubic products vanish,

\eqn{R^3=\sum_i (u a_i+v b_i)^3 P_i^3.}

Every element of the span of $L$ and $M$ kills this cubic, by the row identities. Choose $K$ full, giving $K^4 N^3=0$. By the linear Lefschetz inequality on ten points, $N^3=0$. Therefore the right side vanishes identically as a binary cubic in $u,v$. The three nonzero vectors $(a_i,b_i)$ span the plane, so at least one occurs in a singleton projective class. Cubes of at most three projectively distinct binary linear forms are linearly independent by a Vandermonde determinant. This forces the corresponding $P_i^3=0$, a contradiction.

\par\noindent\textbf{The remaining rank-two cases.}  Suppose the largest parallel class has size at least six. Call the class $E$. Take $\lambda$ equal to the common value of $M_z/L_z$ on the large class. Replace $M$ by $M-\lambda L$ and $A$ by $A+\lambda B$, keeping $L,B$ fixed. Relabel the resulting forms $L,M,A,B$. The syzygy is unchanged, as is the pencil of recombinations. The support $Z$ of $M$ has size $k$ with $1\le k\le4$. The new $A,B$ satisfy $LA+MB=0$. Subscripts $E$ denote deletion of $Z$. Subscript $z$ denotes the coefficient of exactly $z$ in $Z$, hence a linear form on $E$ for a quadratic. The equations of Z-degree zero and one give

\eqn{A_E=0,\quad B_E=L_E N_E,\quad A_z=-M_z N_E,}

where in this formula $M_z$ is a scalar. Indeed multiplication by $L_E$ on degree two is injective and any $z$ gives the formula for $B_E$.

Again put $R=uA+vB$. Both $MR^3$ and $LR^3$ vanish. Compare the coefficient of $u^{k-1}v^{4-k}$ on all $k$ variables of $Z$ in the first equation. Each A needs at least one $Z$ variable, so all $k-1$ copies of A use exactly one each and all copies of $B$ use none. This gives

\eqn{0=(-1)^{k-1}\binom{3}{k-1}k!\Big(\prod_{z\in Z}M_z\Big)L_E^{4-k} N_E^3}

as the coefficient on all of $Z$. The scalar preceding $L_E^{4-k}$ is nonzero by characteristic zero and the definition of $Z$. Since $|E|=10-k=6+(4-k)$, injectivity (the identity map when $k=4$) gives $N_E^3=0$, so $N_E$ has support at most two.

For $k=3,4$, extend $N_E$ to a linear $N$ on all ten points so that $A=-MN$, $B=LN+B'$ with $B'$ a quadratic supported inside $Z$. To see this, take the coefficient of two points $z,w$ in $Z$. It gives

\eqn{L_E A_{zw}+M_z(B_w-L_w N_E)+M_w(B_z-L_z N_E)=0.}

Modulo the line spanned by $L_E$, the vectors $(B_z-L_zN_E)/M_z$ sum to zero pairwise. There are at least three, so they are all zero. Writing $B_z-L_zN_E=N_z L_E$ determines the extension and the same equation fixes $A_{zw}$. On the at least four points outside $Z\cup\operatorname{supp}(N_E)$, $R$ occurs only through one power of the restriction of $L$. Every coefficient of $R^3$ in the other points is thus a scalar times a power of that restriction with exponent at most three. If $R^3$ were nonzero, a coefficient of least degree in the other points would be killed by the restriction, by $LR^3=0$. None of these nonzero powers is so killed.

For $k=1,2$ the coefficient of $R^3$ at Z-degree zero already vanishes. At a singleton $z$ of $Z$ it is $3v^2 L_E^2 N_E^2 R_z$, killed by $L_E$. If $N_E^2$ is nonzero it is a scalar multiple of one two-point monomial. Off those points there are at least six points. Multiplication by the restricted cube of $L_E$ is injective on linear forms there, forcing $N_E^2 R_z=0$. Thus Z-degree one vanishes. If $k=2$, the last coefficient at Z-degree two is a multiple of $L_E$ because one of the three factors of $R$ must avoid $Z$. It is killed by $L_E$, so vanishes by injectivity of $L_E^2$ on degree three on eight points.

Hence $R^3=0$ for all $u,v$ in every remaining case. The same binary-cubic argument concludes the proof. Thus for any independent triple of a thirteen-active-vertex example the ten columns must have rank exactly three.

\subsubsection{A test for proportional cubes}\label{p:fermat}

Here is the argument used in the formalization to exclude proportional cubes. It applies to any independent triple in a critical system on at most fourteen points. Put $D=H-J$ for the deletion of the triple $J$ and write $P_1,P_2,P_3$ for the restricted links. We have $\tr(D)\ge7$ and $t(P_i,D)\ge8$, since a joint cover can be enlarged by the other two anchors. If a quadratic $G$ on the remaining labels kills $D$ and contains the support of $P_1$, then $t(G,D)\ge8$. In particular $G\ne0$. If $G^3=0$, the joint bound for a quadratic of last exponent at most two in \cite[Corollary 14]{H2} gives at most seven, except for two disjoint five-point blocks. The latter case is also impossible by the cubic partner argument in Section~\ref{p:blocks}. The Lean proof uses the direct small-order graph test in place of this last-exponent bound.

Suppose $P_1^3=aW$, $P_2^3=bW$ and $P_3^3=cW$ with $abc\ne0$. Work over an algebraic closure, which preserves all supports and cover inequalities. For each edge of $P_1$, let $x,y,z$ be its coefficients in the three quadratics. The polynomial
\eqn{c(x+ty)^3-(a+bt^3)z^3}
is nonzero. If $y\ne0$, use the linear coefficient $3cx^2y$. If $y=0$ and $z\ne0$, use the cubic coefficient. Otherwise the constant is $cx^3$. Take $t$ outside the finite union of their root sets and choose $u$ with $cu^3=-(a+bt^3)$. Then $G=P_1+tP_2+uP_3$ retains every edge of $P_1$, kills $D$ and has cube zero by the mixed-product equations. This contradicts the previous paragraph. The test applies whenever the three cubes are nonzero and their common linear constraints leave at most one dimension.

\subsubsection{General position would force a conic}

Assume now that every three columns are independent.

The following linear operation is useful. If a multiaffine form $U$ of degree $d$ in $N$ variables is killed by the row directions of a matrix [I | A], then

\eqn{U(X,Y)=F(Y-A^{\mathrm T}X)}

for a nonzero multiaffine $F$ in $N$ minus the number of rows variables. In particular $F$ has zero second derivative along every row of A, since $U$ is multiaffine also in the pivot variables. Conversely $U$ is determined by $F$. A homogeneous form of degree $d$ whose second derivative vanishes identically in a nonzero direction has multiplicity at least d-1 at that point, as is seen by taking the direction as the first coordinate. The complement of $F$ is the product of its variables times $F$ evaluated at their inverses. Thus on the torus it retains this multiplicity at the coordinatewise reciprocal point. If its degree equals d-1, its first derivative in that reciprocal direction vanishes identically. All statements here follow by ordinary homogeneous expansion, in characteristic zero.

Choose three pivot columns in $L$ and write its row reduction as [I | A]. All entries of A are nonzero by general position. Compress $U$ to seven variables as above and take complements. The resulting nonzero multiaffine cubic $V$ is killed by the rows of the entrywise reciprocal matrix $C$ of A. Its seven projective columns are pairwise distinct. If $C$ has rank three, choose any three independent columns and compress to four variables. Any row of the resulting nonpivot matrix has a vanishing second directional derivative on this cubic. A row with all four entries nonzero is impossible. After scaling the direction to all ones, the coefficient of each remaining variable in the second derivative is twice the sum of the three cubic coefficients containing that variable. The four equations force all four coefficients to vanish. Consequently each pivot row has at least one zero among the four other columns.

In the projective plane this says every line through two of the seven points contains a third point. To see this, extend the chosen pair to a basis and use the row for the third pivot. This is impossible. A line with at least four points would require at least four other exterior points in addition to any exterior point, by joining that point to the points on the line. Otherwise every line through any pair contains exactly three points. Choosing a projective basis $e_1,e_2,e_3$ and the point (1,1,1) off their three sides forces the other three points to be (1,1,0),(1,0,1),(0,1,1). These three must themselves be collinear by the pair condition, whereas their determinant has absolute value two. This proves rank $C$ is two.

Clearing the denominators in a linear dependence of its rows shows that all ten columns of $L$ lie on a conic a $yz+b$ $xz+c$ $xy=0$. This includes the three pivot columns. General position rules out a reducible conic.

\subsubsection{Uniqueness of the quartic and the row obstruction}

There is at most one $U$ up to scale. Indeed $C$ has rank two, with any two columns independent. Apply the same compression and complement to $V$, obtaining a multiaffine quadratic on five variables killed by two directions. Their matrix again has any two columns independent, because taking reciprocals of two nonzero coordinates preserves distinct projective points. The quadratic descends to a three-dimensional quotient, and vanishes on the images of the five coordinate vectors by multiaffinity. Any three of those images are independent by complementary minors. Five such points impose independent conditions on a plane conic, since the product of two lines through pairs of four points vanishes on those four but misses the fifth. This leaves dimension one. All transformations used above were injective.

Parametrize the smooth conic and rescale the original ten variables to arrange the columns as $(1,t,t^2)$ with $t$ distinct finite scalars. This scaling is applied to all original forms before forming complements. Let F(X) be the monic polynomial with these ten roots. An explicit nonzero solution for the quartic $U$, unique up to scale, is

\eqn{U_S=\frac{\prod_{a<b\in S}(a-b)^2}{\prod_{a\in S}F'(a)}.}

Indeed each directional derivative equation for a fixed triple reduces to the sum of g(t)/F'(t) over all ten roots for a polynomial of degree at most eight. It vanishes by interpolation.

Fix $t$. Evaluating the row equation on two distinct labels $a,b$ different from $t$ gives

\eqn{\sum_{u\ne t}\frac{R_{tu}(u-t)^2(u-a)^2(u-b)^2}{F'(u)}=0.}

The polynomials $(X-a)^2(X-b)^2$ for these pairs span all polynomials of degree at most four. For fixed a, varying $b$ gives $(X-a)^2$ times all polynomials of degree at most two. Varying a then spans all products of two quadratics. Assign $r(t)=0$ and $r(u)=R_{tu}(u-t)^2$. The five moment equations above imply that $r$ is an evaluation of a polynomial of degree at most four, by the same interpolation identity and dimension five. Consequently

\eqn{(u-t)R_{tu}=A_t(u)\quad(u\ne t)}

for a polynomial $A_t$ of degree at most three.

The matrix $M_{tu}=A_t(u)$ including the diagonal has rank at most four, and $M+M^{\mathrm T}$ is diagonal. At most eight diagonal entries can thus be nonzero, but a stronger interpolation argument eliminates all of them. Choose any four row labels I. Interpolate their polynomials to a bidegree at most (3,3) polynomial $K(t,u)$. For $u$ outside I, $K(t,u)=-A_u(t)$ by interpolation from the four row labels. Thus $K(t,u)+K(u,t)$ vanishes on all off-diagonal pairs of the six exterior labels. In each variable there are more than three roots successively, so $K$ is skew identically. It then agrees with $A_t(u)$ for every row including the diagonal. Dividing $K$ by $u-t$ gives a symmetric polynomial of degree at most two separately in each variable.

It follows that $P_i$ belongs to the subalgebra generated by the three linears $L$ since its off-diagonal coefficient matrix is the evaluation of a symmetric bidegree (2,2) polynomial, and diagonal coefficients play no role. Yet the substitution from the ordinary degree-seven homogeneous polynomials on the three generators into the square-zero algebra is injective. Indeed its polarization vanishes on any seven distinct columns if the substituted form vanishes. Holding six distinct columns fixed leaves four others spanning the three-space, so the seventh argument is arbitrary. Repeat, successively freeing all arguments. Thus $P_i^3 L_1$ cannot vanish since $P_i$ is nonzero, a contradiction.

\subsection{A binary relation on nine points}\label{p:nine-directions}

The characteristic is zero. Let $L,M$ be independent linear forms on nine points, whose coordinate columns are nonzero. Assume that no projective class has more than four indices. Then for quadratics $A,B$ the relation $LA+MB=0$ implies $A=-MN$, $B=LN$ for a linear form $N$.

After an invertible basis change and variable scaling let $L$ be the sum and let $M$ have entries $t_i$. For ordered pairs $e,f$ of distinct indices write $d(e,f)$ for the mixed difference of $B$ and $\delta_e$ for the difference of the two $t$ entries, as in Section~\ref{p:general-position}. Applying three differences to the relation gives

\eqn{\delta_e d(f,g)+\delta_f d(e,g)+\delta_g d(e,f)=0}

for three disjoint pairs. A pair with nonzero difference is called good. If $e$ is bad and $f$ is bad, the remaining five indices admit a good pair $g$, so $d(e,f)=0$. If $e$ is bad and $f$ is good, choose two disjoint good pairs $g,h$ on the remaining five indices. This is possible if no four of those indices are in a single class. The three equations using $e$ and two of $f,g,h$ force $d(e,f)=0$. If four are in one class, $f$ avoids that class. Split $f$ through a fresh point of this class into two ordered pairs. For each replacement the remaining five have maximum multiplicity at most three, so additivity proves the same assertion.

Suppose some class $E$ has size three or four. For $i,j\in E$ the differences $B_{ir}-B_{jr}$ are constant as $r$ ranges over points off $i,j$, by the preceding paragraph. They are differences of scalars $n_i-n_j$, by telescoping with a common outside index. Subtracting a relation $(-MN,LN)$ with these coefficients on $E$ makes $B$ invariant under permutations of $E$. A is then invariant too, since $L$ is invariant and injective on quadratics. We may subtract a multiple of $L$ from $M$, with the corresponding adjustment to A, so $M$ vanishes on $E$. Put $t=\sum_{i\in E}x_i$, $L=t+L_0$. Write

\eqn{A=a t^2+tR+P,\qquad B=b t^2+t S+Q}

with all coefficients off $E$. Comparing degrees three, two and one on $E$ gives $a=0$, $R=-b M$ and $P=-M(S-bL_0)$. The constant coefficient then gives $Q=L_0(S-bL_0)$ by injectivity of $M$ on quadratics on the at least five exterior points, where it is full. Take $N=bt+S-bL_0$.

It remains to handle classes of size at most two. For two disjoint good pairs put $u(e,f)=d(e,f)/(\delta_e\delta_f)$. On any four mutually disjoint good pairs every triangle has sum zero, so opposite entries are equal. Fix $e$. If good pairs $f$ and $f'$ off $e$ share one point, the remaining four points off the union of e,f,f' can be paired into two good pairs $g,h$, since no class has size three. Therefore $u(e,f)=u(g,h)=u(e,f')$. The graph of good pairs on the seven points off $e$ is complete multipartite with at least two parts, so its edges are connected by steps sharing an endpoint. It follows that $u(e,f)$ is constant in $f$. By symmetry it is the same constant for all $e$, since any two $e$ have a common disjoint good pair. The triangle equations give zero. All mixed differences thus vanish. As in Section~\ref{p:general-position} this gives $B=LN$ and then $A=-MN$ by injectivity.

\subsubsection{Application to a coordinate in the three-row space}

Use the notation for an independent triple of a thirteen-point example in Section~\ref{p:general-position}. Suppose the three rows span a coordinate variable $x$. Change their basis to $x,L,M$, taking $L$ and $M$ off $x$. The syzygy becomes

\eqn{xW+LU+MV=0,}

where $W,U,V$ are an invertible recombination of the three $P_i$. If all remaining projective multiplicities are at most four, the lemma yields $U_0=-MN,V_0=LN$ on deleting $x$. For a general pair $u,v$ write $uU+vV=K N+xC$ with $K=vL-uM$ full on the nine points. Its cube is annihilated by $x$ and $K$ since every mixed cubic product of the $P_i$ is zero and each $P_i^3$ is killed by all the rows. Its $x$ coefficient is $3K^2 N^2 C$. Hence $K^3 N^2 C=0$ on nine points. Injectivity in degree three gives $N^2 C=0$, so the cube vanishes identically in $u,v$. The three coefficient pairs for $U,V$ may include one zero pair, but have rank two. Among the nonzero pairs at least one has a singleton projective class. The cubes of at most three distinct binary linear forms are independent, forcing one $P_i^3=0$, impossible.

\subsection{A large projective class on nine points}\label{p:nine-heavy}

In the notation of Section~\ref{p:nine-directions}, suppose the rank-three row space contains a coordinate variable $x$ and a largest projective class on the remaining nine points has size at least five. The following argument excludes this case too.

Choose a basis $x,L,M$ of the rows, with $L$ full on the other nine points, $M$ vanishing on a largest class $E$ and nonzero off it. Both avoid $x$. Write $Z$ for the support of $M$, with $k=|Z|$ between one and four and $|E|=9-k$. The corresponding recombined quadratic relation is $xW+LU+MV=0$. Off $x$ write $A=U_0$ and $B=V_0$, so $LA+MB=0$. For scalars $u,v$ put

\eqn{uU+vV=R+xC,\qquad R=uA+vB.}

Here $C$ is linear on the nine points. Every cube of a linear combination of the three original quadratics is killed by every row. Multiplication of the displayed cube by $x$ and then the coefficient of $x$ in its product with $L$ therefore give

\eqn{R^3=0,\qquad L R^2 C=0.}

It suffices to show $R^2 C=0$ identically, since the binary-cubic argument of Section~\ref{p:nine-directions} then applies.

Subscripts $E$ denote restriction to $E$. A subscript consisting of one or two lower-case members of $Z$ denotes the coefficient of precisely those $Z$ variables, on $E$. Comparing Z-degrees zero and one in $LA+MB=0$ gives

\eqn{A_E=0,\qquad B_E=L_E N_E,\qquad A_z=-M_z N_E,}

for some linear form $N_E$ on $E$, since $L_E$ is injective on quadratics and linears. If $k\le3$, compare $u^k v^{3-k}$ in $R^3$ on all $k$ variables of $Z$. Each A needs a point of $Z$, hence uses exactly one, and each $B$ is restricted to $E$. Thus $L_E^{3-k}N_E^3=0$ after cancelling a nonzero scalar. As $|E|=6+(3-k)$ this implies $N_E^3=0$. For $k=4$ the $u^3$ coefficient on any three points of $Z$ gives the same conclusion. Therefore $N_E$ has support at most two.

\subsubsection{Three or four exterior points}

The degree-two equation for distinct $z,w$ in $Z$ reads

\eqn{L_E A_{zw}+M_z(B_w-L_w N_E)+M_w(B_z-L_z N_E)=0.}

Modulo the line of $L_E$ the vectors $(B_z-L_zN_E)/M_z$ sum to zero pairwise. There are at least three such vectors, so they all vanish in the quotient. Defining the coefficients $N_z$ by $B_z-L_zN_E=N_z L_E$ extends $N_E$ to a linear $N$ on the nine points. The same equations then give

\eqn{A=-MN,\qquad B=LN+B',\qquad R=(vL-uM)N+vB',}

where the quadratic $B'$ uses only $Z$.

Set $Y=E\setminus\operatorname{supp}(N_E)$, of size at least three. In $B^3=0$ compare successively Y-degrees three, two and one. As $N$ and $B'$ are supported off $Y$, and the first three powers of $L_Y$ are nonzero, this gives

\eqn{N^3=0,\qquad N^2 B'=0,\qquad N(B')^2=0.}

If $N$ uses two points, every term of $B'$ meets that pair. Thus each term of $R^2C$ contains the pair. Removing it leaves a cubic on seven points killed by a full linear form, hence zero.

If $N$ uses at most one point, then $|Y|\ge4$ and $N^2=0$. The Y-degree of $R^2C$ is at most two, since $R^2=2v(vL-uM)N B'+v^2(B')^2$. Its Y-degree-two component is $L_Y C_Y$ times a coefficient outside $Y$. That component is killed by $L_Y$, by comparing the highest degree in $LR^2C=0$. Injectivity of $L_Y^2$ on linears forces the component to vanish. The remaining components vanish in decreasing Y-degree by injectivity of $L_Y$ in degrees one and zero.

\subsubsection{One or two exterior points}

Put $T=R^2C$. Its degree-zero part in $Z$ is $v^2 L_E^2 N_E^2 C_E$, killed by $L_E$. When $N_E$ uses two points, deleting the pair leaves at least five points. The cube of the full linear restriction is injective on linear forms there, so $C_E$ is supported on the pair for $v\ne0$, and then identically by polynomial dependence. Hence $T_E=0$. When $N_E$ uses fewer points this is immediate.

For each $z\in Z$ we now have

\eqn{T_z=2vL_E N_E R_z C_E+v^2 L_E^2 N_E^2 C_z,\qquad L_E T_z=0.}

If $N_E$ uses two points, $T_z$ contains both since $C_E$ is supported on the pair. Removing them leaves a quadratic on at least five points killed by a full linear form, hence zero. If $N_E$ uses only one point a, then $T_z$ is $x_a L_{E-a}$ times a quadratic on $E-a$. Injectivity of $L_{E-a}^2$ on quadratics on at least six points gives zero. If $N_E=0$ both terms vanish. For $k=2$ the final coefficient is a cubic killed by the full linear form $L_E$ on seven points, hence zero.

This proves $(uU+vV)^3=0$ identically in every case. Since the two recombinations have rank two among three quadratics, at least one nonzero coordinate pair is a singleton projective class. The binary-cubic independence argument then contradicts the nonzero cube of that original quadratic. In combination with the small-class case, no row space containing a coordinate variable is possible.

\subsection{Exclusion of projective multiplicity at least five}\label{p:large-multiplicity}

Assume the thirteen-point setting of Section~\ref{p:general-position}. In particular the three pair rows $L_i$ have rank three, all columns are nonzero, the three $P_i^3$ are nonzero and killed by every row, and all mixed cubic products vanish. By Section~\ref{p:nine-heavy} their row span contains no coordinate variable.

\par\noindent\textbf{Proposition.}  No projective column can occur five or more times.

Let $E$ be a projective class of size $e\ge5$, and put $Z=T\setminus E$, $k=10-e$. Choose a row basis $L,M,N$ with $L$ full and $M,N$ supported on $Z$. These last two rows have rank two and no common zero column on $Z$ by maximality of $E$. The absence of coordinate variables forces $k\ge3$, so $k\in\{3,4,5\}$. Deleting any single column of the two-row matrix on $Z$ leaves rank two, since otherwise a linear combination would be supported only on the deleted point. In particular substitution of $M,N$ on ordinary homogeneous binary quadratics is injective. Indeed, a vanishing substitution has polarization zero on every pair of distinct columns. Fixing one column, the others still span, so the polarization is zero identically.

Write the three-row equation as

\eqn{LU+MV+NW=0,\qquad U=\sum_i a_iP_i,}

where $a\ne0$. The forms $U,V,W$ are obtained by an invertible linear change from the three $P_i$. Subscript $E$ denotes restriction to $E$ and $[j]$ denotes the Z-degree-j component. The first two components of this equation give

\eqn{U_E=0,\qquad V_E=L_E K,\qquad W_E=L_E H,\qquad U_{[1]}=-MK-NH}

for linears $K,H$ on $E$. Indeed multiplication by $L_E$ on quadratics is injective, and the two independent rows $M,N$ on $Z$ allow the two restricted quadratics to be recovered from the degree-one equations. In particular

\eqn{(P_i)_E=L_E B_i,}

where the $B_i$ span precisely the span of $K,H$. Each $U^2P_i=a_i^2P_i^3$ is killed by $L,M,N$.

\subsubsection{The Z-degree-two part}

This part of $U^2P_i$ is

\eqn{(MK+NH)^2 L_E B_i.}

It is killed by $M$ and $N$ separately. If $k=5$, multiplication by a full combination on $Z$ is injective on quadratics, so the part is zero. If $k=4$, this part is in the ideal of $M,N$ in $Z$ and killed by both. The middle-degree observation of Section~\ref{p:foundation} again forces zero, applied coefficient by coefficient on $E$. Thus in both cases injectivity of binary quadratic substitution on $Z$ shows that every cubic product of $K,H$ is killed by $L_E$.

For $k=3$, the two-row matrix on $Z$ has every pair of columns independent. Change its row basis, compensating in the choice of $V,W$, and scale the three variables so $M=(1,1,0)$ and $N=(0,1,1)$ in coefficient notation. This is possible because a linear dependence among the three columns has all coefficients nonzero. Now $M^3=N^3=0$ and $M^2N=MN^2\ne0$. Multiplication of the displayed degree-two component by $M$ and $N$, using injectivity of $L_E$ on cubics on seven points, gives

\eqn{(2KH+H^2)B_i=(K^2+2KH)B_i=0.}

Substituting $K$ and $H$ for $B_i$ gives $2K^2H+KH^2=K^2H+2KH^2=0$, and then $K^3=H^3=0$. Thus the same conclusion holds in this case.

\subsubsection{Completing the argument}

On at least five points, a full linear form $L_E$ cannot kill $B^3$ for a linear form $B$ unless $B$ has support at most two. Indeed if $B$ misses a point, extracting it gives $B^3=0$. If $B$ is full, normalize it to the sum. The entries of the transformed $L_E$ must sum to zero on every four-set. Subtracting overlapping four-set equations makes all entries equal and therefore zero, impossible.

Hence $K,H$ together use at most two points, by applying this observation to a generic combination. The Z-degree-two component vanishes in every case. At Z-degree three we have

\eqn{U_{[1]}^2(P_i)_{[1]}+2U_{[1]}U_{[2]}L_E B_i.}

Every surviving term must use both points of the common support. Since this is the first potentially nonzero Z-degree, its coefficients are killed by $L_E$. Removing the two common variables leaves a linear form killed by a full form on at least three remaining points. This forces zero. Any first subsequent nonzero $Z$ component would have E-degree at most two and be killed by $L_E$, impossible by injectivity. Thus $a_i^2P_i^3=0$ for all $i$, a contradiction.

\clearpage
\section{Thirteen points. Distinct columns}\label{app:distinct}

\subsection{Ten distinct projective columns would have to lie on two lines}\label{p:distinct}

Assume the setting and notation of Section~\ref{p:general-position}. The matrix of three pair links at a fixed independent triple has rank three. Suppose its ten columns represent ten distinct projective points. Put $W=P_i^3\ne0$ and let $U$ be its ordinary complementary quartic, annihilated by the three row directions. We work over the algebraic closure.

We will use a seven-point observation from the proof in Section~\ref{p:general-position}. An ordinary nonzero multiaffine cubic on seven variables cannot be killed by three independent directions whose seven columns are nonzero and projectively distinct. Indeed compress at any three independent columns. A nonzero cubic on the remaining four variables has zero second derivative along each compressed direction. None can be full since the four-by-four matrix of sums of triples through each variable is invertible. Hence every joining line of the seven points has a third point. The elementary seven-point argument in that proof excludes this.

Call a line ordinary if it contains exactly two of the ten points.

\par\noindent\textbf{An ordinary triangle.}  Suppose three points form a triangle with ordinary sides. Use them as pivots. In the reduction $[I\mid A]$ every entry of A is nonzero. As in Section~\ref{p:general-position}, compressing the quartic and taking complements gives a nonzero multiaffine cubic killed by the three rows of the entrywise reciprocal matrix. Its seven columns remain projectively distinct. By the observation the reciprocal matrix has rank at most two. Clearing denominators in its row dependence gives a conic through all ten points. A smooth conic would put them in linear general position, already excluded by Section~\ref{p:general-position}. A singular conic splits into two lines, giving the claim.

\par\noindent\textbf{A line containing exactly three points.}  Let $S$ be those three column indices and $Y$ the other seven. A row combination zero exactly on $S$ is full on $Y$ and kills $W$. Thus every term of $W$ uses at least four points of $Y$, and every term of $U$ meets $S$. Since the three points of $S$ span a line, choose two of the directions whose restrictions to $S$ have rank two. The component $U_1$ of degree one on $S$ is nonzero. Otherwise the component of smallest S-degree would have degree at least two on $S$ and would be killed by both restricted directions, by comparing derivatives at one lower degree. Such a component would be a power of the single linear coordinate on the quotient of the three variables by the two directions, with coefficients on $Y$. No such power of degree at least two is multiaffine.

Write $U_1=\ell V$ where $\ell$ is the one linear coordinate and $V$ a nonzero cubic on $Y$. Every coefficient of $\ell$ is nonzero since the three points are distinct. In fact $\ell$ divides $U$. To see this, invariance under the row directions allows us to translate the $S$ variables by any vector in the plane $\ell=0$, with a corresponding translation of the $Y$ variables. When the initial $S$ variables are in this plane, translate them to zero. The result vanishes since $U$ has no S-free part. Because $U$ is multiaffine and all three coefficients of $\ell$ are nonzero, its quotient is independent of $S$, so $U=\ell V$. Thus $V$ is killed by the restricted row directions on $Y$. The seven-point observation forces the remaining seven points to be collinear.

\par\noindent\textbf{Neither alternative.}  There is no ordinary triangle, and each nonordinary joining line contains at least four points. If a largest line has $r$ points with $r\ge5$, let $B$ be the $s=10-r\le5$ remaining points. If two points of $B$ form an ordinary pair, each point on the largest line must lie on a nonordinary joining line through one of those two points. For each endpoint at most $\lfloor(s-1)/2\rfloor$ such lines meet the largest line, since each uses two other points of $B$. This gives $r\le4$, impossible. Hence every pair of $B$ is on a line containing at least three points of $B$. A set of at most five points with this property is collinear. Otherwise joining an exterior point to each of three collinear points needs three more distinct points. This gives the desired pair of lines.

It remains that every nonordinary joining line has size four. Call these lines large. No point can be on three large lines. Three would exhaust all ten points, and any further large line could meet those three in at most three points. Choosing one additional point on each of the three lines would then give an ordinary triangle. Hence every point lies on at most two large lines. If there are $h$ large lines then $4h\le20$. The graph of ordinary pairs has $45-6h$ edges and is triangle-free, hence has at most 25 edges. For example, the sum of degrees at the endpoints of an edge is at most ten, so summing and applying Cauchy--Schwarz proves this bound. Thus $h=4$ or 5.

If $h=4$, the sixteen incidences require at least six points on two large lines, and there can be at most six, one per pair. Each of the four lines then has one point on no other large line. Any three of these form an ordinary triangle. If $h=5$, each of the ten points is on two large lines, and these are exactly the ten pairwise intersections, with no three lines concurrent. This is excluded by Section~\ref{p:k5-exclusion}. All cases prove the assertion.

\subsection{Excluding the ten pairwise intersections of five lines}\label{p:k5-exclusion}

Let $\ell_1,\ldots,\ell_5$ be five distinct lines in the projective plane over a field of characteristic zero, with no three concurrent. Index their ten intersection points by the edges $ij$ of $K_5$. Let $C$ be a three-row matrix with these ten projective columns, with an arbitrary nonzero representative at each edge. We prove that the only ordinary multiaffine homogeneous quartic $U$ killed by directional differentiation along the three rows of $C$ is zero.

\subsubsection{Edge covers and compression}

For each $i$ there is a row combination whose nonzero entries are precisely at the six edges avoiding $i$, by evaluating the equation of $\ell_i$. Restrict $U$ to those six variables. Its directional derivative along that full direction is zero. On six variables differentiation along a full direction is injective on multiaffine quartics. Indeed after scaling to the all-ones direction and complementing monomials this is injectivity of multiplication by the sum on quadratics in the commutative square-zero algebra. Thus \textbf{each nonzero coefficient of $U$ uses an edge incident to every vertex of} $K_5$.

Choose the three pivot edges $12,15,34$. They are independent because $34$ is not on $\ell_1$. Row reduce $C$ to $[I\mid D]$ in that order. With the three pivot variables denoted by $X$ and the other seven by $Y$, ordinary directional invariance gives

\eqn{U(X,Y)=F(Y-D^{\mathrm T} X),\qquad F(Y)=U(0,Y).}

In particular $F$ is multiaffine and retains the edge-cover condition. Each row $d$ of $D$ satisfies $\partial_d^2 F=0$ by multiaffinity in the corresponding pivot variable.

The first two rows $d,e$ of $D$ are full on the seven nonpivots. For the first row a zero would lie on the line through 15 and 34. Any third edge shares an endpoint with one of these disjoint edges, forcing that joining line to be one of the original five and to contain a point off it. The same argument applies to 12 and 34 for the second row.

Take the ordinary complementary cubic $V$ in the seven variables, with $[Y_S]V=[Y_{S^c}]F$. Then

\eqn{\partial_{1/d}V=\partial_{1/e}V=0,}

where reciprocals are entrywise. Indeed $\partial_d^2 F=0$ means that, in coordinates with first direction $d$, $F$ has degree at most one in the first variable. Homogeneity implies that $F$ vanishes to order at least three at $d$. Inversion on the torus followed by multiplication by the product of the variables preserves this multiplicity at $1/d$. A homogeneous cubic of multiplicity three at a nonzero vector is independent of that direction, by expanding in coordinates with that vector first.

\subsubsection{Three classes in the two-row projection}

The columns of the two reciprocal rows have exactly three projective classes,

\eqn{A=(13,23,35),\qquad B=(14,24,45),\qquad c=25.}

In fact taking reciprocals of both nonzero coordinates preserves projective equality. Before reciprocation the two-row projection has center 34, so these classes are precisely the two lines $\ell_3,\ell_4$ and the remaining point. The point 25 is on neither line.

After scaling the seven variables the two differential equations are equivalent to

\eqn{D_A V=D_B V=\partial_c V=:R, \qquad D_A=\sum_{a\in A}\partial_a,\quad D_B=\sum_{b\in B}\partial_b.}

To justify the normalization, first scale to equal representatives within each class. The three distinct projective directions have a one-dimensional relation with all three coefficients nonzero. Absorb these coefficients by three further class scalings. These operations preserve the support of the coefficient array. Only the zero pattern of the correspondence between $V$ and $F$ will be used below.

We have $D_A R=D_B R=0$ since the ordinary derivatives commute and $\partial_c^2 V=0$. Also $R$ uses no $c$. On a triple, the sum of deletions from degree two to one is an isomorphism, with determinant of absolute value two in complementary indexing. Consequently

\eqn{R=\sum_{a\in A, b\in B} r_{ab}Y_aY_b}

with every row sum and every column sum of $r$ equal to zero.

Write $X_A=\sum_{a\in A}Y_a$ and similarly for $B$. Then $V$ is uniquely determined by $R$ and satisfies

\eqn{V=(Y_c+X_A+X_B)R}

with multiplication on the right in the commutative square-zero algebra, equivalently followed by deletion of all nonsquarefree terms. Indeed a linear $p$ on a triple with coefficient sum zero has $D_A(X_A p)=p$ under this convention, by direct calculation. It follows coefficientwise that the displayed expression has all three indicated derivatives equal to $R$. The difference from $V$ is independent of $c$ and killed by both deletion sums. Every nonzero bidegree of a cubic in A and $B$ has degree at least two in one triple, where the deletion sum is injective. Thus the difference vanishes.

\subsubsection{Incompatible coefficients}

A term of $F$ must use 13 or 14 to meet vertex 1, as 12 and 15 were pivots. No term of $V$ can therefore contain both the first member $a_1=13$ of A and the first member $b_1=14$ of $B$. Their coefficient together with $c$ gives $r_{11}=0$. Taking a second A-member or a second B-member then gives $r_{i1}=r_{1j}=0$ for $i,j\in\{2,3\}$. The remaining two-by-two matrix has zero row and column sums. If nonzero it must have $r_{33}\ne0$. This forces the coefficient of $35,45,25$ in $V$ to be nonzero. The complementary coefficient in $F$ uses $13,14,23,24$, missing vertex 5. This contradiction gives $R=0$, hence $V=F=U=0$.

In the thirteen-point reduction the nonzero complement of $P_i^3$ would be such a quartic, so this configuration is excluded.

\subsection{The thirteen-point problem with the column configuration on two lines}\label{p:two-lines}

Use the notation of Section~\ref{p:general-position}. For an independent triple, let $L_1,L_2,L_3$ be its three pair rows on the other ten points $T$. The ten columns are nonzero. By the earlier rank argument these rows have rank three. By Section~\ref{p:nine-heavy}, their span contains no coordinate variable.

\par\noindent\textbf{Proposition.}  The ten projective columns cannot be distinct points on a union of two projective lines.

Fix one restricted link $P$ of a vertex of the triple. We use only

\eqn{R=P^3\ne0,\qquad P^4=0,\qquad L_jR=0\ (1\le j\le3),\qquad x_i(\partial_iP)R=0\ (i\in T).}

The last equation follows by keeping the terms containing $i$ in $P^4$. All coefficient extractions use the multiaffine representative. We work in characteristic zero.

\subsubsection{Auxiliary facts on a projective line}

Let $n=2d+1\ge3$. On $n$ points take two linear forms whose projective columns are pairwise distinct and nonzero. Normalize by basis choice and individual variable scalings to $M=\sum x_i$, $L=\sum t_i x_i$ with distinct finite $t_i$. In the square-zero algebra the common kernel of $M,L$ on degree $d+1$ has dimension one. Its generator $q$ has every coefficient nonzero. The entire linear annihilator of $q$ is $\langle M,L\rangle$. If $n\ge7$ and a quadratic A satisfies $x_i(\partial_i A)q=0$ for every $i$, then $A\in\operatorname{Sym}^2\langle M,L\rangle$. Here and below symmetric powers mean the image under multiplication in the square-zero algebra.

For the dimension assertion, take complements of $q$ to get the ordinary multiaffine form $U$ of degree $d$ whose coefficient on $S$ is the coefficient on its complement in $q$. The two directional derivatives of $U$ along the given rows vanish identically. For $n=3$ the result is immediate. For $n\ge5$ row-reduce the directions to $[I_2\mid A']$. In ordinary variables $X$ for the pivots and $Y$ for the others, the form is $F(Y-(A')^{\mathrm T}X)$ for a multiaffine $F$ in $2d-1$ variables. In particular $F$ has zero second derivative in each of the two row directions of $A'$. This says $F$ vanishes to order at least $d-1$ at each of these points, as is seen by making the direction a coordinate vector in the ordinary polynomial ring. Each entry of $A'$ is nonzero because every two original columns are independent. Taking the complement of $F$ multiplies the reciprocal substitution by the product of the variables, preserving this multiplicity at the reciprocal points. The complement has degree $d-1$ and therefore has zero directional derivatives in the two reciprocal directions. To justify the latter implication, in coordinates where the point is the first coordinate vector, vanishing to the full degree precludes every term involving the first variable. Pairwise distinctness of the projective columns persists under entrywise inversion of two nonzero coordinates. The operations are injective, so induction bounds the dimension by one.

With $f(X)=\prod_i(X-t_i)$ an explicit solution is

\eqn{U_S=\frac{\prod_{i<j\in S}(t_i-t_j)^2}{\prod_{i\in S}f'(t_i)}\qquad(|S|=d).}

Indeed interpolation gives $\sum_i g(t_i)/f'(t_i)=0$ whenever $\deg g\le n-2$. This gives the two derivative equations directly, including zero summands at repeated indices. It also proves the support assertion.

For $0\le r\le d-1$ the polynomials $\prod_{i\in I}(X-t_i)^2$ indexed by $r$ distinct points span all polynomials of degree at most $2r$, even when one additional label is forbidden. To see this, fix $r-1$ points and vary the last over at least three other allowed points. Their squares span all quadratics. Inductively free the remaining slots in the same way. Consequently if $\sum h_i x_i$ kills $q$, the vector $h$ annihilates the moments through degree $2d-2$ with weights $1/f'(t_i)$. Equivalently $h$ is the evaluation of a polynomial of degree at most one. In general through degree $m$ the weighted moments have rank $m+1$ by Vandermonde, and their nullspace is exactly the evaluation of polynomials of degree at most $n-m-2$, by interpolation and dimension.

For the quadratic assertion, the row at $i$ gives weighted moment equations through degree $2d-4$ for $h_j=(t_j-t_i)^2 A_{ij}$, with $h_i=0$. Hence $h$ is the evaluation of a polynomial of degree at most three vanishing at $t_i$. Write

\eqn{(t_j-t_i)A_{ij}=K_i(t_j),\qquad \deg K_i\le2\quad(j\ne i).}

Choose three labels and interpolate their $K_i$ in the first variable to get $K(X,Y)$ of degree at most two in each variable. For any exterior label $j$, $K(X,t_j)=-K_j(X)$ by interpolation from the three chosen labels. Therefore $K(X,Y)+K(Y,X)$ vanishes on the off-diagonal pairs of the at least four exterior labels. Holding one exterior coordinate fixed gives at least three roots in the other. A second interpolation gives skew symmetry identically. Thus $K$ agrees with every $K_i$ on its row, and division by $Y-X$ gives a symmetric polynomial of bidegree at most $(1,1)$. This proves the quadratic assertion.

We also use that substitution of two such independent forms on $n$ points is injective on homogeneous binary polynomials through degree $n-1$. Indeed the polarization of a vanishing homogeneous polynomial is zero on any tuple of distinct columns of its degree. Fixing all but one column leaves at least two distinct projective columns, hence the last argument can be arbitrary. Successively free the arguments. In particular a nonzero form obtained by substitution in degree at most $n-2$ cannot be killed by a nonzero linear combination of the two forms.

\subsubsection{Even blocks}

On an even block $E$ of size $2a\ge2$, let $M$ be full and let the columns of $M,L_E$ be pairwise projectively distinct. Multiplication by $L_E$ on the middle-degree kernel of $M$ is injective. Indeed a common kernel vector would violate Hadfield Lemma 30, since the classes of equal ratios are singletons.

The middle-degree forms $T'$ satisfying $M T'=L_E^2 T'=0$ form a line. In fact

\eqn{T'\longmapsto(x_p-L_E)T'}

identifies that space with the common kernel in degree $a+1$ of $M$ and $L_E+x_p$ on the block with a new point $p$. The added column is distinct because $M$ was full. Comparing the two coefficients of $x_p$ proves the identification. For a generator $T_E$ put $U_E=L_E T_E$. Both $T_E$ and $U_E$ have all coefficients nonzero by the odd-block result. The full linear annihilator of $T_E$ on $E$ is the line of $M$. To see this, normalize $M$ to the sum and take any further annihilator. Hadfield \cite[Lemma 30]{H2} forces every term to occupy half of each class. Full coefficient support is incompatible with more than one class, as exchanging one selected and one unselected label in different classes changes this occupancy.

\subsubsection{Reduction to two odd or two even blocks}

The two lines meet in a projective point $p$. There are at least two columns exclusive to either line, because a singleton outside a line gives a coordinate variable in the row space. Choose a basis of the three rows of the form $M,N,L$, where $M$ and $N$ vanish on opposite lines and $L$ is full. Let $E$ be the support of $M$, $Z$ the support of $N$. They are disjoint, and their union omits only $p$ if it is one of the ten columns. On each of $E,Z$ the two nonzero rows give pairwise distinct projective columns. Use $L_E,L_Z$ for the restrictions. A full linear form on a block of size $s$ killing a form forces every term to use at least $\lceil s/2\rceil$ points there, by Hadfield \cite[Lemma 3]{H2}.

If $p$ is absent and the sizes $2a+1,2b+1$ are odd, the degree-six form $R$ has precisely bidegree $(a+1,b+1)$ by this bound. Then $L_E,L_Z$ separately kill $R$ and hence

\eqn{R=\gamma q_E q_Z\qquad(\gamma\ne0)}

by the odd-block result.

If $p$ is present, call the even block $E$, of size $2a$, and the odd block $Z$, of size $2b+1$. Scale $L=L_E+L_Z+x_p$ by normalizing the variable at $p$. Write $R=R_0+x_p R_1$. Then $R_0=-(L_E+L_Z)R_1$, and $(L_E+L_Z)^2 R_1=0$. The nonzero $R_1$ has bidegree exactly $(a,b+1)$ by the half-support bounds, since $a+b=4$. The separate bidegrees imply $L_E^2 R_1=0$ and $L_E L_Z R_1=0$. Since $L_E$ is injective on the middle kernel of $M$, one has $L_Z R_1=0$. It follows that $R_1=\gamma T_E q_Z$. Thus $R=\gamma(x_p-L_E)T_E q_Z$ has the same odd-odd description on $E\cup\{p\}$ and $Z$.

When $p$ is absent and both sizes are even, write $|E|=2a, |Z|=2b$ with $a+b=5$ and $a\ge b$. The only bidegrees possible for $R$ are $(a+1,b)$ and $(a,b+1)$. The first component is killed by $L_E$, the second by $L_Z$, and their images by $L_Z,L_E$ respectively are negatives of each other. Denote the first component by $V$ and second by $W$. These are killed by both $M,N$. The common value $L_Z V=-L_E W$ is nonzero by middle injectivity in each block. Moreover $V$ belongs to

\eqn{\bigl(L_E\ker(M|_{A_a(E)})\bigr)\otimes\ker(N|_{A_b(Z)}).}

Indeed $L_Z$ is injective on the second factor and its image of $V$ belongs to the indicated first factor tensored with the ambient $Z$ space. Interchanging the roles gives the analogous statement for $W$. Thus $V=L_E S$ and $W=-L_Z S$ for one common $S$ in the tensor product of the two middle kernels, since $L_E L_Z$ is injective there. The remaining equations are $L_E^2 S=L_Z^2 S=0$, whence

\eqn{R=\gamma(U_E T_Z-T_E U_Z),\qquad \gamma\ne0.}

\subsubsection{Odd blocks}

In the odd-odd description, each block has at least three points, and the possible sizes are $7+3$ and $5+5$. Decompose $P=A+B+C$, where A and $B$ are the internal quadratics on the two blocks and $C$ is the crossing form. Write $A_i=\partial_i A$ and $C_i=\partial_i C$ for $i\in E$, using $E$ to denote the first odd block, including $p$ when applicable. In the row equation at $i$ the internal and crossing terms have distinct bidegrees. Full coefficient support gives $x_iq_E\ne0$, so $C_i q_Z=0$, and $x_i A_i q_E=0$. Applying the same argument from $Z$ shows that $C$ belongs to the tensor product of the two distinguished linear spans on the blocks.

For $7+3$, the odd-block quadratic assertion puts A in the second symmetric power of its two linears. Thus every coefficient of $R=P^3$ at a fixed $Z$ monomial lies in the fourth symmetric power on the seven-point block whenever its E-degree is four. This puts $q_E$ there, impossible by injectivity in degree five since a nonzero distinguished linear form kills it.

For $5+5$, the two factors $q_E,q_Z$ are cubics outside their respective third symmetric powers, again by injectivity in degree four. If $A^2\ne0$, the $(4,2)$ equation $A^2B+AC^2=0$ would put $B$ in the second symmetric power on $Z$, by taking a nonzero coefficient of $A^2$. The $(3,3)$ equation

\eqn{\gamma q_E q_Z=C^3+6ABC}

would then put $q_Z$ in the forbidden third power. Thus $A^2=B^2=0$ by symmetry, and $AC^2=BC^2=0$.

The crossing form $C$ is nonzero. If it has rank one, write $C=st$ for nonzero distinguished linears on the two blocks. Their cubes are nonzero because each uses at least four points. The $(3,3)$ equation is a nonzero pure tensor equal to $s^3\otimes t^3+6As\otimes Bt$. A sum of two pure tensors can have rank one only if one pair of factors is dependent, including the case of a zero second term. Thus $q_E$ is proportional to $s^3$ or $q_Z$ to $t^3$, impossible.

In rank two, write $C=s_1t_1+s_2t_2$ with each pair a basis of its distinguished linear span. The three degree-two products on $Z$ are independent by injectivity. Thus $AC^2=0$ implies $Ah^2=0$ for every $h$ in the distinguished span on $E$. The quadratic A is nonzero by the $(3,3)$ equation and the exclusion of $q_E$ from the third power. If A omits a point $i$, extract $i$ in $Ah^2=0$ for generic $h$ to find that the restrictions of both distinguished linears to the other four points kill A. This contradicts middle injectivity for two forms on four points with distinct projective columns. If A is a full five-point star, taking its center out of $Ah^2=0$ contradicts injectivity of the square of a full linear form on linears on the other four points. In the remaining case Hadfield \cite[Lemma 4]{H2} makes A a five-point block and \cite[Lemma 5]{H2} excludes a full $h$. This finishes the odd blocks.

\subsubsection{Even blocks}

Here $|E|,|Z|$ are $8,2$ or $6,4$. Use $P=A+B+C$ as above, and put $C^j=\partial_j C$ for $j\in Z$. Comparing bidegrees of the row equation at $i\in E$ gives

\eqn{x_i A_i U_E=0,\qquad x_i A_i T_E\otimes U_Z=x_i U_E\otimes C_iT_Z.}

Here $x_i U_E\ne0$ since $|E|\ge6$ and $U_E$ has all coefficients nonzero. Hence $C_i T_Z=c_i U_Z$ for a scalar $c_i$. The row equation at $j\in Z$ at highest E-degree gives $C^j U_E=0$, since $x_j T_Z\ne0$ even when $Z$ has just two points. The linear form $c=\sum_{i\in E}c_i x_i$ is a linear combination of the $C^j$. Indeed apply a fixed linear functional taking $U_Z$ to one to $C_i T_Z=c_i U_Z$. Thus $c U_E=0$.

Add a new point $p$ to $E$ and form

\eqn{\widetilde A=A+x_p c,\qquad q=(x_p-L_E)T_E.}

The row equations $x_i(\partial_i\widetilde A)q=0$ on $E$ follow from the two displayed identities. The equation at $p$ is exactly $c U_E=0$. This block has odd size at least seven, so the odd-block result implies $\widetilde A\in\operatorname{Sym}^2\langle M,L_E+x_p\rangle$. In particular $A\in\operatorname{Sym}^2\langle M,L_E\rangle$.

For $8+2$, we have $A^3=0$ because $R$ has no pure $E$ term. Degree-six substitution is injective on the eight-point block, forcing $A=0$. This makes the nonzero $(5,1)$ component of $P^3$ impossible. For $6+4$ the reverse argument from $Z$ in the second displayed row identity gives $C^j T_E=c'_j U_E$ because $x_j U_Z\ne0$. Thus $C^j\in\langle M,L_E\rangle$ by the linear annihilator of $T_E$. Every $E$ coefficient of $P^3$ now belongs to the corresponding symmetric power of these linears. Looking at degree $(3,3)$ puts $T_E$ in their third symmetric power. But $M T_E=0$, contradicting degree-four injectivity on six points.

This proves the proposition, using \cite[Lemmas 3, 4, 5 and 30]{H2}.

\clearpage
\section{Thirteen points. Fourfold columns}\label{app:four}

\subsection{Two local tests}\label{p:tests}

Let a missing triple of the thirteen-point cubic give a three-by-ten rank-three matrix. Write the cubic off the triple as $D$ and its three restricted quadratic links as $P_i$. Thus every four vertices contain a nonzero triple, so any restriction of $D$ to $n$ vertices has transversal number at least $n-3$. Every pair in the original cubic occurs. We use

\eqn{P_iD=0,\quad P_iP_j=-D L_k,\quad \sum L_iP_i=0, \qquad P_i^3\ne0,\quad L_jP_i^3=0.}

Here the middle pair equation is for distinct $i,j,k$. All mixed products of three P's vanish. The P's are independent by multiplication by each square. The cube of every recombination, and more generally any product of three recombinations, is killed by every row. No two independent recombinations can span a pencil all of whose cubes vanish. Indeed among the at most three nonzero coordinate pairs there is a singleton projective class since their rank is two. Expanding the cube and using independence of distinct binary cubes forces the corresponding original cube to vanish.

A full linear form on $s$ variables kills no nonzero r-form when $s\ge 2r+1$. If it kills an arbitrary form, each surviving monomial uses at least half the support. On the middle level of an even number of points, a nonzero form killed by rows with a full combination cannot lie in their ideal, by Section~\ref{p:foundation}.

Every nonzero quadratic $Q$ killing $D$ has no linear annihilator. For a proposed annihilator with support of size 3 or 4, half-support confines $Q$ to those points, contrary to $t(D)\ge 7$ since every term of $D$ must meet the support of $Q$. Support at least 5 is impossible by injectivity. Support one or two yields a graph cover of size at most two. In fact no such $Q$ can have a cover of size at most two. Remove a minimum cover, leaving at least eight points. The restriction of $D$ there has transversal number $\ge 5$. In $QD$, comparing each single cover variable shows that its crossing row kills this restriction, impossible for a nonzero linear form, since a cubic with such an annihilator needs at most four points in a cover. Minimality makes each crossing row nonzero. This proves both assertions.

We will also need that such $Q$ cannot have a cover of size three. For this, first show that every seven-point restriction of the original cubic has no isolate. If a vertex $v$ were isolated in such a restriction, the full quadratic link at $v$ would have a six-point independent set. Extend to a maximal independent set $F$. The cubic on $F$ has all triples nonzero, since a missing triple there together with $v$ is impossible. Each crossing row of the link kills this cubic by taking the single exterior-variable coefficients of the zero product of the link with the cubic off $v$. Every exterior row is nonzero by maximality. There is an exterior vertex since $v$ is active. If a nonzero row has support $s$, the least intersection of a triple in $F$ with that support is $\max(0,3+s-|F|)$, which must be at least $s/2$. Thus $|F|=6$ and every crossing row is full. Two nonproportional rows killing a full-support middle form are impossible by the middle-level class criterion of Section~\ref{p:foundation}. Consequently all six exterior rows are proportional and full. The (4,4) component of the fourth power of the full link is the fourth power of this rank-one crossing form, which is nonzero on six plus six variables. This contradicts the full-link bound. On any seven points the restricted cubic needs at least four points in a cover. A linear annihilator would have support exactly six by half-support (for support up to five the cover has size at most three). All triples would then have to be inside those six, leaving an isolate. Therefore there is no such annihilator. The same single-cover-variable argument as above now excludes three-point covers of $Q$.

\subsection{Four coincident columns with the other six spanning the plane}\label{p:multiplicity4}

Let $E$ be a fourfold class, scaled to columns $(1,0,0)$, and $Z$ the six remaining labels. Choose a full first row $L$ and rows $M,N$ zero on $E$. On $Z$ their binary columns are nonzero with multiplicity at most four, since a line of weight nine is impossible. Write $l=L|_E$. After inverse-transpose recombination of the links we have $LU+MV+NW=0$. Hence $lU_E=0$, and the coefficient at each $z\in Z$ modulo $l A_1(E)$ gives

\eqn{L_z[U_E]+M_z[V_E]+N_z[W_E]=0.}

As the six columns span, each class vanishes. Multiplication by $l^2$ on linears is injective on four points. Thus

\eqn{U_E=0,\qquad V_E=lK,\qquad W_E=lJ,\qquad U_{11}=-MK-NJ}

by canceling $l$ in the one-label equations. Here the last subscript means one point in each part. The component of $U^3$ with three $Z$ variables is $-(MK+NJ)^3$. Each coefficient in $E$ is in the middle level on $Z$, killed by and in the ideal of $M,N$. It vanishes by the middle-degree observation.

For binary multiplicity at most three, cubic substitution on $Z$ is injective. All triple products of $K,J$ therefore vanish. Together they use at most two points, as seen by taking a generic combination. If a binary class $F$ has size four, arrange $M$ full on it and $N$ supported exactly on the other two labels $x,y$. Comparing $F$-degrees three, two, one gives successively $K^3=K^2J=KJ^2=0$. If $K$ uses two points the second identity confines $J$ to them. If it uses one, the third permits at most one further point. If $K=0$, the restriction of $U$ to $E\cup F$ uses only $F$. A nonzero such restriction killing the cubic would make $F$ cover that cubic, of cost at least five, by comparing the part of degree two in $F$. A zero restriction makes $x,y$ a cover of $U$, also impossible by the local tests.

Take $p,q$ in $E$ unused by $K,J$. Then $U$ omits them. The $pq$ equation in $UD=0$ gives $U D_{pq}=0$, so $D_{pq}=0$ by the local test for linear annihilators. The $pq$ entries of $U_E,V_E,W_E$ all vanish, hence so do the corresponding entries of the original links. This contradicts pair occurrence. If more than one fourfold class is present, apply this argument whenever any one has exterior rank three.

\subsection{Four coincident columns with the other six on a line}\label{p:four-separated}

Let $E$ consist of four equal projective columns and $Z$ of the remaining six. Assume $Z$ has rank two. Choose a new row basis $L,M,N$ such that $L$ is the sum on $E$ with no $Z$ part, and $M,N$ are supported on $Z$, with no common zero column there. After the inverse transpose on the links,

\eqn{LU+MV+NW=0.}

The three recombinations are independent. Let $h$ be the maximum multiplicity in the binary columns on $Z$. It is $\le 4$. If $h=4$, choose $M$ full on the four-point class $F$, and $N$ zero there, full on the remaining two points $x,y$. Scale $x,y$ so $N=x+y$. In the case of multiplicities $4+4+2$ on the original ten points we can take $M$ zero on $x,y$ and the sum on $F$. The other possibility with $h=4$ is $4+4+1+1$, with both singletons on the line through $F$ and the remaining six columns after deleting $F$ of rank three. The latter is covered by the separate rank-three proof on switching the repeated class. We discuss $h\le 3$ and the $4+4+2$ case below.

Write subscripts $E,Z$ for pure components and 11 for the component using one point from each side. Let $B=U_E$. The equations according to E-degree three and two give

\eqn{LB=0,\qquad V_E=LK,\qquad W_E=LJ,\qquad U_{11}=-MK-NJ}

for linears $K,J$ on $E$. Indeed choose two independent $Z$ columns and solve their degree-two equations for $V_E,W_E$. Then multiplication by $L$ on degree one is injective. The degree-one equation gives

\eqn{V_{11}=L A+NC,\qquad W_{11}=L A'-MC+n C',\qquad U_Z=-MA-NA'.}

Here C,C' are linear on $E$, A,A' linear on $Z$. For $h\le 3$ omit the term $n$ $C'$. For $h=4$ take $n=x-y$. To justify this, reduce the equation modulo the one-dimensional span of $L$ in the E-degree-one slot and apply the following elementary assertion to each remaining $E$ coordinate.

If $M$ $a+N$ $b=0$ for linears on six points with $h\le 3$, then $a=cN$, $b=-cM$. Indeed the 2-by-6 matrices $H=(M,N)$, $G=(a,b)$ have $H^{\top}G+G^{\top}H$ diagonal. Outside any column one can choose two disjoint bases, since among five indices no class has four members. If there are at least two classes of size at least two, take two crossed pairs. If a single class has at least two members, match two of it with two outsiders, and if all are distinct take any four. Express the omitted column separately in those bases. The two kernel vectors meet in only this index with both entries one, so the diagonal entry vanishes. Hence $G$ factors through $H$ by a skew operator, giving the assertion. For $h=4$, restricting to $F$ gives $a_F=0$. The cross equations give $a=cN$ and $b_F=-cM_F$. Then $N(b+cM)=0$ makes the remaining error a multiple of $n$. Finally insert the decompositions back into the degree-one equation to obtain $U_Z$. The same argument shows that if $MA+NA'$ belongs to the binary quadratic image in $M,N$, then A is in the span of $M,N$ and so is $A'$ when $h\le 3$.

The substitution of $M,N$ is injective on binary quadratics, since any fixed column can be paired with the remaining spanning columns and polarization applies. It is injective on binary cubics when $h\le 3$ by the same argument with any two columns held fixed. For $h=4$ the cubic images $M^{3}$, $M^{2}N$, $MN^{2}$ remain independent by successively comparing degrees in $F$ (and $N^{3}=0)$.

\subsubsection{A fact about binary substitution in six variables}

A homogeneous element $F$ of degree $d\le4$ in the binary substitution image on six labels cannot be killed by both $M,N$ unless it is zero. We give a direct argument valid on any finite set $T$ of at least $d+2$ labels with every column $v_i=(M_i,N_i)$ nonzero. Write $F_A$ for the coefficient on $A$. It suffices to have, for each $A\subseteq T$, a linear functional $\ell_A$ on the two-dimensional column space such that
\eqn{F_{A\cup\{i\}}=\ell_A(v_i)\qquad(i\in T\setminus A).}
The property holds for $M,N$ and is closed under linear combinations and products. Indeed in the coefficient of a product at $A\cup\{i\}$, split $A$ between the two factors and assign $i$ to one factor at a time. Every resulting term is linear in $v_i$.

Take a set $W$ of $d+2$ labels. Put $q_{ij}=F_{W\setminus\{i,j\}}$ for distinct $i,j\in W$. The equations $MF=NF=0$ at $W\setminus\{i\}$ give
\eqn{\sum_{j\ne i}v_jq_{ij}=0.}
Set $h_{ij}=\det(v_i,v_j)q_{ij}$ and $h_{ii}=0$. This skew matrix has zero row sums. For distinct $i,j,k$, the three numbers $q_{ij},q_{jk},q_{ki}$ are the values of the same functional at $v_k,v_i,v_j$, respectively. Applying it to the alternating dependence among the three columns gives $h_{ij}+h_{jk}+h_{ki}=0$. This identity holds with repeated indices by skew symmetry. Sum over $k\in W$ to obtain $|W|h_{ij}=0$.

Fix $i$. If $I=\{j\ne i:q_{ij}\ne0\}$ is nonempty, every $v_j$ for $j\in I$ is proportional to $v_i$. For $j,k\in I$ distinct, use the same functional on the triple $i,j,k$. Proportionality gives $v_jq_{ij}=v_kq_{ik}$. The row sum is therefore $|I|$ times one nonzero vector, also for a singleton, a contradiction in characteristic zero. All $q_{ij}$ vanish. Every $d$-set is obtained by removing two labels from some such $W$, proving the claim.

\subsubsection{Nonzero square on the fourfold class}

The (4,2) component of every threefold product of the recombinations vanishes because it is killed by $M,N$ and a full combination is injective on quadratics in $Z$. From $U^{3}$ this gives

\eqn{B^2 U_Z + B U_{11}^2=0 .}

The top coefficient of $B^{2}$ is nonzero, so $U_Z$ belongs to the binary quadratic image in $M,N$, and the linear assertion above puts A in their span. In particular $V_{11}$ also uses $Z$ only through $M,N$. From $U^{2}V$ at the same bidegree we get

\eqn{B^2 V_Z+2B U_{11} V_{11}+(2B U_Z+U_{11}^2)V_E=0.}

Consequently $V_Z$ also belongs to the binary image. Now every power $(uU+vV)^{3}$ has all $Z$ coefficients in that image. Its E-degree is at least two termwise by half-support for $L$, hence Z-degree at most four. It is killed by $M,N$, so it vanishes identically by the preceding fact. The two independent recombinations cannot span such a pencil.

\subsubsection{Vanishing restriction to the fourfold class}

The (3,3) component of $U^{3}$ is $U_{11}^{3}$. It is in the ideal of $M,N$ and is killed by both, so it vanishes by the middle-degree observation on $Z$. If $h\le 3$ this gives $K^{3}=K^{2}J=KJ^{2}=J^{3}=0$, hence $K,J$ together use at most two points by considering a generic combination. Choose two unused points $p,q$ of $E$. $U$ avoids both, so the pq coefficient of $UD=0$ shows that the linear $D_{pq}$ kills $U$. By the local test $D_{pq}=0$. All $P_i$ have zero coefficient at pq because their pure $E$ parts are combinations of B,LK,LJ. Thus $H$ has no triple through the pair $p,q$, a contradiction.

When $h=4$ we still have $K^{3}=K^{2}J=KJ^{2}=0$. If $K$ uses two points then $K^{2}J=0$ confines $J$ to those points. If $K$ uses a single point, $KJ^{2}=0$ leaves at most one further point for $J$. In either case the argument with $p,q$ applies. If $K=0$, the restriction of $U$ to $E\cup F$ is supported entirely on $F$. It kills the restriction of $D$ to those eight points, whose transversal number is at least five. Hence this restriction of $U$ is zero. Then $U$ has two-point cover $x,y$, again impossible.

\subsubsection{Nonzero restriction with zero square}

Since $LB=0$ on four points with $L$ the sum, the three opposite edge weights of $B$ are equal in pairs, say $a,b,c$, with $a+b+c=0$ and $a^{2}+b^{2}+c^{2}=0$. The three scalars are nonzero and pairwise distinct. If two agree, inserting the negative of their sum for the third forces all zero. The symmetric bilinear form (S,T) $\mapsto $ $[x_E]$ $B$ $S$ $T$ on the four linears has radical exactly the line of $L$. In fact its matrix is the adjacency matrix with complementary edges exchanged, and the three balanced sign vectors have eigenvalues 2a,2b,2c. In particular a linear $T$ not proportional to $L$ has $BT$ nonzero.

The (4,2) equation of $U^{3}$ gives $B$ $K^{2}=B$ $KJ=B$ $J^{2}=0$ using binary quadratic injectivity. Hence modulo the line of $L$ the span of $K,J$ has dimension at most one. A totally isotropic subspace of a nondegenerate three-dimensional bilinear space has dimension at most one since it is contained in its own orthogonal complement. Write

\eqn{MK+NJ=RT+SL}

with $R,S$ in the span of $M,N$ and $T$ a linear on $E$. We may take $T$ not proportional to $L$ when $R$ is nonzero. In bidegree (3,3), $U^{3}$ lies in the ideal of $M,N$ and is killed by both. Therefore

\eqn{(RT+SL)^3+6BT R U_Z=0. \qquad\text{(*)}}

Here the term $B$ $L$ vanishes. Multiplication by $L$ also gives $L(RT+SL)^3=0$.

First suppose $h\le 3$. The last equality and binary cubic injectivity force $R,S$ dependent, since otherwise the coefficient of $S^{3}$ gives $L^{4}=0$. If $R=0$, $S=0$ by the same equation. If $R$ is nonzero, absorb the multiple of $L$ into $T$ to arrange $S=0$. Then (*) implies $T^{3}$ is proportional to $BT$, allowing zero, because $R^{3}$ is nonzero. Multiplication by $T$ and $L$ gives $T^{4}=LT^{3}=0$, using $BT^{2}=0$. Hence $T$ uses at most three points, and if three, the missing fourth point in $L$ gives $LT^{3}$ nonzero. If it uses two, $BT^{2}$ is nonzero since the complementary edge of $B$ is present. Thus it uses exactly one, and (*) gives $R$ $U_Z=0$.

For $h=4$ we claim that $K=0$ is forced. Suppose $K$ is nonzero. The $M^{3}$ coefficient of $L(MK+NJ)^{3}$ gives $LK^{3}=0$, so $K$ cannot be a multiple of $L$. Write $J=jK+sL$. If $s\ne 0$, comparison of $M^{2}N$ and $MN^{2}$ successively gives $L^{2}K^{2}=L^{3}K=0$. Thus the first three elementary symmetric functions of the four coefficients of $K$ are zero. Over the algebraic closure they have the form $t(1,i,-1,-i)$ after permutation, with $i^{2}=-1$ and $t$ nonzero, because the monic polynomial with these roots has no intermediate terms. In $BK^{2}$ the opposite-pair sums of products of these coefficients are $t^{2}$ times $2i,0,-2i$ in some order. The weights $a,b,c$ being distinct makes $BK^{2}$ nonzero, a contradiction. Thus $s=0$, and $R=M+jN,T=K$ realize $S=0$ in (*). Since $R$ has at least four active points, $R^{3}$ is nonzero. As before $T$ uses exactly one point and $R$ $U_Z=0$.

In both settings, when $R$ is nonzero and $T$ uses one point, the support of $R$ has size at least three. If it is at least five, $U_Z=0$ by injectivity. If it is three, $U_Z$ is supported inside those three points by half-support. Then $U$ has at most seven active vertices. A nonzero quadratic killing $D$ has no linear annihilator, so every term of $D$ uses at least two active points of $U$. Indeed fix the isolate monomial in $UD=0$ and rule out scalar and linear coefficients. Consequently all but one active point cover $D$, costing at most six here, impossible. If the support size of $R$ is four, write $F$ for that support, choose a second row $S'$ nonzero at the two exterior points $p,q$, and write $U_Z=R$ $A_1+S'$ $A_2$. The form $U_Z$ is supported within $F$. The $p,q$ coefficient gives $S'_p$ $(A_2)_q+S'_q$ $(A_2)_p=0$. The singleton equations after projecting the F-linear space modulo the span of $R$ are

\eqn{[A_{2,F}]+((A_2)_p/S'_p)[S'_F]=0,\qquad [A_{2,F}]+((A_2)_q/S'_q)[S'_F]=0 .}

The ratios have sum zero. If they differ then $[S'_F]=0$, and otherwise both ratios vanish and $[A_{2,F}]=0$. In either case $U_Z$ on $F$ is a multiple of $R$. Since it is killed by $R$, injectivity of $R^{2}$ on linears in four variables gives $U_Z=0$. Whenever $U_Z=0$, $U$ is $B$ minus $R$ times a single-variable form. It is covered by three points of $E$ including that variable, contrary to the local test.

Thus $h=4$ requires $K=0$, proving the claim. For the $4+4+2$ configuration we can now exchange $E,F$ and the pairs (L,U),(M,V). The same proof forces the E-F crossing part of $V$ to vanish. Comparing the $L,M,N$ syzygy on one $E$ and two $F$ points gives $U_F=0$. Since $U$ restricted to $E\cup F$ equals $B$, taking the E-degree-two part of $UD$ on $E\cup F$ gives $B$ $D_F=0$, impossible since every four points contain a triple. This disposes of $4+4+2$.

\subsubsection{The final case of multiplicity at most three}

We have $U=B+G$, where $G=U_Z$ is nonzero, since $B$ alone has a three-point cover. Choose a triple $J\subset E$ with $D_J=[x_J]D\ne0$ by the four-set condition. Take $M$ full on $Z$, changing the binary basis and dual links if necessary. For any form $F$, put
\eqn{\rho(F)=[x_J](BF),}
where we extract exactly $J$ in the $E$ variables and retain the $Z$ variables. Only the part of $F$ of $E$-degree one contributes, so
\eqn{\rho(FF')=\rho(F)F'_Z+F_Z\rho(F').}
In particular $\rho(U)=0$. Applying $\rho$ to $LU+MV+NW=0$ gives $M\rho(V)+N\rho(W)=0$, since $BL=0$. By the six-label linear relation above, $\rho(W)=cM$ and $\rho(V)=-cN$.

Every cubic product of the recombined links is killed by $M$, by polarization. In $MU^2W=0$ take the $J$ coefficient. Since $B^2=0$ and $G^2W$ has $E$-degree at most two, we obtain $2MG\rho(W)=2cM^2G=0$. Multiplication by $M^2$ is injective on quadratics on six labels, so $c=0$.

It follows that $\rho(P_i)=0$ for all three original links, hence $\rho(P_iP_j)=0$. The pair equations give $\rho(L_{ij}D)=0$. As $M$ is a linear combination of the three original rows, $\rho(MD)=0$. But $UD=0$ gives $BD=-GD$, and therefore
\eqn{0=\rho(MD)=-MGD_J.}
This contradicts $D_J\ne0$ and injectivity of multiplication by $M$ on quadratics.

\clearpage
\section{Thirteen points. Repeated pairs and long lines}\label{app:rep}

\subsection{Binary linear relations among quadratics on eight points}\label{p:eight-syzygy}

Let $L$ and $M$ be linearly independent linear forms in the characteristic-zero commutative square-zero algebra on eight variables. Assume the eight coordinate columns are nonzero and no projective class has more than three points. Then

\eqn{LA+MB=0,\quad \deg A=\deg B=2 \quad\Longrightarrow\quad (A,B)=(-MN,LN)}

for a linear $N$. Changing the basis of $L$ and $M$, with the inverse transpose acting on the column $(A,B)^{\mathrm T}$, preserves the assertion. Thus we may scale to $L=\sum x_i$, $M=\sum t_i x_i$.

For an ordered pair $e$ of distinct indices write $\delta_e=t_{e_1}-t_{e_2}$ and call the pair good when this is nonzero. For disjoint ordered pairs set

\eqn{d(ij,kl)=B_{ik}-B_{il}-B_{jk}+B_{jl}.}

Taking three differences in the relation yields

\eqn{\delta_e d(f,g)+\delta_f d(e,g)+\delta_g d(e,f)=0}

for disjoint $e,f,g$.

\subsubsection{A repeated slope}

If $e,f$ are both bad, among the other four points there is a good pair, giving $d(e,f)=0$. If $e$ is bad and $f$ good, choose disjoint good pairs $g,h$ among those four points whenever no class occurs three times. The equations using $e$ and any two of $f,g,h$ say that $d(e,w)/\delta_w$ for $w=f,g,h$ sum to zero pairwise. If a class occupies three of the four, $f$ avoids it. Split $f$ through any unused point of that class. For each of the two new pairs the remaining four points can be matched into good pairs since no class occupies more than two points. Additivity in $f$ gives the same vanishing.

Suppose a class $E$ has size two or three. The preceding vanishing means $B_{ir}-B_{jr}$ is constant in $r$ outside $i,j$ whenever $i,j\in E$. The constants are of the form $n_i-n_j$ by telescoping at a common outside point. Subtract a solution $(-MN,LN)$ with these coefficients on $E$, making $B$ invariant under permutations of $E$. Injectivity of $L$ in degree two gives the same invariance for A. Replacing $M$ by a translate by $L$ and adjusting A, assume $M$ is zero on $E$ and full outside it. Put $t=\sum_{i\in E}x_i$ and $L=t+L_0$. Write

\eqn{A=a t^2+tR+P,\quad B=b t^2+tS+Q}

with coefficients off $E$. If $|E|=3$, the cubic coefficient gives $a=0$. If $|E|=2$, the next three coefficients give

\eqn{R=-bM-aL_0,\quad P=-M(S-bL_0)+aL_0^2,\quad M\big(Q-L_0(S-bL_0)\big)=-aL_0^3.}

In the last identity scale $M$ to the sum on the remaining six points. The slopes of $L_0$ there have maximum multiplicity three, since taking reciprocals preserves distinct nonzero values. They therefore admit a perfect matching of three good pairs, by ordering by class and matching across the midpoint. Taking a mixed difference across those three pairs gives zero on the left and a nonzero scalar times a on the right. Hence $a=0$ here as well. In either case $M$ is injective on exterior quadratics since at least five points remain, and $N=bt+S-bL_0$ gives the result.

\subsubsection{Eight distinct slopes}

Here is a direct two-coordinate proof. Choose any two labels $i,j$ and write
\eqn{D=t_i-t_j,\quad X=(M-t_j L)/D,\quad Y=(t_i L-M)/D.}
The two columns are $(1,0)$ and $(0,1)$ in this basis. With $P=A+t_iB$ and $S=A+t_jB$ we have $XP+YS=0$. Set
\eqn{z_i=P_{ij},\qquad z_j=-S_{ij},\qquad z_r=-S_{ir}-X_rP_{ij}\quad(r\ne i,j).}
For $Q=P-Yz$ and $R=S+Xz$ we have $XQ+YR=0$, $Q_{ij}=R_{ij}=0$ and $R_{ir}=0$. The coefficient on $ijr$ gives $Q_{jr}=0$. On the six remaining labels put $a_r=Q_{ir}$ and $b_r=R_{jr}$. Comparing coefficients on $iru$ and $jru$ gives $Q=-Xa$ and $R=-Yb$ on those labels. Thus $X^2a+Y^2b=0$ there. Both $X$ and $Y$ are full there and all their column pairs are independent.

For any two remaining labels $p,q$, split the other four into pairs $r,s$ and $u,v$. Write $[X,Y]_{rs}=X_rY_s-X_sY_r$. In the coefficient equations with one label from each pair and a third label $p$, take the two differences with weights $(X_s,-X_r)$ and $(X_v,-X_u)$. After division by two the result is
\eqn{b_p[X,Y]_{rs}[X,Y]_{uv}
=-Y_p\big([X,b]_{rs}[X,Y]_{uv}+[X,Y]_{rs}[X,b]_{uv}\big).}
The same identity holds with $q$ in place of $p$. Thus $b_p/Y_p=b_q/Y_q$, and interchanging $X,Y$ gives $a=eX$, $b=fY$ on all six labels. Now $eX^3+fY^3=0$. Two triples sharing two labels force $e=f=0$, since the entries on the shared labels are nonzero and the other columns are independent. Consequently $Q=R=0$ on the six labels and $B_{ru}=(z_r+z_u)/D$ there. For any prescribed four labels choose $i,j$ outside them. All mixed differences of $B$ therefore vanish.

For completeness, fixing $j,k$ shows $B_{ij}-B_{ik}$ is independent of $i$ outside $j,k$. These differences telescope by using a common outside point and have form $n_j-n_k$. Symmetry gives $B_{ij}=n_i+n_j+c$ for a constant $c$. Absorb $c/2$ in each coefficient, obtaining $B=LN$. Injectivity of $L$ in degree two gives $A=-MN$.

\subsection{Restrictions at a repeated projective column in the thirteen-point problem}\label{p:duplicate-columns}

Work over the algebraic closure of the finitely generated characteristic-zero coefficient field. Suppose $H$ is a square-zero cubic on thirteen points with transversal number at least ten, $U$ a missing triple, and all points active. Write $U=\{1,2,3\}$ and

\eqn{H=D+\sum_i x_iP_i+\sum_{\{i,j,k\}=U,\ j<k}x_jx_k L_i.}

The three rows $L_i$ have rank three by Section~\ref{p:general-position}. Suppose two of the ten exterior columns coincide projectively. Scale their variables $s,t$ so that the columns are equal. Let $Y$ be the other eight exterior points. On $Y$ put

\eqn{A_i=L_i|_Y,\quad G_i=P_i|_Y,\quad D_0=D|_Y,\quad K_i=(\partial_s P_i-\partial_t P_i)|_Y,\quad E=(\partial_sD-\partial_tD)|_Y .}

\par\noindent\textbf{Conclusion.}  For every repeated pair of columns, among the eight remaining columns at least four coincide projectively or at least six lie on one line. Suppose to the contrary that no point occurs more than three times and no line contains more than five columns, counted with multiplicity.

\subsubsection{The skew relation}

From $H^2=0$ use the equations after deleting $s,t$ and the difference of their singleton coefficient equations. They give

\eqn{A\cdot G=A\cdot K=0,\qquad A_i E+G_j K_k+G_k K_j=0,\qquad G_jG_k=-D_0 A_i,\qquad G_i E=-D_0 K_i,}

where $i,j,k$ are distinct. The cubic $D_0$ has transversal number at least five, so it has no linear annihilator. Indeed a nonzero annihilating linear form uses at most six points by injectivity, and at most four of those points cover the cubic by the half-support bound.

The vector $K$ cannot vanish. Otherwise $A_i E=0$ for every $i$, so a full linear combination annihilates $E$ on eight points and $E=0$. Then the two links at $s,t$ restricted off both are equal. Writing $H=R+x_s F+x_t J+x_s x_t N$, we have $RF=RJ=0$ and $FJ=-RN$, hence $F^2J=0$. Equality $F=J$ contradicts $F^3\ne0$ from the finite reduction.

For each point of $Y$ the other seven columns contain two disjoint bases. This follows from the matroid base packing criterion, or the following elementary proof. Among the seven columns take two disjoint independent subsets maximizing the sum of their sizes. There are two disjoint independent pairs, since no class has more than three points. If a full pair of bases does not exist, there is a basis and a disjoint independent pair. Indeed choose a basis, leaving four points not all parallel. Call the basis $B$, the pair $C$, and the remaining points $p,q$. Then $p$ and $q$ lie on the projective line of $C$. Every basis element $b$ off that line can extend $C$, so replacing $b$ in $B$ with $p$ or $q$ must always fail. Thus both $p$ and $q$ belong to the plane spanned by the other two members of $B$. If there is just one basis element off the line of $C$, that line contains six of the seven points. If all three are off it, $p$ lies in the intersection of the three coordinate planes of $B$, impossible. If exactly two are off it, then $p$ and $q$ are both parallel to the third basis element. Since each class has at most three members, neither member of $C$ is parallel to that basis element. Swap $p$ into $C$ in place of one member. That freed member, lying on the line of $C$ but not equal to the third basis element, can replace either off-line element of $B$, since each corresponding coordinate plane meets the line of $C$ only at the third basis element. The removed basis element then completes the new $C$, a contradiction.

View $A,K$ as three-by-eight scalar matrices. The relation $A\cdot K=0$ says $A^{\mathrm T}K+K^{\mathrm T}A$ is diagonal. It vanishes as a bilinear form on $\ker A$. Express a given column in each of the two disjoint bases outside it, obtaining two kernel vectors whose supports meet only there, each with entry one there. This kills the corresponding diagonal entry. Hence the matrix vanishes identically. It follows $\ker A\subseteq\ker K$ by injectivity of $A^{\mathrm T}$. Since A is surjective, $K$ factors through A by a skew-symmetric three-by-three matrix. Write $K=r\times A$.

The diagonal test survives a row-basis change by $T$ because $(TA)^{\mathrm T}(T^{-\mathrm T}K)=A^{\mathrm T}K$. The equations involving $G_jG_k$ and $G_iE$ below are taken in the original anchor basis. When the zero diagonal is established by another argument, the factorization follows from rank three alone. The contradiction below uses maximum multiplicity three and does not require the five-column line bound once the factorization is known.

\subsubsection{Three nonzero coordinates are impossible}

Write $Q=(E,G_1,G_2,G_3)^{\mathrm T}$. The linear equations in these four quadratics take the form

\eqn{\mathcal M Q=0,\qquad \mathcal M=\begin{pmatrix} 0&A_1&A_2&A_3\\A_1&0&K_3&K_2\\A_2&K_3&0&K_1\\A_3&K_2&K_1&0 \end{pmatrix}.}

Suppose each $r_i\ne0$. Diagonal congruence by $\operatorname{diag}(1,r_1^{-1},r_2^{-1},r_3^{-1})$ replaces $A_i$ by $A_i/r_i$ and normalizes all $r_i$ to one. Use the inverse diagonal change on $Q$. This preserves all projective multiplicities.

With cyclic indices on $1,2,3$ let $v_i=e_0-e_{i+1}+e_{i+2}$. Then $\mathcal M=\sum_i A_i(e_i v_i^{\mathrm T}+v_i e_i^{\mathrm T})$. For a primitive cube root $\omega$ put $\lambda=(\omega-\omega^2)/3$ and $u_i^\pm=e_i\pm\lambda v_i$. We have

\eqn{\mathcal M=\frac1{2\lambda}\sum_i A_i (u_i^+(u_i^+)^{\mathrm T}-u_i^-(u_i^-)^{\mathrm T}).}

The three plus vectors have relation with coefficients $(1,\omega,\omega^2)$, and the three minus vectors have the conjugate relation. Together they span all four dimensions since they generate the $e_i$ and the $v_i$. Thus their two planes are complementary and each triple is pairwise nonproportional in its plane. Congruence using bases of these planes separates the equation into two symmetric two-by-two blocks. In each block the three rank-one coefficient matrices are independent, because three distinct points of a nonsingular plane conic are independent. Hence its entries form a basis of the same three-dimensional row space.

For either block write the equation as

\eqn{\begin{pmatrix} L&M\\M&N\end{pmatrix}\binom{X}{Y}=0.}

A further two-dimensional congruence lets us assume that both pairs $(L,M)$ and $(M,N)$ have no zero column and retain all projective distinctions of the eight columns. Indeed in the projective plane of symmetric matrices each projection has center a rank-one point. The two centers can be prescribed as any two distinct points of the rank-one conic, by changing basis. Choose them avoiding the finitely many columns and lines through two distinct columns. The conic is not contained in any such finite union.

By the accompanying eight-point binary lemma applied to both equations,

\eqn{X=MT=NS,\qquad Y=-LT=-MS}

for linears $T,S$. The equalities $MT=NS$ and $LT=MS$ imply respectively that $S$ is proportional to $M$ and proportional to $L$. To see the elementary linear assertion, for any admissible pair normalize the first linear to the sum and the second to slopes $t_i$. In an equality $LJ=MK$ put $J_i-t_iK_i=h_i$. Then $h_i+h_j=(t_i-t_j)(K_j-K_i)$ for distinct indices. Alternatively, and more directly, apply the binary lemma to $L(x_a J)=M(x_a K)$ for each a. This gives $x_aK=L T_a$ for a linear $T_a$. Off a, $L$ acts injectively on linears, hence $T_a$ uses only a. Thus $K$ is proportional to $L$ off each a and so everywhere. The claim follows. Consequently $S=0$ and $X=Y=0$ for both blocks. This contradicts $G_jG_k=-D_0 A_i\ne0$.

\subsubsection{A zero coordinate is impossible as well}

Relabel the triple so $r_3=0$, and put $a=x_1$, $b=x_2$, $u=r_2$ and $v=-r_1$. At least one of $u$ and $v$ is nonzero. Use the earlier decomposition

\eqn{H=R+x_s F+x_t J+x_s x_t N}

where $x_s,x_t$ are the variables at the two equal columns. On the eleven-point restriction write

\eqn{R=D'+aP+bQ+abL,\qquad F-J=F_0+(u a+v b)L.}

Here $D',P,Q,L,F_0$ use the nine vertices off $s,t,1,2$. In fact $L=A_3$ has no $x_3$ coefficient since the original triple was independent. The second formula follows because the equal columns cancel every term using two points of the triple, and $K_1=uA_3,K_2=vA_3$. In the initial application the support has size at least three. For reuse of the skew argument we include smaller supports as well, assuming rank three and maximum multiplicity three once the diagonal vanishes.

The cubic $D'$ has $t(D')\ge10-4=6$ by lifting a cover with the four deleted points. In particular it has no nonzero linear annihilator by the half-support argument above. The equations $R^2=0$ and $R(F-J)=0$ give

\eqn{PD'=QD'=F_0D'=0,\qquad PQ=-LD'\ne0,}

\eqn{PF_0+u L D'=QF_0+v L D'=0,\qquad L(F_0+uQ+vP)=0.}

Set $B=F_0+uQ+vP$. Then $LB=D'B=0$. If $L$ has support at least five, injectivity on quadratics gives $B=0$. If it has support three or four, every term of $B$ uses at least two of those points by half-support. Thus $B$ is supported entirely there. A nonzero $B$ with that support would force $D'$ to vanish off the same set, since the component with precisely two points in the set of $BD'$ is $B$ times the exterior restriction of $D'$. This would cover $D'$ with at most four points. Hence again $B=0$. If the support has size one or two and $B$ is nonzero, half-support gives a cover of $B$ of size at most two. Comparing a single vertex of a minimum cover in the product with the nine-point cubic gives a nonzero linear annihilator on at least seven remaining points, contrary to the local tests in Section~\ref{p:tests}.

Substitution of $F_0=-uQ-vP$ gives

\eqn{vP^2=2u LD',\qquad uQ^2=2v LD'.}

At least one of $u,v$ is nonzero. If exactly one vanishes, the displayed relations give $LD'=0$, a contradiction. Hence $uv\ne0$. The symmetric matrix of products on the ordered pair $P,Q$, in units of the nonzero quartic $LD'$, is

\eqn{\begin{pmatrix}2u/v&-1\\-1&2v/u\end{pmatrix}.}

Its determinant is three. Thus $P$ and $Q$ are independent, and over the algebraic closure the associated binary quadratic has a nontrivial zero. We obtain a nonzero square-zero quadratic annihilating $D'$. Corollary~14 of \cite{H2} in last exponent one then gives $t(D')\le5$, a contradiction. This finishes the repeated-column restriction.

This proof leaves configurations having at least four coincident columns or at least six collinear columns after removal of every repeated pair.

\subsection{A line of weight eight}\label{p:eightline}

We now assume maximum multiplicity at most three. Let $Y$ be eight labels on the line and let $x,y$ be the two remaining labels. A nontrivial combination of the three rows vanishes on $Y$. It is nonzero by row independence, so interchange $x,y$ if necessary to give this row a nonzero $x$ coefficient. Complete it to a row basis, applying the inverse transpose to the links. The syzygy becomes
\eqn{(a x+b y)W+(L+\ell)U+(M+m)V=0,\qquad a\ne0,}
where $\ell,m$ use only $x,y$ and $L,M$ use only $Y$. This also covers $b=0$. The binary columns on $Y$ are nonzero, and their maximum multiplicity is at most three, since the omitted coordinate is zero there. The eight-label syzygy on $Y$ gives $U_0=-MT$, $V_0=LT$ for a linear $T$ on $Y$. Write
\eqn{Q=uU+vV=KT+xB+yC+\rho xy,\qquad K=vL-uM.}
First take $K$ full on $Y$. The cube $Q^3$ is killed by both $ax+by$ and $K+v\ell-um$. Extracting the coefficient of $x$ without $y$ in the first identity gives $K^3T^3=0$.

To treat every support size at once, use the lowering operator $\delta$ that deletes each variable $i$ with weight $1/K_i$. On a degree-$d$ monomial the diagonal part of $\delta K-K\delta$ is $8-2d$, and the terms that exchange two distinct labels cancel in pairs. Thus for $F=T^3$ we have
\eqn{0=\delta(K^3F)=K^3\delta F+(2+0-2)K^2 F.}
Multiplication by $K^3$ is injective on quadratics on eight labels. Hence $\delta F=0$. Put $z_i=T_i/K_i$. At any two distinct active labels $i,j$, comparison at the monomial $x_i x_j$ gives $\sum_k z_k=z_i+z_j$ after division by $6T_iT_j$. With at least three active labels, comparing pairs makes all active ratios equal to the same nonzero value. The identity would then force exactly two active labels. Consequently $T$ has support of size at most two.

The singleton layers of $Q^3$ are $3K^2T^2B$ and $3K^2T^2C$. Both are killed by $K$ since the constant layer vanishes. If $T^2\ne0$, it is a nonzero multiple of a single pair. Extract that pair and use injectivity of the cube of the remaining full row on linears on the other six labels. Thus both singleton layers vanish. The last layer $3\rho K^2T^2+6KTBC$ is divisible by $K$ and killed by $K$. It vanishes by injectivity of $K^2$ on cubics on eight labels.

Finally choose $Q_*$ in this pencil whose associated row $K_*$ is full. Such a choice avoids finitely many proper linear conditions. For arbitrary $Q$ choose $s\ne0$ such that $K+jsK_*$ is full for $j=1,2,3,4$. Each coordinate forbids at most one value of $s$ for each $j$. Applying the result to $Q_j=Q+jsQ_*$ gives
\eqn{Q^3=4Q_1^3-6Q_2^3+4Q_3^3-Q_4^3=0.}
The equality follows by expansion. This contradicts the exclusion of a two-dimensional cube-zero pencil.

\subsection{The pencil after removal of a repeated pair}\label{p:long-line}

In the notation of Section~\ref{p:duplicate-columns}, suppose exactly $m=6$ or $7$ points of the remaining eight lie on a line, and among those $m$ points the maximum multiplicity is at most $m-5$. We show this is impossible.

Let $S$ be the $m$ labels on the line. The three restricted rows have rank two, since their projective multiplicities are at most $m-5$. Reorder the anchors to write $A_3=u A_1+v A_2$ on $S$, with $A_1,A_2$ independent. Every nonzero linear combination of these two rows has at least five nonzero coefficients. The restricted cubic $D_0$ is nonzero since its transversal number is at least $5-(8-m)=m-3$.

Here is a direct proof that $A_1D_0,A_2D_0$ cannot both vanish. Choose a label $i$ with $(A_1)_i\ne0$ and subtract a multiple of $A_1$ from $A_2$ to obtain a nonzero row $Z$ missing $i$. In $ZD_0=0$ the coefficient at $i$ gives $Z\,\partial_i D_0=0$. Multiplication by $Z$ is injective on quadratics since the support has size at least five. Hence $D_0$ misses $i$. Taking the $i$ coefficient of $A_1D_0=0$ now gives $D_0=0$, a contradiction.

To recover the skew map, first restrict the off-diagonal equations $A^{\mathrm T}K+K^{\mathrm T}A=0$ away from the diagonal to $S$. Put $P=K_1+uK_3$, $Q=K_2+vK_3$. The resulting binary equations say that
\eqn{A_1^{\mathrm T}P+P^{\mathrm T}A_1+A_2^{\mathrm T}Q+Q^{\mathrm T}A_2}
is diagonal. On any five labels with $A_1$ nonzero, its rank is at most four, so some diagonal entry is zero. At such a label $i$, put $t=Q_i/(A_1)_i$. Replace $P,Q$ by $P'=P+tA_2,Q'=Q-tA_1$. Both vanish at $i$, and the equations involving $i$ give $P'=-(A_2)_i Q'/(A_1)_i$. The remaining equations give $(A_2-((A_2)_i/(A_1)_i)A_1)Q'=0$ in the square-zero algebra. The linear factor has at least five active labels, so $Q'=P'=0$.

Return to the eight labels before restriction. By Section~\ref{p:eightline} some label $x$ outside $S$ satisfies $\delta=(A_3)_x-u(A_1)_x-v(A_2)_x\ne0$. Substituting $P=-tA_2,Q=tA_1$ in each off-diagonal equation with $x$ gives, on $S$,
\eqn{\delta K_3=-(t(A_2)_x+(K_1)_x+u(K_3)_x)A_1
 +(t(A_1)_x-(K_2)_x-v(K_3)_x)A_2.}
Thus all the $K_i$ are in the same binary span. Moreover $\sum_i A_iK_i=A_1P+A_2Q=0$ holds as an ordinary polynomial identity in the two generators.

Not all $K_i$ vanish on $S$. Otherwise $A_i E=0$ for every $i$ gives $E=0$ there as well. Then the nonzero difference of the two restricted links $F-J$ of Section~\ref{p:duplicate-columns} is covered by the at most two points $Y\setminus S$. But $(F-J)R=0$ and $t(R)\ge8$, whereas \cite[Lemma 12]{H2} gives $t(F-J,R)\le2+3+1=6$ for this quadratic with a cubic partner.

Consider the symmetric four-by-four matrix $\mathcal M$ from Section~\ref{p:duplicate-columns}, now a pencil in two independent linear forms. Any square subpencil with nonzero determinant polynomial is injective on vectors of quadratics in the sense that its kernel in that degree is zero. Indeed take one invertible coefficient matrix by changing the basis of the two linears, then reduce by constant invertible row and column operations to upper triangular form with nonzero linear diagonal entries. Every diagonal entry is injective on quadratics since its support size is at least five. This argument applies to the full matrix whenever its determinant polynomial is nonzero. It would force $G_i=0$ for all $i$, contrary to the observation on $D_0A_i$.

Suppose the determinant is identically zero. Set $d_i=A_i K_i$ in the ordinary polynomial ring of the two linear generators. The $d_i$ sum to zero by skew symmetry. The determinant is $4(d_1-\omega d_2)(d_1-\omega^2 d_2)$ for a primitive cube root $\omega$. Thus either all $d_i$ vanish or they are three nonzero multiples of one quadratic with pairwise distinct multipliers.

If all vanish, some $A_i$ vanishes, since otherwise all $K_i$ vanish. Say $A_3=0$. Then $A_1,A_2$ are independent, $K_1=K_2=0$, and $K_3\ne0$. The first three rows and columns form a regular pencil, of determinant $2A_1A_2K_3$, and the fourth column vanishes. Hence $E=G_1=G_2=0$. It follows $D_0A_i=0$ for every $i$, a contradiction.

In the remaining case at least two of the three linears $A_i$ are proportional, since a nonzero ordinary quadratic has at most two distinct linear factors up to scalars. Write $A_1=X,A_2=cX,A_3=Y$ with $c\ne0$ and $X,Y$ independent. Then necessarily $K_1=pY,K_2=qY,K_3=rX$ with $p,cq,r$ nonzero, pairwise distinct and summing to zero. The equations of the pencil read

\eqn{X(G_1+cG_2)+YG_3=0,\quad X(E+rG_2)+qYG_3=0,}

\eqn{X(cE+rG_1)+pYG_3=0,\quad Y(E+qG_1+pG_2)=0.}

Eliminate $YG_3$ between the first two equations, and use the fourth equation. Cancel $X$ and $Y$ on quadratics, since each row is supported on at least five labels. This gives
\eqn{E=qG_1+(cq-r)G_2=-qG_1-pG_2.}
Since $p+cq+r=0$, we have $2qG_1=2rG_2$, whence $qG_1=rG_2$ and $E=cqG_2$. Since $G_1G_3=-cD_0X$ and $G_2G_3=-D_0X$, comparison forces $D_0X=0$ because $r\ne cq$. Likewise $G_1 E=-pD_0Y$ and $G_1 G_2=-D_0Y$ force $D_0Y=0$ since $p\ne cq$. This is the final contradiction.

\subsection{Exhaustion of the remaining incidences}\label{p:cases}

Call a line rich if its full set of exterior labels has size at least six. Every rich line has weight six or seven. Deleting any repeated pair leaves a rich line missing both deleted labels. Indeed, a line containing six of the remaining labels and one of the deleted pair would contain both and have weight at least eight.

Start with a repeated pair and a rich line $A$ obtained after its deletion. Section~\ref{p:long-line} guarantees a repeated direction on $A$. Delete two labels there to obtain a different rich line $B$. As there are only ten labels, $A\cap B$ contains at least two labels. They represent one direction, since distinct lines meet in at most one projective point. Delete two copies at this intersection to obtain a third rich line $C$ missing the direction. No label belongs to all three lines.

Each pairwise intersection has size at most three. Inclusion and exclusion give
\eqn{|A\cap B|+|A\cap C|+|B\cap C|
=|A|+|B|+|C|-|A\cup B\cup C|\ge8.}
The sizes are therefore $3,3,3$ or $3,3,2$, up to order. The three intersection directions are independent. In the first case the remaining singleton lies on one joining line or on none, giving C016 or C014. In the second case equality holds in the count, so all three lines have weight six and cover the ten labels. The line through the triples is full already. Each other line needs one extra label. Neither can be another copy of an intersection direction, since the lines include every label on them. These are exactly the two singletons of C056. This argument does not rely on completeness of the auxiliary catalogue.

\section{Thirteen points. The three remaining types}\label{app:final}

\subsection{Three classes of size three plus one singleton}\label{p:three-triples}

This argument applies to C014 and C016 in the incidence classification. It uses only rank three and multiplicity pattern $3+3+3+1$ with the three heavy directions independent. They are independent because otherwise nine columns would be collinear, excluded by Section~\ref{p:nine-heavy}. We work over an algebraic closure in characteristic zero. The notation for $D$, $P_i$, $L_i$ and the local tests is that of Section~\ref{p:tests}.

\subsubsection{The row constraints and one use of the skew argument}

Write $E,F,G$ for the triples and $d$ for the singleton variable. After scaling and row change, the three rows are $L+\alpha d,M+\beta d,N+\gamma d$, where $L,M,N$ are the sums on $E,F,G$. Since the singleton is not proportional to one of the three directions, we can arrange $\beta \gamma \ne 0$. The new quadratic links $U,V,W$ satisfy

\eqn{(L+\alpha d)U+(M+\beta d)V+(N+\gamma d)W=0.}

Each original cube $B=P_i^{3}$ is nonzero, is killed by all three rows and satisfies

\eqn{(x_e\partial_e Q)B=0}

for every vertex $e$ and any recombination $Q$ of the $P_j$. Indeed the operator $\Delta_e=x_e\partial_e$ retains precisely the monomials containing $e$. It is a derivation since the two factors in a nonzero product have disjoint supports. For $j=i$ apply it to $P_i^4=0$. For $j\ne i$, apply it to $P_i^2P_j=0$ and multiply by $P_i$ to obtain
\eqn{0=2(\Delta_e P_i)P_i^2P_j+P_i^3\Delta_e P_j=P_i^3\Delta_e P_j.}
Linearity gives the claim.

On a three-point block the map from linear to quadratic forms multiplying by the block sum is invertible (the complementary matrix has off-diagonal ones and determinant two). Write $U_E=Lk$, $V_F=Mj$, $W_G=Nt$. The pure cubic equations imply that $k,j,t$ have coefficient sum zero. We claim $j$ and $t$ each have three mutually distinct entries.

Choose two labels $s,t'$ of $F$ and let $f$ be the third. Use the $A,K$ matrices on the remaining eight labels from Section~\ref{p:duplicate-columns}. In the transformed basis the column at $f$ is the second unit vector. Thus $A_f^{\mathrm T}K_f=V_{sf}-V_{t'f}=j_s-j_{t'}$, invariant under inverse-transpose changes of links. Suppose this value vanishes. We give the elimination since the bound of five per line on eight labels need not hold here.

The pairing $A_p^{\mathrm T}K_q+A_q^{\mathrm T}K_p$ vanishes off the diagonal. Subtract a skew multiple of $A$ from $K$ to make $K_f=0$. This is possible since $A_f^{\mathrm T}K_f=0$ and $A_f$ is a coordinate vector. The off-diagonal equations now put all $K_q$ in the coordinate plane perpendicular to $A_f$. Project $A$ to its two other coordinates. The seven columns other than $f$ have nonzero projections by the multiplicity bound. Their diagonal pairing matrix has rank at most four. Hence some projected column $p$ has zero diagonal. Subtract a skew multiple in the two remaining coordinates to make $K_p=0$ as well.

The modified columns of $K$ are now multiples $b_q w$ of a fixed nonzero vector $w$ perpendicular to $A_f,A_p$. The row $a_q=w^{\mathrm T}A_q$ has at least three nonzero entries on the eight labels. Indeed, on all ten labels at most seven entries are zero by Section~\ref{p:eightline}, and the two removed labels are both zeros. For distinct $q,r$ we have $a_q b_r+a_r b_q=0$. On three active labels each ratio $b_q/a_q$ is the negative of both others, so all three are zero. Comparing any further label with one of them forces its coefficient to vanish. Undoing the subtractions gives a globally skew factorization. The same proof applies to $G$ and its parameter $t$.

For clarity, the contradiction from this globally skew factorization does not require the bound of five points on any line in the present application. The earlier steps of Section~\ref{p:duplicate-columns} give $K$ nonzero and all three products $D_0$ $A_i$ nonzero using the rank of A and $t(D_0)\ge 5$. If the skew vector has all coordinates nonzero, the two-block argument there uses only rank three, no zero columns, and maximum multiplicity three on the eight points, all valid here. If the skew vector has a zero coordinate, the same equations there give a nonzero linear $A_i$ and a quadratic $B'$ killed by $A_i$ and by a nine-point restriction of the cubic. On any nine points the cubic has transversal number at least six and every seven-point restriction has no linear annihilator by the local test in Section~\ref{p:tests}. A quadratic with a linear annihilator on one or two points has a cover of size at most two, incompatible with this by comparing single cover coefficients. If its annihilator uses three or four points it is confined to those points and cannot kill a cubic of transversal number at least six. Five or more are excluded by injectivity. Thus $B'=0$ and the rest of the zero-coordinate argument in Section~\ref{p:duplicate-columns} applies without change. This contradiction proves that $j_s\ne j_{t'}$. Exchanging $F,G$ proves distinctness for $t$ as well.

\subsubsection{Expansion on deleting the singleton}

Only in the expansion in this subsubsection, $U,V,W$ denote their restrictions off $d$ unless a subscript explicitly uses $d$. There are linears $a,b,c$ on $E\cup F\cup G$ such that

\eqn{U=Lk-Ma-Nb,\qquad V=Mj+La+Nc,\qquad W=Nt+Lb-Mc.}

In detail, first write $V_E=La_E$, $W_E=Lb_E$, $U_F=-Ma_F$, $W_F=-Mc_F$, $U_G=-Nb_G$ and $V_G=Nc_G$ by the three-point isomorphism. For each pair of blocks, the two bidegrees with that pair and no third block determine the crossing term of each link indexed by one of those two blocks. For example $L$ $U_{EF}+M$ $V_E=0$ yields $U_{EF}=-M$ $a_E$ because multiplication by $L$ on degree one of $E$ is injective. The three undetermined crossing terms satisfy $L$ $U_{FG}+M$ $V_{EG}+N$ $W_{EF}=0$. Projecting the $E,F,G$ linear spaces modulo the lines $L,M,N$ two at a time shows each term is in the sum of the two spaces with at least one block sum. In bases beginning with $L,M,N$, comparing the coefficients with one nonsum factor pairs the corresponding entries with opposite signs. The coefficient of $LMN$ is the sum of the three remaining scalar entries and is zero. They are therefore pairwise differences of three scalars. This gives precisely $U_{FG}=-M$ $a_G-N$ $b_F$, $V_{EG}=L$ $a_G+N$ $c_E$, $W_{EF}=L$ $b_F-M$ $c_E$.

Write an original cube as $B=B_0+dB_1$. The three sum rows kill $B_0$. The minimum degree on each triple is two, so $B_0$ has multidegree (2,2,2). It is nonzero since otherwise the degree-five $B_1$ is killed by the same sums and must vanish. The equations for $B_1$ are

\eqn{L B_1=-\alpha  B_0,\qquad M B_1=-\beta  B_0,\qquad N B_1=-\gamma  B_0.}

A component of $B_1$ cannot have degree zero in any block by injectivity and the given degrees of the right sides. Some block must have degree one. Its multiplication by that block sum is injective and forces the other degrees to be two. Thus only permutations of (1,2,2) occur.

\subsection{Two triples, one pair, two singletons on the two specified lines (C056)}\label{p:c056}

This proof uses the rank-three reduction of Section~\ref{p:general-position}, the seven-point test in Section~\ref{p:tests}, and the globally skew contradiction recorded at the start of Section~\ref{p:three-triples}. Work over a characteristic-zero field, extending to its algebraic closure when needed.

\subsubsection{Coordinates and linear syzygies}

Let $E,F$ be the triples, $g,h$ the variables of the doubled point, and $d,e$ the two singleton variables. The three repeated directions are independent since the incidence pattern has no line containing them all. The singleton $d$ is on the line between $E$ and the doubled direction, and $e$ is on the line between $F$ and that direction. Use the three repeated directions as coordinate axes, and scale the coordinates so that the two nonzero entries of $d$ agree and the two nonzero entries of $e$ agree. This is possible simultaneously since the two ratios to the third coordinate determine the first and second axis scalings separately. After scaling the individual columns, the three rows are

\eqn{X=L+d,\qquad Y=M+e,\qquad Z=d+e+g+h,}

where $L,M$ are the sums on $E,F$ respectively. The recombinations $U,V,W$ of the original independent quadratic links satisfy $XU+YV+ZW=0$.

Every such syzygy has the form

\eqn{U=B_X+Y A+Z B,\qquad V=B_Y-X A+Z C,\qquad W=B_Z-X B-Y C, \qquad\text{(1)}}

where $A,B,C$ are linears and each $B$ with a subscript is a quadratic on the four variables of that subscript, killed by the subscript. On a four-set carrying a sum, the quadratic kernel has dimension two. For $X$ it is precisely the forms $(L-d)k$ where $k$ is linear on $E$ and has coefficient sum zero. Indeed $L^{2}k=0$ and the map is injective by looking at the $d$ coefficient. For $Y$ the analogous parametrization uses $(M-e)j$ with $j$ of sum zero on $F$.

Here is an exact dimension check for (1). In the ten-variable square-zero algebra the source of the syzygy map has dimension 135, the target dimension 120. Its cokernel has dimension equal to degree three of the quotient by $X,Y,Z$. Eliminate $d,e,h$ using $d=-L$, $e=-M$, $h=L+M-g$. The remaining variables $E,F,g$ are square-zero, with the additional equations

\eqn{L^2=M^2=0,\qquad J=LM-g(L+M)=0.}

Before imposing $J$, each triple contributes the Hilbert series $1+3t+2t^{2}$ because the original top monomial is killed by the extra square relation. Thus the degree-three dimension is the coefficient of $t^{3}$ in $(1+3t+2t^{2})^{2}(1+t)$, namely 25. For $a,b$ supported on $E,F$, the equation $(a+b+cg)J=0$ first gives $(La)M=0$ and $L(Mb)=0$ in distinct bidegrees. Since multiplication by $L$ on the original three linears is invertible, its kernel after quotienting by $L^{2}$ is spanned by $L$. Hence $a=uL,b=vM$. The $g$ coefficient gives $c=u+v$. This is a two-dimensional kernel on seven linears, so imposing $J$ removes five dimensions, leaving 20. The desired syzygy dimension is $135-120+20=35$.

The family (1) has 36 input dimensions and is in the kernel. If all outputs vanish, restricting $U$ to $E$ and $V$ to $F$ gives $B_X=B_Y=0$. From $YA+ZB=0$ we obtain $A_E=B_E=0$ by the independence of $Y,Z$. On the remaining seven points the binary columns have multiplicities 3,3,1. The linear syzygy argument in Section~\ref{p:four-separated} works unchanged, as after any single deletion two disjoint bases can be chosen. It gives $A=tZ$ and $B=-tY$. Hence $Z(C-tX)=0$ and $C=tX$ by linear injectivity on four variables. Finally $B_Z=0$. Conversely every such $t$ gives zero. The family therefore spans exactly 35 dimensions as asserted.

\subsubsection{The internal parameters have distinct coefficients}

Use the preceding elimination in Section~\ref{p:three-triples} on two copies $s,t$ of $E$ with third copy $f$. The diagonal scalar is $U_{sf}-U_{tf}=k_s-k_t$. Only the multiplicity-three bound, the seven-label line bound on the ten columns and the globally skew contradiction were used. They apply unchanged, so the three entries of $k$ are distinct. The same reasoning applies to $F$ and $j$.

\subsubsection{The common kernel of the rows}

Fix any original cube $R=P_i^{3}$. It is nonzero, killed by $X,Y,Z$, and killed by each row operator applied to each recombination, in the sense

\eqn{(x_v\partial_v Q)R=0\quad(Q=U,V,W).}

This was proved at the start of Section~\ref{p:three-triples} by differentiating the scalar product identities of Section~\ref{p:foundation}. Write

\eqn{R=R_0+(g+h)R_++(g-h)R_-+ghT.}

The four coefficient forms are killed individually by $X,Y$. From $ZR=0$ we obtain

\eqn{R_+=-(d+e)T/2,\quad R_0=de T,\quad (d+e)R_-=0.}

The remaining equation $(d+e)R_0=0$ then holds because $d^{2}=e^{2}=0$. By half-support, $T$ lies in the tensor product of the two middle quadratic kernels for $X,Y$. The form $R_-$ has bidegrees (3,2) and (2,3) on their two four-point supports. The (3,2) component is killed by $d$ separately since in bidegree (4,2) there is no contribution from $e$. In X-degree three the joint kernel of $X,d$ is $d$ times the middle kernel of $X$. Indeed its elements are $d$ times quadratics on $E$ killed by $L$. The latter are precisely Lk' with $k'$ of sum zero, by the three-point multiplication isomorphism. Multiplication by $d$ on the middle kernel of $X$ is injective by the same argument. Exchanging the two blocks shows $R_-=d S_1+e S_2$ with both $S_i$ in the tensor product of middle kernels. The (3,3) equation gives $de(S_1+S_2)=0$ and hence $S_2=-S_1$. Thus

\eqn{R=rT+sS,\qquad r=de-(d+e)(g+h)/2+gh,\quad s=(d-e)(g-h), \qquad\text{(2)}}

where $T,S$ are in that tensor product. In particular every term of $R$ uses at most two points of $E$ and at most two of $F$.

\subsubsection{Eliminating the linear parameters from the row constraints}

For $v$ in $E$, apply the row operation to $V,W$ in (1). Terms multiplied by $X,Y,Z$ kill $R$, and $B_Y,B_Z$ do not contain $v$. The results are $x_v A R=x_v B R=0$. For $v$ in $F$ we likewise have $x_v A R=x_v C R=0$. Every term of $AR$ would have to use all of $E$ and $F$, which is impossible because it can add at most one variable to a term of $R$ having at most two from each. Thus $AR=0$. For each of $g,h$ the rows of $U,V$ give annihilation of $BR$ and $CR$ by that variable. The $d$ row of $V$ gives $d(C-A)R=0$, and the $e$ row of $U$ gives $e(A+B)R=0$. Consequently $CR$ would have to contain all three $F$ variables as well as $g,h,d$. It is killed by $X$ and $d$, hence by $L$. Half-support forces two further $E$ variables, for a total of at least eight, whereas $CR$ has degree seven. Thus $CR=0$. Exchanging $E,F$ and $d,e$ gives $BR=0$ as well.

\subsubsection{The primitive factors}

For $v$ in $E$, the row operation on $U$ now gives

\eqn{(x_v\partial_v B_X)R=0 .}

Indeed $Y,Z$ have no $v$ coefficient, so their multiples in the differentiated product die. For any sum-zero linear $t$ on $E$, put $K(t)=(L-d)t$. The top coefficient on $E\cup \{d\}$ of

\eqn{(x_v\partial_v B_X)K(t)}

is precisely the dot product of the coefficient vectors of $k,t$. To see this, the opposite-edge coefficients of $K(t)$ agree, with value $-t_i$ on di and the opposite edge. Each of the three edges incident to $v$ contributes one of the three products $k_i$ $t_i$. The same description holds for $B_X=K(k)$. Hence the contraction on each $E$ factor in $T,S$ by the functional $k\cdot t$ vanishes separately. Indeed after the top coefficient is taken, terms involving $d$ in $r$ or $s$ drop out, leaving $r|_{d=0}=gh-e(g+h)/2$ and $s|_{d=0}=-e(g-h)$. Comparing gh first kills the contracted $T$. Multiplication by $e$ on the middle kernel for $Y$ is injective, so the remaining $g$ coefficient kills the contracted $S$. Since $k$ has three different entries, the functional $k\cdot t$ is nonzero on the sum-zero plane. Its kernel there is one-dimensional, generated by a fixed $t$ with all entries nonzero. If $t_i$ were zero, the other two entries would be nonzero and opposite, contradicting distinctness of those two entries of $k$.

The identical argument on $F$ gives a fixed sum-zero full linear $u$ there. For each original cube we now have

\eqn{R=K(t)(M-e)u\,Q,\qquad Q=\lambda r+\mu s,}

where $\lambda ,\mu $ are scalars depending on the cube and not both zero. The $t,u$ are independent of the choice of the original cube.

If a linear form $A$ kills $R$ then $A_E$ is proportional to $L$. Indeed put $\Phi =(M-e)u$ $Q$, and take the E-degree-two component in $AR=0$. It is

\eqn{(Lt) A_{\mathrm{off}\ E}\Phi - (A_E t)d\Phi=0 .}

The form $d\Phi $ is nonzero. If $\lambda \ne 0$ take its gh coefficient, and if $\lambda =0$ take its $g$ coefficient, using $e(M-e)u\ne 0$. Thus $A_E$ $t$ is proportional to Lt. Multiplication by $t$ on $E$ linears is injective since $t$ is full on three points. This proves the proportionality. The same conclusion on $F$ gives $A_F$ proportional to $M$. The argument applies to $B$ and $C$ as well, including any cases in which the individual $R$ has extra linear annihilators.

\subsubsection{Final contradiction}

Project the component of E-degree two and F-degree two modulo the lines spanned by $L^{2}$ and $M^{2}$ in those two slots. Each original cube has nonzero projection because it gives the tensor of $Lt$, $Mu$ and $Q$ in the indicated slots. Both $Lt$ and $Mu$ are nonzero primitive quadratics, whereas $L^{2}$ and $M^{2}$ are not primitive. In the recombination $xU+yV+zW$, only $xB_X$ involves $E$ variables through any linear other than $L$, by (1) and the preceding paragraph. Likewise only $yB_Y$ involves $F$ variables through any linear other than $M$. Therefore the projected component of $(xU+yV+zW)^{3}$ is divisible by $xy$. Choose a linear functional nonzero on all three original projected cubes and apply it. It yields a nonzero homogeneous cubic divisible by $xy$. On the other hand it is a sum of three nonzero multiples of cubes of independent linear forms in $x,y,z$ because all mixed products of the original links vanish. Such a diagonal cubic is nonsingular in characteristic zero. A homogeneous cubic divisible by $xy$ is singular at (0,0,1), a contradiction.

\subsection{Short primitive-block proof for C014 and C016}\label{p:three-triples-short}

Restore the full links $U,V,W$, including their terms at $d$. Return to Section~\ref{p:three-triples}. Keep its coordinates, its proof that the three coefficients of $j$ and those of $t$ are each mutually distinct, and its first calculation of the linear syzygy after deleting $d$. Write $X=L+\alpha d,Y=M+\beta d,Z=N+\gamma d$ with $\beta \gamma \ne 0$. The following notation uses $R$ for an original cube $P_i^{3}$.

For the supplementary rational checks one may take $\beta=\gamma=1$ and $\alpha\in\{0,1\}$. Divide each row with nonzero singleton coefficient by that coefficient and rescale its three block variables to restore unit coefficients. Apply the inverse transpose to the paired links. This normalizes the row configuration only. It does not make any rationality assumption on the unknown cubic.

The full syzygy may be written

\eqn{U=(L-\alpha d)k + Y A+Z B,\quad V=(M-\beta d)j - X A+Z C,\quad W=(N-\gamma d)t - X B-Y C.}

In fact, the syzygy on deleting $d$ in Section~\ref{p:three-triples} gives this representation off $d$ with $A=-a$, $B=-b$, $C=c$. Each displayed primitive term is killed by its corresponding row since $k,j,t$ have coefficient sums zero. The remaining error consists of $d$ times three linears a',b',c' on the triples with $La'+Mb'+Nc'=0$. The pure block components vanish by the three-point linear isomorphism, so $a'_E=b'_F=c'_G=0$. The mixed $EF$ equation $La'_F=-Mb'_E$ says $a'_F$ and $b'_E$ are opposite scalar multiples of $M,L$. The other two pairs give the same conclusion with their respective variables. These three scalars can thus be absorbed in the $d$ coefficients of $A,B,C$.

Write $R=R_0+dR_1$. As proved in Section~\ref{p:three-triples}, $R_0$ is a nonzero tensor in the three primitive quadratic kernels, and $R_1$ uses only permutations of degrees (1,2,2). In particular each triple contributes at most two points to every term. The row operations at all $E$ vertices applied to $V,W$ give $x_v$ $AR=x_v$ $BR=0$. Using $F$ vertices on $U,W$ gives $x_v$ $AR=x_v$ $CR=0$, and using $G$ vertices on $U,V$ gives $x_v$ $BR=x_v$ $CR=0$. Hence AR,BR,CR vanish. Each would otherwise have to contain two entire triples although only one variable was added to a term of $R$.

Normalize the single variable $\beta d$ as the fourth $Y$ variable. For a sum-zero linear $u$ on $F$ write $K_F(u)=(M-\beta d)u$. The factor on the four $Y$ variables is primitive. Every $R$ can be written as a sum of

\eqn{(L-\alpha d)w\;(M-\beta d)u\;(N-\gamma d)v,}

where $w,u,v$ are sum-zero linears on their respective triples. Indeed, off $d$ the three primitive kernels are generated by Lw,Mu,Nv, and each displayed product is killed by all three rows. Two such solutions with the same restriction differ by $d$ times a form of degree five killed by all three disjoint block sums, hence have zero difference.

At a vertex of $F$ the row operation on $V$ gives just the derivative row of $(M-\beta d)j$ times $R$ equal to zero. The computation of the top coefficient on $F$ together with $\beta d$ in Section~\ref{p:c056} gives the dot product $j\cdot u$. All terms using $d$ in the other two factors disappear upon this extraction. Since restriction off $d$ on those factors is injective, the tensor has its $F$ factor in the kernel of that dot product on the sum-zero plane. Thus $u$ is fixed up to scalar, independent of the original cube, and is full because the three coefficients of $j$ are distinct. The same argument for $G$ fixes a full $v$. We therefore have

\eqn{R=(L-\alpha d)w\;(M-\beta d)u\;(N-\gamma d)v}

for some nonzero $w$ possibly depending on $R$.

As in Section~\ref{p:c056}, comparing degree two in $F$ in $AR=0$ forces $A_F$ $u$ proportional to Mu, since $d(L-\alpha d)w(N-\gamma d)v$ is nonzero. Thus $A_F$ is proportional to $M$ by injectivity of the full $u$ on $F$. All three linears $A,B,C$ restrict to multiples of $M$ on $F$, and to multiples of $N$ on $G$. Project the component off $d$ with degrees (2,2,2) modulo the lines of $M^{2}$ and $N^{2}$ in $F$ and $G$. The original three cubes have nonzero images, since each Mu,Nv is primitive and nonzero. The projection of $(xU+yV+zW)^{3}$ is divisible by yz, because the only use of $F$ variables other than through $M$ is in $y(M-\beta d)j$, and the only corresponding $G$ term is $z(N-\gamma d)t$. A functional nonzero on the three projected cubes produces a cubic singular at (1,0,0) while the original diagonal-cube expression is nonsingular. This completes the thirteen-point exclusion.

\subsection{A uniform argument by weighted transpositions}\label{p:uniform-switch}

The Lean proofs of \textrm{Triad.switch} and
\textrm{CornerFrame.primitive\_exclusion} give a common alternative
to the three exclusions above. We use the incidence description in
Section~\ref{p:cases}, the row identities and the distinctness argument
at the start of Section~\ref{p:three-triples}. The expansions of the
quadratic syzygies are unnecessary for this proof.

\subsubsection{Coordinates and weights}

Partition the ten labels into two triples $E,F$ and a four-set $T$.
There are $d,e\in T$, possibly equal, and rows $X,Y,Z$ such that
\[
 \supp X=E\cup\{d\},\qquad \supp Y=F\cup\{e\},\qquad
 (T\setminus\{d\})\cup(T\setminus\{e\})\subseteq\supp Z\subseteq T.
\]
Write $U,V,W$ for the quadratic links obtained by the inverse transpose
of this row change, so that $XU+YV+ZW=0$. In C056 these are the
coordinates of Section~\ref{p:c056}, with $T=\{g,h,d,e\}$.
For C014 and C016 put subscripts $0$ on the labels and links of
Section~\ref{p:three-triples}. Use the cyclic order
\[
\begin{aligned}
 E&=F_0,\quad F=G_0,\quad T=E_0\cup\{d_0\},\quad d=e=d_0,\\
 (X,Y,Z)&=(M+\beta d_0,N+\gamma d_0,L+\alpha d_0),\\
 (U,V,W)&=(V_0,W_0,U_0).
\end{aligned}
\]
Here $\beta\gamma\ne0$ and $\alpha$ may vanish. Thus in the cases
of Section~\ref{p:three-triples-short} we use the second and third
triples for the two transposition arguments.

For each original link $P_i$, the sextic $R=P_i^3$ is nonzero and
$XR=YR=ZR=0$. All mixed products of three original links vanish.
For $Q\in\{U,V,W\}$ and any label $v$ we have
\[
 ((\partial_v Q)R)_S=0 \qquad(v\notin S),
\]
by the identity $(x_v\partial_v Q)R=0$ in Section~\ref{p:three-triples}.
Here $\partial_v Q$ denotes the coefficient of $x_v$ in the multilinear
representative. We call this the row identity at $v$. For distinct
$s,t,f\in F$ the nonzero diagonal pairing proved there gives
$V_{sf}\ne(Y_s/Y_t)V_{tf}$. Indeed the column at $f$ has only its
$Y$ coordinate nonzero, and the difference of the other two columns
uses the ratio $Y_s/Y_t$. The same assertion holds on $E$ for $U,X$.

Write $S+i=S\cup\{i\}$ and $S-i=S\setminus\{i\}$, suppressing braces
in coefficient indices. The weighted difference on $F$ is
\[
 (\delta^Y_{st}G)_S=G_{S+s}-(Y_s/Y_t)G_{S+t}
 \qquad (S\cap\{s,t\}=\emptyset),
\]
and is zero on the other sets. Invariance on $F$ means that all these
differences vanish. If a bar sets $x_s,x_t$ to zero, then
$\delta(GH)=(\delta G)\overline H+\overline G(\delta H)$ by
coefficient comparison. Differences on disjoint pairs commute.

The formal proof retains the weights. Here we first rescale the rows
$X,Y$ to give $X_d=Y_e=1$, rescaling the paired links inversely.
These row operations are independent even when $d=e$. Next substitute
$x_i/X_i$ for $x_i$ on $E$ and $x_i/Y_i$ for $x_i$ on $F$ in all
forms. Each weighted difference becomes an ordinary difference up to
a nonzero factor at each index $S$. For instance, on $F$ the rescaled
difference is the old weighted difference times $1/Y_s$ and the
scaling factor of $S$. The identities and inequalities above are
preserved. Thus $X,Y$ now have unit coefficients on their supports.

\subsubsection{Three triples after deleting one label}

Put $B=T\setminus\{e\}$, $O=E\cup B$, and write $R_0=R|_{x_e=0}$.
In \textrm{Triad.switch} the distinguished label of the second row is
called $d$. In this application it is $e$, and in the application
with the two rows exchanged it is $d$.

Off $e$, the second and third rows have supports $F,B$. The first
row is full on $E$ and may also meet $B$. In any nonzero form killed
by these restricted rows, a term of least $B$-degree uses at least
two labels of each triple. Indeed Lemma~\ref{lem:linear} gives the
claim for $F,B$ on every term. Extract a fixed $B$-monomial of least
degree in the equation for the first row. Contributions from its
$B$-entries would require a smaller degree. The extracted coefficient
is therefore killed by $X|_E$, proving the claim on $E$.

In particular $R_0\ne0$, since otherwise $R=x_e R_1$ with a nonzero
quintic $R_1$ killed by all three restricted rows. A term of least
$B$-degree in $R_0$ has degrees $(2,2,2)$ on $E,F,B$. Moreover no
sextic killed by the three restricted rows has a term containing all
of $F$. Its coefficient of the full $F$-monomial would be a cubic
on $E\cup B$ killed by the restricted first and third rows, whereas
the same minimum argument requires degree at least four. It follows
also that a degree-seven form killed by $X,Y,Z$ and divisible by $x_e$
has no term containing $F$, by extracting its coefficient of $x_e$.

\subsubsection{Interpolation and two contractions}

For $Q\in\{U,V,W\}$ and $v\in O$ put
$A_v=\sum_{i\in F}Q_{vi}x_i$, keeping $Q$ implicit.
For each pair $s,t\in F$ the vector $D^Q_v=Q_{vs}-Q_{vt}$ on $O$
belongs to the span of $X|_O,Z|_O$. To see this for $U,W$, subtract
the syzygy coefficients at $ijs,ijt$ for distinct $i,j\in O$. This gives
\[
 X_iD^U_j+Z_iD^W_j+X_jD^U_i+Z_jD^W_i=0.
\]
On $E$ the three ratios $D^U_i/X_i$ are pairwise negatives, hence
zero. Fix $p\in E$ and put $\lambda=D^W_p/X_p$. The equations with
$p$ give $D^U=-\lambda Z$ on $O$. Substitution shows that
$D^W-\lambda X$ vanishes on $B$ by the same three-ratio argument
with $Z$, then on $E$ by comparison with any point of $B$.
For $V$, let $f$ be the third label of $F$. Comparing $vsf,vtf$ gives
\[
 D^V_v=-X_v(U_{sf}-U_{tf})-Z_v(W_{sf}-W_{tf}).
\]
For any $p\in E,q\in B$, the columns $(X_p,Z_p),(X_q,Z_q)$ are
independent. Expressing $(X_v,Z_v)$ in this basis interpolates
every difference with the same two coefficients. Consequently
$A_v$ is the corresponding combination of $A_p,A_q$ modulo the
line spanned by $Y|_F$.

We claim $A_vR_0=0$. Otherwise take a term of least $B$-degree in
this product, which is killed by the restricted rows. It contains
$F$ since every term of $R_0$ uses at least two of its labels.
It therefore uses exactly two labels each of $E,B$, omitting
$p\in E,q\in B$. At this index the row identities at $p,q$ give
zero coefficients of $A_pR_0,A_qR_0$, since terms of either derivative
outside $F$ would require a term of $R_0$ containing $F$.
Interpolation and $(Y|_F)R_0=0$ give a contradiction.

Now $A_vR$ is divisible by $x_e$ and killed by all three rows, so it
has no term containing $F$. Hence
\[
 (A_v^2 R)_S=0 \qquad(F\subseteq S,\ v\notin S).
\]
Indeed we can replace one $A_v$ by $\partial_v Q$ at this index,
as the extra entries would multiply terms of $A_vR$ containing $F$.
The result vanishes by the row identity at $v$ multiplied by $A_v$.

\subsubsection{From one equal pair to all transpositions}

Choose a nonzero coefficient of $R_0$ of degrees $(2,2,2)$, and
let $J$ be its four labels in $O$. Extracting the monomial $J$ on
$O$ from $R$ gives a nonzero quadratic on $F\cup\{e\}$ killed by $Y$.
The sum on each triangle is zero. Adding the two equations through
an edge and subtracting the other two equates opposite edges. Write
\[
 x=R_{Jtf}=R_{Jse},\quad y=R_{Jsf}=R_{Jte},\quad
 z=R_{Jst}=R_{Jfe},\qquad x+y+z=0.
\]
Order $s,t,f$ so that $xy\ne0$. For each $v\in O\setminus J$ write
$a,b,c$ for the coefficients of $A_v$ on $s,t,f$. Evaluate $A_vR_0$
at $J\cup F$ and $A_v^2R$ at $J\cup F\cup\{e\}$, dividing the second
coefficient by two. We obtain
\[
 ax+by+cz=bcx+acy+abz=0.
\]
Adding $a$ times the first expression to the second and subtracting
$a(b+c)(x+y+z)$ gives $(a-b)(a-c)x=0$. Interchanging $a,b$ gives
$(b-a)(b-c)y=0$. Thus $a=b$. The two choices of $v$ are one point
of $E$ and one of $B$, so interpolation gives $Q_{vs}=Q_{vt}$ on
all of $O$, for all three quadratics.

The comparison at $vsf,vtf$ now gives $U_{sf}=U_{tf}$ and
$W_{sf}=W_{tf}$ by independence of the two columns. The comparison
at $vse,vte$ gives the same equalities with $e$ replacing $f$.
Subtracting the equations at $sfe,tfe$ leaves
\[
 (V_{se}-V_{te})+(V_{sf}-V_{tf})=0.
\]

If some $A_v$ has nonconstant coefficients, subtracting a multiple of
$Y|_F$ leaves a nonzero multiple of $x_f$. Hence $x_fR_0=0$, and
$x_fR$ has no term containing $F$ by the degree-seven observation.
Thus every coefficient of $R$ containing $s,t$ but missing $f$
vanishes, even if it uses $e$. In particular $z=0$ and $y=-x$.

Add the row identities for $V$ at $s,t$ evaluated respectively on
$J\cup\{t,f,e\}$ and $J\cup\{s,f,e\}$. For $v\in J$ the entries
$V_{sv},V_{tv}$ agree. Their multipliers sum to zero by $YR=0$ at
$(J-v)\cup F\cup\{e\}$, since $R_{(J-v)ste}=0$ by the preceding
vanishing and $R_{(J-v)stf}=0$ by the property of $R_0$.
The remaining sum is
\[
 0=2V_{st}z+V_{sf}y+V_{se}x+V_{tf}x+V_{te}y
   =x\big((V_{se}-V_{te})-(V_{sf}-V_{tf})\big).
\]
Together with the previous sum this contradicts $V_{sf}\ne V_{tf}$.
Every $A_v$ is therefore constant on $F$. Repeating the comparisons
at $vsf,vtf$ and $vse,vte$ for every pair proves invariance of $U,W$
on $F$. Exchanging $E,F$, $X,Y$, $U,V$ and $d,e$ proves invariance
of $V,W$ on $E$.

\subsubsection{The mixed difference}

Write $W=\sum_i w_iP_i$ and choose $w_i\ne0$, possible by
invertibility of the change of links. For $R=P_i^3$ we have
$W^2P_i=w_i^2R$ by the mixed product identities. Express $P_i$
in the basis $U,V,W$. Each of $W^2U,W^2V,W^3$ is invariant on
at least one of the two triples. Thus every mixed difference,
one pair in $E$ and one in $F$, kills $R$.

Let $D$ be any difference of $R$ on $E$. It is symmetric on $F$,
and $YD=0$ since $Y$ avoids $E$. Write $D=D_0+x_eD_1$ with $D_0,D_1$ independent of $x_e$.
Then $(Y|_F)D_0=0$. For each fixed outside monomial, a symmetric
form on $F$ killed by the sum of its variables is supported only
in degree three. Indeed multiplication sends the elementary symmetric
form of degree $j<3$ to $j+1$ times the next one. But $D_0$ inherits
from $R_0$ the absence of terms containing $F$. Thus $D_0=0$ and
$(Y|_F)D_1=0$, so every term of $D$ contains $F$.

Finally apply the minimum argument with the two triples exchanged.
It gives $R_S\ne0$ with $d\notin S$ and exactly two labels in each
of $E,F$. This choice omits $d$, as needed for $X$, whether or not
$d=e$. Take $s\in E\setminus S$. For either $t\in E\cap S$ the
difference at $S-t$ vanishes because this set misses a point of $F$.
Hence $R_{S-t+s}=R_S$. The coefficient of $XR$ at $S+s$ is now
$3R_S\ne0$, a contradiction.

\clearpage
\section{Fourteen points. Independent four-sets}\label{app:fourteen}

\subsection{The four-anchor equations}\label{p:setup14}

A minimal fourteen-point obstruction has transversal number ten, hence an independent four-set $U$. With $T$ its complement, every pair of $U$ has at least two extensions into $T$. In the notation below all $P_i$ are nonzero. Indeed if $P_i=0$, restriction away from the other three anchors would have cost at least seven and the relation $P_iP_j=-DL_{ij}$ would give a nonzero linear annihilator of $D$, violating Lemma~\ref{lem:linear}. For clarity the additional coefficient identity on all four anchors is

\eqn{L_{12}L_{34}+L_{13}L_{24}+L_{14}L_{23}=0 .}

It gives the pairwise orthogonality of the ten edge columns. The two steps below first treat vanishing link cubes, then apply the ten-label binary test from the thirteen-point analysis to projections of these columns. Section~\ref{p:four-projections} checks the rank, nonvanishing, syzygy and cube hypotheses for this application.

\subsection{A four-point restriction when a restricted vertex link has cube zero}\label{p:four-classes}

Work under the minimal fourteen-vertex assumptions from the finite reduction. Fix an independent four-set $U$ and let $T$ be its complement of size ten. Write

\eqn{H=D+\sum_{i\in U}x_iP_i+\sum_{i<j\in U}x_ix_jL_{ij},}

with coefficients in $T$. Every pair occurs in at least two terms. No $t$ in $T$ has all six $L_{ij,t}$ zero, since $U$ has maximum independent size. The six edge coefficients at a fixed $t$ form the nonzero quadratic $B_t$ on $U$. Distinct $B_t$ have pairwise zero product by the square equation.

\par\noindent\textbf{Claim.}  Each $P_i^3$ is nonzero. Suppose, seeking a contradiction, that $P_i^3=0$ for some $i$.

\subsubsection{Identities}

Fix $i$ and put $P=P_i$, $W=P^2$. We have $PD=D^2=0$, $t(D)\ge6$ and $t(P,D)\ge7$ by adding respectively four and three anchors to covers. For $j\ne i$ retain the anchors $i,j$ and all ten points of $T$. This restriction has cost at least eight, and is $x_iG+C$ with
\eqn{G=P+x_jL_{ij},\qquad C=D+x_j P_j,\qquad GC=C^2=0.}
In particular $t(G,C)\ge8$ and $t(C)\ge7$ by restoring the deleted anchors and, for the second inequality, $i$. The link $G$ is nonzero. If $L_{ij}W=0$, then $G^3=P^3+3x_j L_{ij}W=0$. By \cite[Corollary 14]{H2}, a joint cost of at least eight forces $G$ to consist of two disjoint five-point blocks with the remaining label isolated. Section~\ref{p:blocks} gives $t(C)\le6$. We conclude $L_{ij}W\ne0$ for each $j\ne i$, in particular $W\ne0$.

Let $a=L_{ij}, b=L_{ik}, c=L_{il}$ for the other three vertices $j,k,l$. The full link has fourth power zero, so comparison at $x_jx_k$ gives $12abW=0$. Varying the pair gives $abW=acW=bcW=0$. Also $L_{kl}aW=0$. Indeed the three-point coefficient equation

\eqn{P_iL_{kl}+P_k L_{il}+P_lL_{ik}=0}

gives $L_{kl}W=2D bc$ after multiplication by $P$. Likewise for the other pairs. Multiplying the four-point equation $aL_{kl}+bL_{jl}+cL_{jk}=0$ by $W$ gives $6Dabc=0$. Thus $E=aW$ is killed by all three rows on the triple omitting $j$. The same holds upon permutation.

\subsubsection{No isolated point}

Suppose $z$ is absent from $P$. Then $W$ does not use $z$, and at least two of $a_z,b_z,c_z$ are nonzero by the pair multiplicity of $\{i,z\}$. Take the coefficient at $z$ in $abW=acW=bcW=0$. If exactly two entries are nonzero, the other row kills $W$, impossible. If all three are nonzero, dividing each pair equation by the two entries and adding and subtracting shows that each of $a,b,c$ restricted off $z$ kills $W$. Thus $aW=a_z x_zW$ and likewise for the others. For example $L_{kl}aW=0$ gives $a_zx_z(L_{kl}|_{T\setminus\{z\}})W=0$. Since the product after $x_z$ uses no $z$ and $a_z\ne0$, the restricted row kills $W$. The other two rows follow by permutation. Combining all six rows generically gives a full nine-point linear form killing a nonzero quartic, impossible by injectivity.

\subsubsection{The graph of the restricted link}

\par\noindent\textbf{Proposition.}  On ten points let $P$ be an everywhere active quadratic, $P^3=0$, and let $D$ be a cubic satisfying $PD=D^2=0$ and $t(D)\ge6$. Then $t(P,D)\le6$.

Suppose instead that $t(P,D)\ge7$. A leaf in $P$ with neighbor $z$ would force $(P|_{-z})^2=0$ by taking the coefficient of the leaf and $z$ in $P^3=0$. The restricted quadratic is nonzero since $P$ cannot be a star, as otherwise Hadfield \cite[Corollary 14]{H2} already bounds $t(P,D)$ by five. After deleting $z$, the restricted cubic has cost at least five and the two restrictions still have zero product. The same corollary gives a joint cover of the two restrictions of size at most five. Restoring $z$ contradicts the assumption.

If $P$ is disconnected, the last nonzero exponents add, so there are exactly two active components, each square-zero. Neither can be a star since there is no leaf. By Hadfield \cite[Lemma 4]{H2} each has at most five vertices, hence both are five-point blocks. Then Section~\ref{p:blocks} contradicts $t(D)\ge6$.

Suppose $P$ is connected. If $t(P)\le3$, choose a maximum independent set $F$ and write $X=T\setminus F$. Then $|F|\ge7$ and $D|_F\ne0$, since otherwise $X$ covers both forms. As $P|_F=0$, comparison at each single $X$-variable in $PD=0$ shows that every crossing row into $F$ kills $D|_F$. Each point of $F$ is active in $P$ and has a neighbor in $X$, so a generic combination of these rows is full on $F$. This contradicts Lemma~\ref{lem:linear} in degree three. Hence $t(P)\ge4$. A common cover in the sense of \cite[Lemma 29]{H2} meets every edge of $P$ and every term of every annihilator, in particular of $D$. Our assumption $t(P,D)\ge7$ rules out such a cover of size at most six. Thus the connected cube-zero graph $P$ on ten active vertices satisfies all hypotheses of that lemma. It must consist of two five-point blocks sharing a vertex, with exactly nine active vertices, a contradiction.

Combining the proposition with the no-isolated-point argument shows that for every maximum independent four-set $U$ of a minimal fourteen-point obstruction, each restricted link $P_i$ satisfies $P_i^3\ne0$.

\subsection{Four-point independent sets and binary projections}\label{p:four-projections}

Throughout this subsection $U$ is a maximum independent four-set of a minimum-order counterexample, $T$ the other ten points, and notation is as in Section~\ref{p:four-classes}. We use its conclusion $P_i^3\ne0$ for all four $i$, and the elementary identities from its first section. The final four identities needed here are

\eqn{P_i P_j=-D L_{ij}\quad(i\ne j),\qquad L_{ij}P_k+L_{ik}P_j+L_{jk}P_i=0\quad(i,j,k\text{ distinct}),}

\eqn{L_{jk}P_i^3=0\quad(j\ne k),\qquad P_i^2P_j=0\quad(i\ne j).}

For the third, use the fourth-power equation of the full link for incident rows, then multiply the three-term relation by $P_i^2$ for all other rows. For the last, use the first and $D P_i=0$. All mixed cubic products likewise vanish.

For a quadratic $B$ on $U$, let $M(B)$ denote the symmetric $4\times4$ matrix with diagonal zero and entry $ij$ given by the edge opposite $ij$ in $B$. Thus $\sum_{i=1}^4 (M(B_t)\beta)_i P_i$, summed over $t$ with the weights $x_t$, vanishes for every scalar vector $\beta$. Write $\mathcal E=\langle B_t:t\in T\rangle$. All $B_t$ are nonzero and their union is complete on $U$.

\subsubsection{The binary test}

There cannot exist a $\beta$ such that $B\mapsto M(B)\beta$ on $\mathcal E$ has rank at most two, no $B_t$ lies in its kernel, and at least one nonzero coordinate functional of that map is not proportional to any other nonzero coordinate functional. Rank zero would kill every $B_t$. In rank one all $M(B_t)\beta$ are nonzero multiples of a fixed nonzero vector, so a direct argument works without the last condition. Indeed in rank one a full linear form times a nonzero linear combination of the quadratics $P_i$ vanishes, impossible by injectivity and their independence. Independence follows by multiplying by each $P_i^2$.

In rank two, choose a basis $a,b$ of the image of $B\mapsto M(B)\beta$. Write $M(B_t)\beta=L_t a+M_t b$ at each label. The two coefficient rows have rank two because the $B_t$ span $\mathcal E$, and no column $(L_t,M_t)$ is zero. We can choose the basis so that $L$ is full. Both rows are linear combinations of the six original rows. Hence every cube in the pencil spanned by $A=\sum_i a_iP_i$ and $B=\sum_i b_iP_i$ is killed by $L$ and $M$, using the vanishing of mixed cubic products. The syzygy is $LA+MB=0$. Apply the ten-label calculation in Section~\ref{p:general-position} up to the conclusion $(uA+vB)^3=0$. This part does not require three rather than four original links. The four coordinate functionals have coefficient pairs $(a_i,b_i)$. Expanding gives $\sum_i(u a_i+v b_i)^3 P_i^3=0$. The cubes of up to four pairwise projectively distinct nonzero binary forms are independent by Vandermonde. Grouping proportional forms, the assumed singleton forces the corresponding $P_i^3$ to vanish, a contradiction.

If $\dim\mathcal E\le2$, take a general $\beta$. Each $M(B_t)\beta$ is nonzero and the four coordinate functionals are nonzero by the full union. If the binary test fails, the four functionals must generically pair up into two proportional pairs. A single pairing must hold identically, since the conditions for each pairing are polynomial equations and there are finitely many pairings. Suppose coordinates $i,j$ are proportional identically. Write $f_i(\beta)$ for the $i$th coordinate functional on $\mathcal E$. Since the diagonal vanishes, replacing $\beta$ by $\beta+e_i$ fixes $f_i$ and adds $M(\cdot)_{ij}$ to $f_j$. Subtract the two wedge identities $f_i\wedge f_j=0$ to obtain $f_i(\beta)\wedge M(\cdot)_{ij}=0$ for every $\beta$. The entry $M(\cdot)_{ij}$ is a nonzero functional by completeness, so all values of $f_i$ lie on its line. Similarly for $j$ and for the other pair. An entry connecting the two pairs is nonzero and belongs to both resulting lines. Thus all functionals lie on one line, contradicting the rank-one case.

\subsubsection{The case of only square-zero columns}

The multiplication form on quadratics on $U$ is nondegenerate and pairs opposite edges. The columns are pairwise orthogonal. If all are isotropic, then $\dim\mathcal E\le3$, so suppose equality holds. Use coordinates $a,b,c,x,y,z$ for edges $12,13,14,23,24,34$ with isotropy equation $az+by+cx=0$.

After possibly interchanging all complementary edges, permuting and scaling vertices, the three-space takes the following form with $v\in\{0,1\}$.

\eqn{x=a+v b,\qquad y=a-v c,\qquad z=-b-c.}

Here interchange of complementary edges is an option in the description of the three-space only. Both resulting matrix maps will be tested.

To see this, choose three independent coordinate functionals, one from each opposite pair. Such a choice exists. Each pair has rank at least one and any two pairs together have rank at least two, since failure would give a two-space of $\mathcal E$ supported solely on the remaining opposite pair, impossible by isotropy. The three pairs together span dimension three. For completeness, the independent representatives criterion in this small instance follows by induction. If a proper nonempty subfamily has span of dimension equal to its size, first choose independent representatives there by induction. In the quotient by their span, each collection of remaining pairs has rank at least its size by applying the inequality to its union with the chosen subfamily. Apply induction again. If no such subfamily exists, start with any nonzero representative, quotient by its line and continue. The selected edges form a triangle or a star. Interchange complements in the triangle case to get a star, then permute to select $a,b,c$. Isotropy forces the remaining coordinates to have the form $x=Xa+Z b$, $y=Ya-Z c$, $z=-Yb-X c$. At least two of $X,Y,Z$ are nonzero by completeness. Permuting 2,3,4 if necessary we take $X,Y\ne0$. Vertex scalings on edges multiply $X,Y,Z$ respectively by $s_3/s_1,s_4/s_1,s_2/s_1$. Thus normalize as claimed. The actual opposite-edge interchange commutes with permutations, and conjugates a vertex scaling to a vertex scaling up to common scalar. The binary-test conditions are invariant under permutations and scalings since $M(B)$ transforms by diagonal congruence up to common scalar.

Work over the algebraic closure. Let $\omega$ be a primitive cube root of unity. In these coordinates choose a parameter $t$ and set

\eqn{(a,b,c)=\bigl(1,t,\omega^2t/(1-v\omega t)\bigr).}

Compute $x,y,z$ as above. In the case of the complementary description now exchange $(a,b,c)$ with $(z,y,x)$. In either case $d=az,e=by,f=cx$ satisfy $d=\omega e=\omega^2 f$. With

\eqn{M=\begin{pmatrix}0&z&y&x\\z&0&c&b\\y&c&0&a\\x&b&a&0\end{pmatrix},\qquad \beta=(abc,da,eb,fc)^{\mathrm T},}

one has $M\beta=0$ by $d+e+f=d^2+e^2+f^2=0$. Hence the image of $M(\cdot)\beta$ on the three-space has rank at most two.

We compute the first nonzero coefficients of three minors in characteristic zero. Take the first two input columns of the map $B\mapsto M(B)\beta$ in the coordinates $a,b,c$ before complementary interchange. Take output rows $1,3,4$ in that order. For the direct description the resulting matrix is

\eqn{\begin{pmatrix}\beta_3+\beta_4&-\beta_2+v\beta_4\\ \beta_1+\beta_4&0\\ \beta_1+\beta_3&v\beta_1+\beta_2\end{pmatrix}.}

For the interchanged description it is

\eqn{\begin{pmatrix}\beta_2&\beta_3\\ \beta_2&\beta_1+v\beta_2-\beta_4\\ \beta_2&-\beta_3\end{pmatrix},}

where in each display $\beta$ is computed from the actual edge order. Divide the first column by $t^2$ and the second by $t$. Both columns are regular at zero, since $c=\omega^2 t+O(t^2)$ and $z=\omega t+O(t^2)$ in the original coordinates, while $x$ and $y$ have constant term one. Substitution gives respectively

\eqn{\begin{pmatrix}-\omega^2&-\omega\\-1&0\\-\omega&\omega\end{pmatrix}, \qquad \begin{pmatrix}\omega^2&1\\ \omega^2&\omega-\omega^2\\ \omega^2&-1\end{pmatrix} \qquad(t=0).}

In particular, after division by $t^3$ the ordered minors $(3,1),(4,1),(4,3)$ have respective constant terms

\eqn{(\omega,-\omega,\omega),\qquad(-2,2\omega^2,-2\omega).}

These constants are independent of $v$ and none is zero. The calculation takes place in the local ring of rational functions regular at zero. We use no ordered-field limit.

The projection therefore has rank exactly two for generic $t$. Three of the coordinate functionals are pairwise projectively distinct and nonzero, so at least one has no proportional mate among the four. The kernel of the projection in the three-dimensional input space is the line of the chosen column, since that column is killed and the rank is two. In the original parametrization the ratio $b/a=t$ varies, and complementary interchange is invertible. Thus finitely many exceptional parameters and the ten prescribed kernel directions can be avoided simultaneously. This contradicts the binary test.

\subsubsection{At most two nonsquare-zero columns}

Let $m$ count the nonsquare-zero columns. Each such column can be separated by multiplication by itself, so each corresponding variable belongs to the span of the $L_{ij}$. Every $P_i^3$ is killed by those variables, hence divisible by their product. A nonzero sextic divisible by their product requires $m\le6$. Factor out that product. Multiplication by the product embeds the space on the remaining labels, while the deleted coordinates in each row contribute zero. On the remaining $10-m$ points the residual $(6-m)$-form is nonzero and killed by a full row combination by the nonvanishing of every column. Hence $10-m\le 2(6-m)$, or $m\le2$. The isotropic columns span a totally isotropic space of dimension at most $\lfloor(6-m)/2\rfloor$ in the orthogonal complement of the $m$ orthogonal nonisotropic columns.

\subsubsection{Excluding two nonsquare-zero columns}

Denote the exceptional points by $x,y$ and put $u_{ij}=L_{ij,x}$ and $v_{ij}=L_{ij,y}$, with corresponding quadratics $U',V'$ on the four-set. Write

\eqn{P_i=G_i+xA_i+yB_i+\rho_i xy,\qquad P_i^3=xy R_i.}

The $R_i$ are nonzero degree-four forms on eight points, all killed by every restriction of the six rows to these points. Pass to the quotient of the eight-point algebra by the ideal generated by these restrictions. Each $R_i$ survives by the middle-degree observation of Section~\ref{p:foundation}. Here is the field-independent argument used in the verification.

Fix $R=R_i$ on the eight labels $T$. A generic combination $L$ of the restricted rows has all entries nonzero. Put $L_A=\prod_{a\in A}L_a$ and $W_A=R_A/L_A$ on four-sets. The middle-degree complement identity gives $W_A=W_{T\setminus A}$. If $M$ is another restricted row and $S$ is a five-set, the ratios $M_x/L_x$ are constant over the $x\in S$ with $W_{S\setminus\{x\}}\ne0$. Indeed, if two such ratios differ at $x,y$, the support $F$ of $M-(M_x/L_x)L$ contains $y$ but not $x$. Every nonzero four-set $A$ of $R$ meets $F$ in at least $|F|/2$ positions by injectivity below the middle degree on $F$, applied with the labels outside $F$ fixed. Its complement is also nonzero, so equality holds. The sets $S\setminus\{x\}$ and $S\setminus\{y\}$ cannot both have that intersection size.

Choose a rational linear functional $\phi$ on the coefficient field nonzero at some $W_A$, and set $Z_A=L_A\phi(W_A)$ on four-sets. For each $S$, applying $\phi$ to $\sum_{x\in S}W_{S\setminus\{x\}}=0$ gives $LZ=0$. Constancy of the ratios gives $MZ=0$ for every row, also when every summand vanishes. Yet
\eqn{\phi\big((RZ)_T/L_T\big)=\sum_{|A|=4}\phi(W_A)^2>0.}
Thus $Z$ annihilates the ideal but not $R$, proving survival.

All subsequent eight-point coefficients denote their images in this quotient. In particular

\eqn{R_i=3(\rho_iG_i^2+2G_iA_i B_i)\ne0,}

so each $G_i$ is nonzero. The linear three-term equations above give $M(U')G=M(V')G=0$ by comparing $x$ and $y$ coefficients. The common scalar kernel has dimension at most one. Indeed each nonzero symmetric matrix with zero diagonal has rank at least two. If both have rank two and the same kernel, pass to the two-dimensional quotient by that kernel. The two nonsingular quadratic forms there vanish on the images of the four coordinate vectors, including two independent ones. Thus they are proportional, since a binary quadratic vanishing on two independent vectors is unique up to scale. Proportionality contradicts orthogonality and nonisotropy of $U',V'$.

Apply arbitrary linear functionals on the degree-two part of the quotient to the vector $G$. Each resulting scalar vector belongs to the common kernel. Since the entries of $G$ are nonzero, the common kernel is a line, with a generator $r$ having all four coordinates nonzero. It follows that $G_i=r_i G_0$ for some common nonzero quadratic and nonzero scalars $r_i$. Comparison in $P_iP_j=-D L_{ij}$ now gives

\eqn{G_0^2=0,\qquad G_0(r_i A_j+r_j A_i)=-u_{ij}D_0,}

where $D_0$ is the coefficient of neither $x$ nor $y$. Divide by $r_i r_j$ and put $T_i=G_0 A_i/r_i$. For every triple $i,j,k$ of distinct labels one has $u_{ij}/(r_ir_j)+u_{ik}/(r_ir_k)+u_{jk}/(r_jr_k)=0$ by $M(U')r=0$. Summing the three pair equations gives $2(T_i+T_j+T_k)=0$. All four such sums vanish, forcing every $T_i=0$. This contradicts $R_i\ne0$ and excludes two exceptional columns.

Hence the only surviving case has exactly one nonsquare-zero column and an isotropic two-space spanned by the other nine.

\subsubsection{Excluding one nonsquare-zero column}

Let $w$ be the exceptional point. Write $Q_i=P_i|_{-w}$. These four quadratics are independent. Indeed if $\sum r_iQ_i=0$, then $\sum r_iP_i$ is divisible by $x_w$ and thus has square zero. Multiplying this square by $P_j$ gives $r_j^2P_j^3=0$ for each $j$.

Let $W$ be the two-space spanned by the nine isotropic columns, so all products within $W$ vanish. Every edge coordinate is a nonzero linear form on $W$ since every pair has at least two neighbors. Work over the algebraic closure. The pencil $M(B)$ on $W$ has no nonzero common kernel vector. Indeed a general $B$ has full graph. Every three-by-three principal minor of $M(B)$ is twice a product of three nonzero entries. Thus any nonzero kernel vector has all entries nonzero. A common such vector would allow simultaneous diagonal congruence so that every matrix has row sums zero. This preserves the isotropy equation up to a nonzero common factor. Zero row sums imply opposite entries are equal, with the three distinct edge positions having weights $h,k,l$ satisfying $h+k+l=0$. Their squares also sum to zero by isotropy. These two homogeneous equations leave only two projective points, impossible for a two-space.

The homogeneous determinant on this two-space either vanishes identically or has a projective root over the algebraic closure. Take a nonzero $B_0\in W$ for which $M(B_0)$ is singular, choose $0\ne\beta$ in its kernel and complete $B_0$ to a basis $B_0,B_1$ of $W$. Write $B_t=u_t B_0+v_t B_1$ for $t\ne w$. The linear equations restricted off $w$ give

\eqn{\left(\sum_{t\ne w} v_t x_t\right) \sum_i \bigl(M(B_1)\beta\bigr)_i Q_i=0.}

The second factor is nonzero by independence and absence of a common kernel. Thus at most four $v_t$ are nonzero by linear injectivity. At least five of the nine columns lie on the line of $B_0$. Hence at most one projective point of $W$ is singular.

With the edge coordinates as in the square-zero case, write $d=az,e=by,f=cx$. As ordinary quadratics on $W$ they are all nonzero and sum to zero. The determinant is

\eqn{\det M=2(d^2+e^2+f^2)-(d+e+f)^2 =4(d-\omega e)(d-\omega^2e).}

Neither quadratic factor can vanish identically, since otherwise every projective point would be singular. Over the algebraic closure both must therefore be multiples of the square of the same linear form. Hence so are $d,e,f$. Unique factorization then makes all six edge functionals multiples of that one linear form. This contradicts $\dim W=2$.

This excludes the last fourteen-point case.

\end{document}